\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Two-sided bounds for the real Grothendieck constant by Gaussian comparison and rounding}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

\usepackage{amssymb,booktabs,longtable,array,calc,float}
\iflatexml
\newcommand{\certdisplay}[1]{#1}
\else
\usepackage{adjustbox}
\newcommand{\certdisplay}[1]{\adjustbox{max width=\linewidth}{$\displaystyle #1$}}
\fi

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}
\newcommand{\inlineclaim}[3]{%
  \par\addvspace{12bp}
  \refstepcounter{statementnumber}\label{thm:#2}%
  \noindent{\sffamily\bfseries #1~\thestatementnumber.} \emph{#3.}%
}
\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\newcommand{\TableLayout}{\centering\captionsetup{position=top}}
\AddToHook{env/table/begin}{\TableLayout}
\AddToHook{env/table*/begin}{\TableLayout}
\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000\relax}
\IfPackageLoadedTF{longtable}{%
  \usepackage{booktabs,colortbl}
  \AddToHook{env/longtable/begin}{\captionsetup{position=top}}
  \setlength{\LTcapwidth}{\textwidth}
  \newenvironment{numericaltable}[3]{%
    \fontsize{10bp}{14bp}\selectfont
    \setlength{\tabcolsep}{0.5em}
    \begin{longtable}[c]{#1}%
      \TableHead{#2}{#3}%
    }{%
    \end{longtable}%
  }
  \newcommand{\TableHead}[2]{%
    \caption{#1}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endfirsthead%
    \caption[]{#1 (continued)}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endhead%
    \bottomrule
    \endfoot%
  }
}{}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\newenvironment{numericaltable}[3]{%
  \begin{longtable}[c]{#1}%
    \TableHead{#2}{#3}%
  }{%
  \end{longtable}%
}
\newcommand{\TableHead}[2]{%
  \caption{#1}\\
  \toprule
  #2\\
  \midrule
  \endhead%
  \bottomrule
  \endlastfoot%
}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}
\newcommand{\inlineclaim}[3]{%
  \begin{statementblock}{#1}{#2}{#3}
  \end{statementblock}%
}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  We give computer-assisted proofs that $1.77600114<K_G<1.7795827$ for the real Grothendieck constant. Both bounds turn on how one accounts for nonlinear terms in a Gaussian sign correlation. For the lower bound we shift two comparison functions together. They constrain different parts of the cubic term while incurring a common linear error only once. Degrees one, three and five suffice. For the upper bound we mix a six-variable rounding with nineteen hyperplane rules before measuring the residual, so that errors of opposite signs cancel. An integrated differential estimate handles profiles at unit coefficient norm. At the weaker threshold $1.776$, matching seven spherical moments gives a sign matrix of order $1.2\cdot10^{45}$ exceeding that ratio.

\end{abstract}

\hypertarget{comparison}{}

\section{What has to cancel?}\label{what-has-to-cancel}

For the matrix with rows \((1,1)\) and \((1,-1)\), signs can score two. Unit vectors can score \(2\sqrt 2\). Indeed, if the column vectors are \(x,y\), optimizing the rows gives \(\|x+y\|+\|x-y\|\). The squares sum to four and the two lengths agree precisely when \(x,y\) are orthogonal. This solves one game. A general matrix may have thousands of different inner products. A single choice of signs has to work for all of them at once.

For a nonzero finite real rectangular matrix \(A\) write

\[\certdisplay{  C(A)=\max_{s_i,t_j\in\{-1,1\}}\sum_{ij}A_{ij}s_it_j,\qquad
 S(A)=\max_{\|u_i\|=\|v_j\|=1}\sum_{ij}A_{ij}\langle u_i,v_j\rangle .}\]

The vectors share a real Euclidean space of arbitrary dimension. Their span suffices. Sign products span matrix space, so \(C(A)>0\). Put \(K_G=\sup_A S(A)/C(A)\).

\begin{statementblock}{Theorem}{interval}{Bounds and finite witnesses}
We have \(K_G>1.77600114\). A real matrix of order \(5.4\cdot10^{41}\) and a sign matrix of order \(1.2\cdot10^{45}\) each satisfy \(S(A)>1.776\,C(A)\). Every finite real matrix satisfies \(S(A)\le K C(A)\) with one constant \(K<1.7795827\).

\end{statementblock}

Heilman, Jones and Malavolta developed the Gaussian comparison and rounding method \cite{arx261010477}, obtaining \([1.773,1.7799]\). Correia, edition 3 \cite{correia} reports a lower bound above \(1.774575\) using piecewise disagreement weights. Van Neerven\textquotesingle s five-dimensional rounding, v2 \cite{five} reports \(1.77959778489\) from above. Tiruviluamala\textquotesingle s subsequent certificate, Theorem 1.1 \cite{upper} reports \(1.77959765\). Guo~\cite{guo} reports \(1.77959611\). Using the rounded lower endpoint of Correia and taking \([1.774575,1.77959611]\) as a comparison, the proposed interval saves \(0.00142614\) on the left and \(0.00001341\) on the right. This reduces the width from \(0.00502111\) to \(0.00358156\), a reduction of about \(29\%\). Neither proof assumes those endpoints.

The two finite examples and the limiting lower bound answer different questions. To see the distinction, let \(V\) be the upper bound on the sign score of our Gaussian kernel. For any target \(c<1/V\) we can spend the margin \(1-cV\) on dimension, sampling and, for the binary example, replacing the kernel by two values. At \(c=1.776\) the margin accommodates all three. The stronger endpoint uses a limit and assigns no such finite order.

\subsection{One variable records all the inner products}\label{one-variable-records-all-the-inner-products}

Project the vectors onto one Gaussian direction and take signs. Two vectors of inner product \(t\) disagree with probability \(\arccos(t)/\pi\) by uniformity in their plane. Their sign correlation is

\[\certdisplay{  A_0(t)=\frac2\pi\arcsin t=\frac2\pi\left(t+\frac{t^3}6+\frac{3t^5}{40}+\cdots\right).}\]

In the opening example all four inner products have the same magnitude. The rule scores exactly two. In a general game the cubic contributions can work against the linear term. A rule with correlation \(\lambda t\) would always recover the fraction \(\lambda\) of the vector score. How closely can one reproduce this line?

Let \(X,Y\) be standard Gaussian vectors with independent coordinate pairs of correlation \(t\). Let \(\Pi_j\) project onto products of normalized probabilists\textquotesingle{} Hermite polynomials of total degree \(j\). For odd responses \(f,g\) bounded by one write

\[\certdisplay{  H(t)=\mathbb E f(X)g(Y)=\sum_{j\ {\rm odd}}c_j t^j,
 \quad c_j=\langle\Pi_j f,\Pi_j g\rangle,\quad \sum_j|c_j|\le1 .}\]

Compare coefficients in the Gaussian generating functions \(\exp(sx-s^2/2)\) on the two sides. The inequality follows by Parseval and Cauchy-Schwarz. Both extend to mixtures. Replace bounded responses by random signs of the prescribed conditional means independently on each side.

\textbf{From a rounding to an upper bound.} Any such kernel, or any mixture of sign correlations realized simultaneously for every vector list with an absolutely convergent odd expansion, gives

\[\certdisplay{                   (c_1-\sum_{j>1}|c_j|)S(A)\le C(A).}\]

Indeed, use independent Gaussian directions to realize the coordinate pairs on all vectors of an optimal strategy. The expected score is at most \(C(A)\). The contribution of \(t^j\) before multiplication by \(c_j\) lies in \([-S(A),S(A)]\) by using tensor powers of the same vectors and allowing a sign flip. Take absolute values \textbf{after} mixing. Two rules with opposite cubic terms can pay nothing at degree three.

We can replace \(t\) by \(P(t)=\sum_{j\ge1}p_jt^j\) whenever \(\sum|p_j|\le1\). Use the direct sum of tensor powers weighted by \(\sqrt{|p_j|}\), inserting the signs of the coefficients on the right. Complete to unit length in orthogonal private coordinates. Countable sums work by the same Gram matrix construction on a finite list. Thus \(A_0(P(t))\) is available, and distinct independent coordinate pairs may use distinct \(P\).

\textbf{A cancellation one can see.} Toss one common coin. With probability \(6/7\) use the original vectors. Otherwise use their third tensor powers and reverse the signs on the right. Apply the hyperplane rule in either case. The two cubic terms cancel exactly,

\[\certdisplay{  \tfrac67 A_0(t)+\tfrac17 A_0(-t^3)
 =\tfrac2\pi\left(\tfrac67 t+
 \underbrace{\big(\tfrac67\cdot\tfrac16-\tfrac17\big)}_{0}t^3
 +\tfrac9{140}t^5+O(t^7)\right).}\]

The price of this cancellation is already too high. Even ignoring all higher terms, the linear coefficient \(12/(7\pi)\) is below the reciprocal of our target. The upper bound requires simultaneous control of what we lose at degree one and what survives at every higher degree.

\textbf{From a comparison to a finite lower witness.} Suppose every odd sign pair in dimension \(d\) satisfies

\[\certdisplay{  \langle f,Qg\rangle\le V,\qquad Q=\sum_{j\ {\rm odd}}q_j\Pi_j,\qquad q_1=1,\quad |q_j|\le1.}\]

The same estimate holds for arbitrary signs. Take odd parts, which preserve the pairing, and average odd signs of the prescribed conditional means on each antipodal pair. The exceptional origin is null.

Approximating every direction by a representative asks for an accurate vector map on the entire sphere. We only need one matrix whose vector score beats its best sign score. Two independent samples suffice, even though the signs can be chosen after seeing both samples.

\begin{statementblock}{Lemma}{sampling}{Sampling a matrix}
Let \(K\) be square integrable on a product of two standard probability spaces. Let \(C(K)\) be the supremum of \(\int K(x,y)a(x)b(y)\) over measurable signs. Draw independent samples \(X_i,Y_j\) of size \(n\) on the two sides and put \(A_{ij}=K(X_i,Y_j)/n^2\). Then

\[\certdisplay{  \mathbb E C(A)\le C(K)+4\|K\|_2/\sqrt n.}\]

\end{statementblock}

Any fixed measurable pair of vector strategies keeps its expected score.

\textbf{Proof.} For a countable family of functions \(h\), the expected supremum of the empirical mean of \(|h|\) minus its integral is at most

\[\certdisplay{  \frac2n\mathbb E\sup_h\sum_j\varepsilon_j h(Y_j)}\]

for independent fair signs \(\varepsilon_j\). Indeed replace the integral by an independent sample inside the supremum, swap each pair at random and separate the two suprema. To remove an absolute value, hold all other summands \(z_h\) fixed. Twice the average over one sign is \(\sup_{h,k}(z_h+z_k+|h(Y_j)|-|k(Y_j)|)\). Bound the difference by \(|h(Y_j)-k(Y_j)|\) and interchange \(h,k\) to recover the average without the absolute value.

Condition on the left sample. Optimizing the right signs gives precisely the empirical absolute mean for \(h_a(y)=n^{-1}\sum_i a_i K(X_i,y)\), maximized over left signs. Thus the first replacement costs at most

\[\certdisplay{  \frac{2}{n^2}\sum_i\mathbb E\left|\sum_j\varepsilon_j K(X_i,Y_j)\right|
 \le 2\|K\|_2/\sqrt n.}\]

The new maximum equals the supremum over \(|b|\le1\) of the empirical absolute mean on the left for \(h_b(x)=\int K(x,y)b(y)\,dy\). Take a countable dense subset of this ball in \(L^2\), since almost every section is square integrable. The same argument costs at most

\[\certdisplay{  \frac2n\mathbb E\int\left|\sum_i\varepsilon_i K(X_i,y)\right|dy
 \le 2\|K\|_2/\sqrt n.}\]

The population supremum is \(C(K)\) by optimizing each side in turn. The vector assertion is linearity of expectation.

\textbf{A sharper constant without extra moments.} For even \(n\ge100\) replace \(4\) in the lemma by \(3.2\). In both absolute sums above, conditioning on the one fixed argument leaves independent copies of a symmetric variable. For variance one and characteristic function \(\phi\), the expected absolute sum is at most

\[\certdisplay{  \frac2\pi\int_0^\infty\frac{1-\phi(t)^n}{t^2}\,dt
 \le\frac2\pi\int_0^\infty\frac{1-(1-t^2/2)_+^n}{t^2}\,dt
 =\sqrt{\frac2\pi}\frac{\Gamma(n+1)}{\Gamma(n+1/2)}
 \le\sqrt{\frac{2n+1}{\pi}}.}\]

The first integral is exact by integrating \(1-\cos(tx)\) against \(t^{-2}\) and using Tonelli. The inequality uses \(\phi(t)\ge1-t^2/2\) and evenness of \(n\). Integration by parts gives the beta integral, and log convexity of gamma gives the last step. The bound is below \(0.8\sqrt n\). Rescale by the conditional standard deviation and average using Cauchy-Schwarz. This improves both replacements by the same factor. More generally for two even sample sizes \(m,n\ge100\) the cost is at most \(1.6\|K\|_2(m^{-1/2}+n^{-1/2})\) with normalization \(1/(mn)\).

\textbf{The sampling rate is sharp.} The exponent \(1/2\) cannot improve uniformly even for kernels taking only the values \(\pm1\). Let \(K\) be a Walsh matrix of order \(m\) with uniform measures. Its orthogonal rows have length \(\sqrt m\), so Cauchy-Schwarz gives \(C(K)\le1/\sqrt m\). Yet every sampled sign matrix, even with repetitions, has normalized sign score at least \(1/\sqrt{3n}\). Indeed take independent random column signs and optimize each row. The expected absolute row sum is at least \(\sqrt{n/3}\) by interpolation between its second moment \(n\) and fourth moment \(3n^2-2n\). Let \(m\) grow through powers of two. This tests the uniform sampling estimate only. Special kernels may admit much smaller witnesses.

\textbf{Application.} For finitely many nonzero \(q_j\), let \(\Phi_j\) list the orthonormal Hermites of degree \(j\) and take

\[\certdisplay{  K(x,y)=\sum_j q_j\langle\Phi_j(x),\Phi_j(y)\rangle,\qquad
 B=\|K\|_2^2=\sum_j q_j^2\binom{d+j-1}{j}.}\]

Use \(U(X)=X/\|X\|\) on each side. Its first-degree mass \(b\) satisfies

\[\certdisplay{  b\ge(\mathbb E\langle U,X/\sqrt d\rangle)^2
 =(\mathbb E\|X\|)^2/d\ge1-1/(2d).}\]

Indeed the squared gradient integral of the norm equals one. In the Hermite expansion this integral weights each squared coefficient by its degree, at least two off the constant by evenness. Thus the variance is at most \(1/2\). One can smooth the norm by adding a positive constant under the radical and pass to the limit. If \(q_j\ge-a\) for \(a\ge0\), the score is at least \(b-a(1-b)\). In particular a witness of ratio greater than \(c>0\) exists as soon as

\[\certdisplay{              1-(1+a)/(2d)>c(V+4\sqrt{B/n}).}\]

The expected difference of scores is then positive. No simultaneous success estimate is needed.

For the lower certificate below take \(c=1.776\), \(V=.563062700\), \(a=.737\) and \(d=1\,900\,000\). Its nonzero prices are \(1,-.736477517,.05225\). Thus \(B<5.64\cdot10^{26}\) and \(1-(1+a)/(2d)-cV>1.87\cdot10^{-7}\). With the even-sample constant the sampling charge is below \(1.85\cdot10^{-7}\) at \(n=5.4\cdot10^{41}\). For the limiting result let the dimension tend to infinity and take \(n\) with \(B/n\to0\). The lower limit of the resulting ratios is at least \(1/V\), so \(K_G\ge 1/V>1.77600114\). Both finite examples use the slightly smaller target \(1.776\).

\subsection{A sign matrix by exact moment matching}\label{a-sign-matrix-by-exact-moment-matching}

We can take a sign matrix of order \(1.2\cdot10^{45}\) at the target \(c=1.776\). Use \(d=1\,900\,000\), \(\sqrt B<2.38\cdot10^{13}\) and \(V=.563062700\) as in the real construction. First average the kernel over the two independent radii, preserving the vector score and only restricting the sign strategies. By rotation invariance the result is \(K_0(x)\) for \(x=\sqrt d\langle u,v\rangle\) on the unit sphere. It is an odd polynomial of degree at most five, since the original kernel is invariant under simultaneous rotations and has only the odd degrees one, three and five. Indeed, fix the first direction and write the second in coordinates \((t,\sqrt{1-t^2},0,\ldots,0)\) with \(t=x/\sqrt d\). Reflection in the second coordinate removes odd powers of the radical. Its \(L^2\) norm over independent uniform directions is at most \(\sqrt B\) by Jensen.

We replace \(K_0\) by \(M\) times the sign of an odd polynomial of degree nine, where \(M=46\sqrt B\). The replacement has exactly the same moments against all polynomials through degree seven. This preserves the vector score. The sign optimum can change only through degrees at least nine.

\textbf{The cost of moment matching.}

Write \(p_d\) for the density of \(x\) and \(\phi\) for the standard normal density. We first show for every odd polynomial \(P\) of degree at most seven that

\[\certdisplay{                   \|P\|_{L^2(p_d)}\le45\|P\|_{L^1(p_d)} .}\]

Here are details to make the numerical constant reproducible. In the basis \(h_j=H_{2j+1}/\sqrt{(2j+1)!}\) of normalized probabilists\textquotesingle{} Hermites, \(0\le j\le3\), test against the four sines \(\sin(\sqrt v\,x)\) for \(v\in\{1/5,2,5,11\}\). In Gaussian measure the resulting matrix has entries

\[\certdisplay{              A_{jv}=(-1)^j e^{-v/2}v^{j+1/2}/\sqrt{(2j+1)!}.}\]

This follows from the Gaussian characteristic function by integration by parts. The squared Frobenius norm of its inverse is less than \(472\). Indeed, writing

\[\certdisplay{  \sum_{j=0}^3 b_{vj} t^j=\prod_{w\ne v}\frac{t-w}{v-w},
 \qquad
 |A^{-1}|^2=\sum_v\frac{e^v}{v}\sum_j (2j+1)! b_{vj}^2 ,}\]

the four terms are less than \(71.2,89.2,117.8,192.8\) respectively. These rational checks can use the exponential series through degree 60 plus twice the next term as an upper bound.

We have

\[\certdisplay{  1-\frac{3+x^4}{d}\le \frac{p_d(x)}{\phi(x)}\le1+\frac3d .}\]

Indeed the ratio is \((\mathbb E\chi_{d-1}/\sqrt d)e^{x^2/2}(1-x^2/d)_+^{(d-3)/2}\). The prefactor is between \(1-2/d\) and one by the radial variance estimate. For the upper bound use \(\log(1-u)\le-u-u^2/2\) and maximize the resulting quadratic in \(x^2\), giving exponent at most \(9/(4(d-3))\). For the lower use \(\log(1-u)\ge-u-u^2\) on \(0\le u\le1/2\). Outside this range the asserted lower bound is negative.

Thus each entry changes by at most \(\sqrt{132}/d\) by Cauchy-Schwarz in Gaussian measure, since \(\mathbb E(3+Z^4)^2=132\). The perturbation has Frobenius norm at most \(4\sqrt{132}/d<48/d\). The new smallest singular value is at least \(1/\sqrt{472}-48/d\). The four tests have joint Euclidean norm at most \(2\|P\|_{L^1(p_d)}\), and \(\|P\|_{L^2(p_d)}\) is at most \(\sqrt{1+3/d}\) times the coefficient norm. This proves the claimed estimate.

Now minimize over these odd polynomials the convex function

\[\certdisplay{               M\,\mathbb E|x^9-P(x)|+\mathbb E[K_0(x)P(x)] .}\]

It tends to infinity with the coefficient norm by the strict margin between 45 and 46. At a minimizer the residual has finitely many zeros, hence zero probability of vanishing. Differentiating in every polynomial direction gives the required moment equalities for \(K_1=M\operatorname{sgn}(x^9-P(x))\). Even moments agree by symmetry.

\textbf{Why the remaining degrees are cheap.}

For the uniform probability measure on the sphere in \(\mathbb R^d\), the space of degree-\(j\) spherical harmonics has dimension

\[\certdisplay{      D_j=\binom{d+j-1}{j}-\binom{d+j-3}{j-2}.}\]

These spaces are orthogonal, exhaust the square-integrable functions and diagonalize every rotation-invariant kernel by the Funk-Hecke formula \cite{arx13042585} of spherical analysis (Dai and Xu, Theorem 2.9). The dimensions count homogeneous polynomials modulo multiples of the squared radius, and increase with \(j\) for \(d\ge3\). The eigenvalue on each such space is the integral against a zonal polynomial of degree \(j\), normalized to take value one on the diagonal. Therefore \(K_1-K_0\) vanishes as an operator through degree eight by the moment equalities and oddness. Also \(\langle K_1-K_0,K_0\rangle=0\) by those equalities, so its squared Hilbert-Schmidt norm is at most \(M^2\). Every remaining eigenvalue occurs at least \(D_9\) times. Thus its operator norm, and hence its cost against any two signs, is at most \(M/\sqrt{D_9}\).

Apply the sampling inequality to \(K_1\) directly and rescale the sampled matrix by \(n^2/M\). Since \(\sqrt{D_9}>2.98\cdot10^{25}\), at \(n=1.2\cdot10^{45}\) the total loss is

\[\certdisplay{              c M\left(D_9^{-1/2}+3.2/\sqrt n\right)
                      <1.80\cdot10^{-7}<1-(1+.737)/(2d)-cV.}\]

This proves existence. The signs are determined by one polynomial in the sampled inner products, with either convention at its finitely many roots. Almost surely no sampled pair hits such a root.

\subsection{How to check the two certificates}\label{how-to-check-the-two-certificates}

We use \hyperlink{degree-five}{the degree-five comparison} for the lower endpoint. In the example with four entries a single angle solved the geometry. Here we first choose the direction of the linear term. The cubic then splits into a part independent of that direction and two parts involving it. Replacing the independent part by a normal variable leaves a deficit. The difficult step is to spend that deficit only once, even though three projections can be large. Equations (L1) and (L2) control them together. We also ask the field that measures the fifth moment to control part of the cubic. Otherwise the smaller fifth-moment error comes at too high a price in the cubic term. Equation (L3) is the final scalar test. A reader checking the numerical proof can start there and trace the two error estimates back to their integral formulas.

We use \hyperlink{rounding}{the two-angle rounding} for the upper endpoint. Here we choose the responses. We let the nonlinear coefficients of different roundings cancel before charging the remainder. Two estimates make this practical. Fourier expansion controls both sources of error in the main covariance. Integrating the differential error before estimating it keeps the profile costs finite even when a derivative blows up.

\textbf{Where computation enters.} The lower proof covers a continuum of possible projections by 94 rectangles and checks the score along 386 chords. It needs both the endpoint values and an estimate between them. In the upper proof the finite sums control only a truncation. Fourier and differential estimates bound what those sums omit.

Either proof can be read first. The appendix lists the witnesses for both proofs. On the lower side, three supporting lines control the large projections. Only the remaining region needs the score table. On the upper side, the transfer coefficients and nineteen polynomial profiles specify the rounding without any optimization. Symbols are local to the two calculations. Parameters given as terminating decimals are exact rationals. The numerical search for them supplies no inequality in either proof.

\hypertarget{degree-five}{}

\section{A degree-five certificate}\label{a-degree-five-certificate}

\begin{statementblock}{Theorem}{lower}{A degree-five comparison}
For every pair of odd Gaussian signs, uniformly over all finite dimensions,

\[\certdisplay{  W=c_1-0.736477517c_3+0.05225c_5\le V,\qquad V=0.563062700<1/1.77600114 .}\]

\end{statementblock}

In particular \(K_G>1.77600114\). All decimals in this proof are exact rationals. The proof uses finite interval computations specified below.

Write \(h=(f+g)/2\) and \(k=(f-g)/2\). At each point one is zero and the other is a sign. Thus

\[\certdisplay{  c_j=\|\Pi_j h\|^2-\|\Pi_j k\|^2,\qquad
 Ah+Bk\le\max(|A|,|B|).}\]

Here and below norms of random variables are in \(L^2\). Which choices of \(A,B\) capture the three positive squares in \(W\)? The first two, in degrees one and three, suggest a linear form and a cubic. The negative cubic square on \(h\) lets us add a cubic to the linear form. This gives a useful comparison pair

\[\certdisplay{         \operatorname{sgn}(p(S)\pm vK),}\]

where \(S\) is standard normal and \(K\) is a normalized cubic independent of \(S\). Two difficulties remain. An arbitrary cubic can involve \(S\). Also the comparison signs may have a large fifth projection in directions involving \(K\). We control both effects by the same deficit in replacing \(K\) by a normal.

\subsection{Coordinates and the cost of mixing}\label{coordinates-and-the-cost-of-mixing}

Use the normalized probabilists\textquotesingle{} Hermites \(\psi_j=H_j/\sqrt{j!}\), standard normal density \(\phi\), distribution function \(\Phi\) and \(\nu=\sqrt{2/\pi}\). Fix

\[\certdisplay{ \begin{aligned}
 a&=0.717127517,\quad b=0.05225,\quad d=0.01935,\quad
 \ell=6.46761077256,\\
 r&=\sqrt6/(\ell+3),\qquad H=1-r^2/a,\qquad
 p(s)=s+r\psi_3(s)=(\ell s+s^3)/(\ell+3).
\end{aligned}}\]

For now use finitely many ordinary Gaussian inputs. Take \(S\) along \(\Pi_1 h\), choosing its orientation so that \(x\) below is nonnegative. Write

\[\certdisplay{  \alpha=\mathbb E Sh,\quad y=\mathbb E\psi_3(S)h,\quad
 Hx=\alpha+ry,\quad z=\|\Pi_3 k\|,\quad g_0=y+rx/a.}\]

Then \(\alpha=x-rg_0\) and \(\alpha^2-ay^2=Hx^2-(a-r^2)g_0^2\). For \(x>0\) decompose the cubic orthogonally in powers of \(S\),

\[\certdisplay{ \begin{aligned}
 (a/x)\Pi_3 k&=vK+M_o+M_e,\qquad v\ge0,\\
 M_o&=S B_2+e\psi_3(S),\qquad M_e=\psi_2(S)C_1,\\
 m_i&=\|M_i\|,\qquad m^2=m_o^2+m_e^2,\quad
 t^2=(az/x)^2=v^2+m^2 .
\end{aligned}}\]

The transverse polynomials \(K,B_2,C_1\) involve only the remaining inputs and have Hermite degrees three, two and one. Take \(\|K\|=1\). Zero projections permit arbitrary unit directions, adjoining fresh inputs if needed. Every component \(D\) of this decomposition satisfies \(\mathbb E D k=x\|D\|^2/a\). This identity lets us vary their scales separately.

Let \(N\) denote a fresh standard normal and set

\[\certdisplay{  G(u)=\mathbb E|p(S)-u|,\quad F(v)=\mathbb E G(vN),\quad
 \Delta=F(v)-\mathbb E G(vK).}\]

Write \((h_v,k_v)\) for the half sum and half difference of the comparison signs. The loss in using the actual signs is

\[\certdisplay{  l=\mathbb E G(vK)-\mathbb E[p(S)h+vKk]\ge0 .}\]

Indeed \(\max(|A|,|B|)=(|A+B|+|A-B|)/2\) and \(p(S)\) is symmetric.

We shall use the following two estimates. Their proofs occupy the next subsections. Put \(\lambda_0=0.36/\sqrt2\), \(b_1=\lambda_0 C_1\) and \(e_v=0\) through \(0.38\), \(e_v=v^2/500\) above. The successive values of \(\beta(v)\) on intervals ending at \(0.38,0.56,0.62,0.68,0.96,1.18\) are \(0.457,\allowbreak 0.437,\allowbreak 0.422,\allowbreak 0.414,\allowbreak 0.407,\allowbreak 0.441\), including each right endpoint.

\textbf{Mixed cubic estimate.} For \(0\le v\le1.18\) and arbitrary scales \(s_o,s_e\),

\[\certdisplay{ \begin{aligned}
 &\mathbb E\max\big(|p(S)|,|vK+s_oM_o+s_e(M_e+b_1)|\big)\\
 &\qquad\le F(v)+e_v+0.32s_o^2m_o^2+
       (a_{.825}+\beta(v)/4-\delta)s_e^2m_e^2 .
\end{aligned}}\]

Put \(a_d=.32/(2d^2)\). One can always take \(\delta=0\). When \(|s_e|m_e t_0\le0.2249\) one can take

\[\certdisplay{  \delta=\left(a_{.825}-a_{.94}\right)
                \mathbb E[N^2{\bf1}_{|N|\le t_0}].}\]

\textbf{Fifth projection estimate.} Set \(w(v)=\mathbb E[\psi_5(S)\operatorname{sgn}(p(S)+vN)]\). For \(0\le v\le0.70\),

\[\certdisplay{  \|\Pi_5 h-w(v)\psi_5(S)\|^2\le D(l+\Delta),
 \qquad D=5.69.}\]

The price combines the loss incurred by changing the two signs with the loss from replacing \(K\) by \(N\). We will use smaller constants on four intervals.

\subsection{A positive integral and two insertions}\label{a-positive-integral-and-two-insertions}

For a unit cubic \(K\) write \(D(y)=\mathbb E(|K|-y)_+^2-\mathbb E(|N|-y)_+^2\). We derive the comparison of Galatan, equation (3.3) and Corollary 3.3 \cite{arx261229892} below from the same calculation as our two insertions. In particular \(0\le D(y)\le1\) for \(y\ge0\). For \(0<t<1\), \(q=1/t\), form independent complex Gaussian coordinates \(z_i\) with independent centered real and imaginary parts of variances \((q+1)/2,(q-1)/2\). Use \(q^3\) instead of \(q\) for one extra coordinate \(z_0\). With \(z'\) denoting the original coordinates put

\[\certdisplay{ \begin{aligned}
 H_c&=K(z')+iz_0,\quad Z=t^{3/2}H_c,\quad W_c=i t^{3/2}z_0,\\
 A&=t^2\left(\sum_i(\partial_iK(z'))^2-3\right),\quad T=|Z|^2+N^2 .
\end{aligned}}\]

The squares inside \(A\) are ordinary complex squares. Galatan\textquotesingle s identity is

\[\certdisplay{  \int_0^1 t\,\mathbb E[|A|^2 f(T)]\,dt
   =3\int_0^\infty f(s)D(\sqrt s)\,ds .}\]

It extends from continuous compactly supported tests to nonnegative measurable ones by equality of measures. For any smooth even \(G\) with bounded second derivative decreasing on the positive axis, Taylor expansion with the squared excess as remainder gives, for \(u=v^2\),

\[\certdisplay{  \Delta=u^2\int_0^1 t\,\mathbb E[|A|^2 k_0(uT)]\,dt,\qquad
 k_0(s)=-G'''(\sqrt s)/(12\sqrt s).}\]

Indeed the difference is \(\frac12\int_0^\infty v^3(-G'''(vy))D(y)\,dy\). For our \(G\), \(G''(p(s))=2\phi(s)/p'(s)\). Thus \(k_0\) is positive, decreasing and convex. To see the last two properties put \(U=p^{-1}(\sqrt s)^2\), \(w_0=(\ell+U)/(\ell+3)\), \(p_1=(\ell+3U)/(\ell+3)\). Then

\[\certdisplay{  s=Uw_0^2,\qquad
 k_0(s)=\frac{2\phi(\sqrt U)(1+6/(\ell+3U))}{12 w_0 p_1^2}.}\]

The factors are positive decreasing convex functions of \(U\), and \(U\) is increasing concave in \(s\).

For a transverse chaos \(Y\) of order \(j\) let \(B_j=t^{j/2}Y(z')\). The Hermite generating function shows that this substitution preserves its squared norm, with distinct orders orthogonal, since \(\mathbb E z_i^2=1\) and \(\mathbb E|z_i|^2=q\). We need the two identities

\[\certdisplay{ \begin{aligned}
 &\mathbb E[Y K g(K^2+N^2)]\\
 &\quad=\int_0^1 t\,\mathbb E[B_1\bar A Z(2g'(|Z|^2)+|Z|^2g''(|Z|^2))]\,dt,\\
 &\mathbb E[Y(f(uK^2)-\mathbb E f(uN^2))]\\
 &\quad=u\int_0^1 t^{3-j/2}\mathbb E[B_j\bar A L_u f(uT)]\,dt,\\
 &L_u f(s)=2f'(s)+(s-3u)f''(s)-2us f'''(s).
\end{aligned}}\]

The first uses \(j=1\), the second \(j=0,2,4\). Tests and the displayed derivatives may have polynomial growth.

To prove both formulas differentiate the expectation of \(Y(z')\) times a function of \(H_c,\bar H_c,q\) in \(\log q\). For weights \(w_i=1\), \(w_0=3\) on the extra coordinate, covariance differentiation gives the spatial part \(\sum_i w_i q^{w_i}\partial_i\bar\partial_i\). Gaussian integration by parts changes this in expectation to \(\sum_i w_i(\bar z_i\bar\partial_i-\bar\partial_i^2)\). Applied to the function this is \(3\bar H_c\partial_{\bar H_c}-t^{-2}\bar A\partial_{\bar H_c}^2\) by the Hermite eigenvalue equation. The first term cancels explicit differentiation if every \(\bar H_c\) occurs as \(q^{-3}\bar H_c\).

First take \(q^{-3}\bar H_c g(q^{-3}|H_c|^2)\). At \(q=1\) the imaginary term averages to zero. At infinity the scaled integrand \(t B_1\bar Z g(|Z|^2)\) tends to zero in mean. The second derivative and \(d\log q=-dt/t\) give the first formula. Next take \(u q^{-6}\bar H_c^2 g(uq^{-3}|H_c|^2)\), where for \(f(s)=e^{-ps}\), \(p\ge0\),

\[\certdisplay{  g(s)=-\int_0^p(1+2ul)e^{-ls}\,dl/\sqrt{1+2up}.}\]

At one, averaging over \(z_0\) integrates the derivative in \(l\) of \(\sqrt{1+2ul}\,e^{-luK^2}/\sqrt{1+2up}\). At infinity \(t^{3-j/2}\) forces the mean to zero. Direct differentiation at \(s=u|Z|^2\) gives

\[\certdisplay{  2g+4sg'+s^2g''=\frac{e^{-ps}(-2p+p^2s-2up^2+2up^3s)}
                       {\sqrt{1+2up}}=\mathbb E_N L_u f(s+uN^2).}\]

This yields the second formula. For general \(C^3\) tests cut off at increasing radii and approximate the cutoff as a function of \(e^{-s}\) in \(C^3[0,1]\) by polynomials, integrating approximations to its third derivative. The scaled variables have uniformly bounded moments of each fixed order by polynomial expansion, justifying these limits.

\textbf{The positive measure follows from the second insertion.} Take \(u=1\) and \(Y=\sum_i(\partial_iK)^2-3\). This is a sum of orders zero, two and four. In each order the product \(t^{3-j/2}B_j\) is just \(t^3\) times that component at \(z'\). Since \(Y\) has mean zero, summing gives

\[\certdisplay{  \int_0^1 t\,\mathbb E[|A|^2 L_1 f(T)]\,dt
 =\mathbb E[Y f(K^2)]=3\mathbb E F(K),\qquad
 F(x)=x\int_0^x f(r^2)\,dr-f(x^2).}\]

For the last equality integrate the gradient of \(K\) against the gradient of the primitive evaluated at \(K\). The Gaussian eigenvalue of \(K\) is three. In one dimension integration by parts gives \(\mathbb E F(N)=0\).

Take \(f(s)=e^{-ps}\) for \(p>0\). The function \(F\) is even and \(F'''(x)=4x L_1 f(x^2)\). Taylor\textquotesingle s formula at zero cancels the constant and quadratic terms because the variances agree. Thus

\[\certdisplay{  \mathbb E F(K)-\mathbb E F(N)
 =\tfrac12\int_0^\infty F'''(y)D(y)\,dy
 =\int_0^\infty L_1 f(s)D(\sqrt s)\,ds .}\]

To see that these tests suffice, let \(M(p)\) be the Laplace transform of the difference of the two measures in Galatan\textquotesingle s identity. Both have finite total variation by the fourth moments and the uniform second moment of \(A\). We just proved

\[\certdisplay{  p(1+2p)M'(p)+(2+3p)M(p)=0 .}\]

Hence \(p^2 M(p)/\sqrt{1+2p}\) is constant, necessarily zero by boundedness at zero. Equality of the measures follows by polynomial approximation in \(e^{-s}\). In particular continuity gives \(D\ge0\) everywhere, and \(D\le1\) follows from the second moment.

\subsection{Why the mixed cubic costs only a quadratic error}\label{why-the-mixed-cubic-costs-only-a-quadratic-error}

Use \(z=p^{-1}(x)\) locally and define

\[\certdisplay{  \chi(x)=-\sqrt2 z\phi(z)+\lambda_0(2\Phi(z)-1).}\]

The scalar shift inequality proved below holds for all real \(x,B,C,e\).

\[\certdisplay{ \begin{aligned}
 &\mathbb E\max\big(|p(S)|,|x+BS+C(\psi_2(S)+\lambda_0)+e\psi_3(S)|\big)\\
 &\quad\le G(x)+C\chi(x)+0.32\left((B-e/\sqrt6)^2+\frac{400e^2}{486}\right)
            +L_C C^2,
\end{aligned}}\]

where \(L_C=a_{.825}\), reduced to \(a_{.94}\) if \(|C|\le0.2249\). Condition on the transverse variables, setting \(x=vK\), \(C=s_e C_1\) and scaling the two odd coefficients by \(s_o\). Since \(B_2\) is centered and \((1+400/81)/6<1\), the odd cost integrates to at most \(0.32s_o^2m_o^2\). On \(|C_1|\le m_e t_0\) the reduced even cost gives exactly the stated saving, since \(C_1/m_e\) is normal when \(m_e>0\).

The first variation \(s_e\mathbb E C_1\chi(vK)\) survives. Independence of \(K,C_1\) would eliminate this term, but orthogonality alone does not. For any transverse unit linear form \(Y\) we show

\[\certdisplay{              |\mathbb E Y\chi(vK)|^2\le\beta(v)(\Delta+e_v).}\]

This suffices because \(u\sqrt{\beta(\Delta+e_v)}-\Delta\le\beta u^2/4+e_v\) with \(u=|s_e|m_e\). We may suppose \(v>0\).

For the covariance calculation only, use \(a=v^2\), \(r=t\) for the interpolation variable, \(V=Z-W_c\), \(W=W_c\) and \(k=k_0\). Define

\[\certdisplay{ \begin{aligned}
 j(s)&=\chi(\sqrt s)/\sqrt s,\qquad h_a(x)=\mathbb E[(j-2a j')(x+aN^2)],\\
 C_a(x)&=2h_a'(x)+xh_a''(x),\quad K_a(x)=\mathbb E k(x+aN^2),\\
 J_a(x)&=\begin{cases}
 0.95 K_a(x)+0.05 k(246a)& v\le0.38,\\
 K_a(x)+\mathbb E[0.02/(31+x+aN^2)^2]&v>0.38.
 \end{cases}
\end{aligned}}\]

All removable values are taken by continuity. In the first insertion use \(g(s)=v h_a(as)\). Since two independent squared normals sum to an exponential variable of mean two, integration by parts yields \(\mathbb E_N g(s+N^2)=v j(as)\). The left side becomes the desired covariance. On the right condition on the original inputs before squaring. With \(X=w+vW\), Cauchy-Schwarz in the remaining integral and \(\mathbb E|B_1|^2=1\) bound its square by

\[\certdisplay{ \begin{aligned}
 &R(v)\, v^4\int_0^1 r\,\mathbb E |A|^2 J_a(|vZ|^2)\,dr,\qquad
 R(v)=\int_0^1 r\,dr\ \sup_{w\in\mathbb C}
 \frac{|\mathbb E_W[X C_a(|X|^2)]|^2}{\mathbb E_W J_a(|X|^2)} .
\end{aligned}}\]

Indeed take \(w=vV\) in the conditional expectations. The factor multiplying \(R(v)\) is at most \(\Delta+e_v\).

We use two savings from averaging. Keep the interpolation parameter random, with density \(2t\) on \([0,1]\), and include it in the expectation below. With \(V=Z-W_c\) and with \(B=B_1\) formed from any unit linear test, we claim

\[\certdisplay{  \mathbb E |A|^2 T\le132\mathbb E|A|^2,\qquad
 \mathbb E |B|^2\frac{|Z|^2}{T}\le\frac{17}{19}.
 }\tag{M}\]

The first estimate limits the cost of the large values of \(T\). The second keeps the independent normal in the denominator. Dropping it would replace \(17/19\) by one.

To prove the first bound, use the scaled complex inputs \(\zeta_i=\sqrt t\,z_i\). Then \(\mathbb E|\zeta_i|^2=1\) and \(\mathbb E\zeta_i^2=t\) at fixed \(t\). Expand in Wick polynomials, the coefficients of \(\exp(\langle h,\zeta\rangle-t\sum h_i^2/2)\). Multiplying by the conjugate generating function and averaging gives the usual Hermite norm, independent of \(t\). Multiplying two unconjugated generating functions instead gives the factor \(\exp(t\sum h_i h_i')\). Thus every contraction of their tensors contributes one factor of \(t\).

In this notation \(V\) is a unit Wick cubic. Each \(t\partial_i K(z')\) is a Wick quadratic with fixed tensor. Hence \(A=A_4+tA_2\) with fixed tensors of the indicated orders. The constant terms cancel since \(\sum_i\mathbb E(\partial_i K)^2=3\) on real standard normals. Write \(x=\|A_4\|_2\) and \(y=\|A_2\|_2/\sqrt2\), so \(\mathbb E|A|^2=x^2+y^2\).

For a unit Wick polynomial of order \(b\) times \(V\), the term with \(l\) contractions has squared norm at most

\[\certdisplay{  t^{2l}\frac{(l!\binom bl\binom3l)^2(b+3-2l)!}{b!\,3!}.}\]

Indeed the binomial factors count the possible matchings, contraction obeys Cauchy-Schwarz and symmetrization is contractive. In descending output orders \(7,5,3,1\), the bounds before the powers of \(t\) are \((35,120,54,4)\) and \((0,10,18,3)\) for \(b=4,2\). Only equal output orders can contribute cross terms. Integrating with \(\mathbb E t^{2j}=1/(j+1)\) gives

\[\certdisplay{ \begin{aligned}
 \mathbb E|AV|^2&\le114x^2+\tfrac{47}2 y^2+2cxy\le130(x^2+y^2),\\
 c&=\sqrt2\left(\frac{\sqrt{1200}}2+\frac{\sqrt{972}}3+
                   \frac{\sqrt{12}}4\right)<40.5 .
\end{aligned}}\]

Here \(40.5^2<16(130-47/2)\). The independent \(W_c,N\) add two to the constant.

For the second estimate in (M), the same product bound at \(b=1\) gives \(\mathbb E|BV|^2\le4+3\mathbb E t^2=5.5\). In the probability measure with density \(|B|^2\) the mean of \(|Z|^2\) is therefore at most \(6.5\). The normal \(N\) remains independent. Cauchy-Schwarz applied to \(N^2=(N/\sqrt T)(N\sqrt T)\) in this measure gives

\[\certdisplay{  \mathbb E |B|^2\frac{N^2}T\ge
 \frac1{\mathbb E|B|^2N^2 T}\ge\frac1{6.5+3}.}\]

This proves (M).

For \(v\le .38\) the first bound of (M), convexity and monotonicity of \(k\) give the claimed comparison with \(\Delta\) by Jensen, even with \(132a\) in place of \(246a\). We keep the weaker value in \(J_a\) to match the exponential majorants below. For \(v>0.38\) apply Galatan\textquotesingle s identity to the added density and use \(D\le1\) to bound its contribution by \(3a\int_0^\infty 0.02/(31+s)^2\,ds=0.06a/31<e_v\).

The scalar verification of \(R(v)\le\beta(v)\) is given below. This proves the mixed estimate, subject to the two scalar checks.

\subsection{A joint test for the three transverse moments}\label{a-joint-test-for-the-three-transverse-moments}

For \(0\le v\le0.70\) put \(\zeta=v^2\). We claim

\[\certdisplay{  \|\Pi_5 h_v-w(v)\psi_5(S)\|^2\le 3.73\Delta.\qquad
                         }\tag{L1}\]

At \(v=0\) the left side vanishes. Otherwise test against \(\sum_{i=1,3,5}\psi_i(S)Y_i\) with \(Y_i\) of transverse grade \(j=5-i\) and \(\sum_i\|Y_i\|^2=1\). These are all relevant orders by oddness in \(S\). Integrating \(\psi_i(S)h_v\) over \(S\) gives \(f_i(\zeta K^2)\), where

\[\certdisplay{  f_i(s)=2\phi(z)H_{i-1}(z)/\sqrt{i!},\qquad z=p^{-1}(\sqrt s).}\]

This follows from \((H_{i-1}\phi)'=-H_i\phi\). The same three moments with \(N\) in place of \(K\) give the subtracted term when paired with the test, since only \(Y_5\) can have nonzero mean. In the second insertion set

\[\certdisplay{  \begin{aligned}
 \sigma_i&=(-1)^{(i-1)/2},\quad s=\zeta(|Z|^2+N^2),\\
 U_i&=\sigma_i\sqrt{i+1}\,t^{i/2}t^{j/2}Y_i(z'),\\
 D_i(s)&=\frac{\sigma_i L_\zeta f_i(s)}{\sqrt{(i+1) k_0(s)}} .
 \end{aligned}}\]

In that identity the test factor is \(t^{3-j/2}t^{j/2}Y_i(z')\). Thus the whole pairing is

\[\certdisplay{ \zeta\int_0^1\sqrt t\,\mathbb E[\bar A\sqrt{k_0(s)}\sum_i U_iD_i(s)]\,dt.}\]

The three components \(D_i\) can point in different directions at different values of \(s\). A single worst direction would be wasteful. Instead we dominate their outer product by a sum of matrices. After integration only the diagonal entries will matter.

Write \(z=v^2\) and \(D(s,z)\) for the three entries \(D_i\) in the proof of (L1), in order \(1,3,5\). At fixed \(s\) they are affine in \(z\) by the formula for \(L_z\). The projection table in the appendix, also given in \texttt{costs.tsv}, has rows consisting of \(1000z\), \(10r\) and the upper triangle in row order of \(10^5 M_r(z)\). Interpolate the matrices linearly between successive anchors in \(z\). The anchors are \(0,\allowbreak 0.012,\allowbreak 0.025,\allowbreak 0.08,\allowbreak 0.16,\allowbreak 0.28,\allowbreak 0.5\). All matrices are positive definite and

\[\certdisplay{  D(s,z)D(s,z)^\top \preceq
 \sum_{r\in\{0,0.7,2,4,8,16\}} e^{-rs} M_r(z) . }\tag{L2}\]

Here \(\preceq\) means that the difference is positive semidefinite. We give a polynomial certificate at each of the seven anchors below. Between anchors, the difference between the chord of the outer product and the outer product of the chord is \(\theta(1-\theta)(D_1-D_0)(D_1-D_0)^\top\) for endpoint vectors \(D_0,D_1\). This proves the inequality for all \(s,z\).

Apply scalar Cauchy-Schwarz to the integral preceding (L2). After removing its first factor \(\Delta\), the squared pairing costs at most \(\int_0^1\mathbb E|D^\top U|^2\,dt\). The displayed matrix bound is valid also for complex \(U\). Conditional on the original complex inputs, \(U^*M_rU\) is fixed and nonnegative. For each rate separately use the Gaussian integral conditional on \(z'\). The two random components added to \(Z\) have variances \((1\pm t^3)/2\) and translation can only reduce the integral. Include also the independent \(N\). Its upper bound is

\[\certdisplay{  [(1+2rz)((1+rz)^2-r^2 z^2t^6)]^{-1/2}.}\]

It depends only on \(t\). The Hermite generating function gives orthogonality and hence \(\mathbb E U^*M_rU=\sum_i (i+1)t^i(M_r)_{ii}\|Y_i\|^2\). The increasing upper bound has largest average at \(i=5\). Integrating with \(y=t^6\) and rationalizing the difference of square roots gives

\[\certdisplay{  w_r(z)=\frac{4}{\sqrt{1+2rz}(1+\sqrt{1+2rz})^2}.}\]

Thus we need only control \(\sum_r w_r(z)(M_r(z))_{ii}\) for each \(i\). There is a short way to check the diagonals without a fine grid. The weights are positive and convex. Indeed \(x\mapsto 4/[x(1+x)^2]\) is decreasing and log-convex on the positive axis, and the square root is concave. Replace each weight by its chord, keeping the matrix entry affine. The result is a quadratic.

Here are the details for reproducing the bounds. Divide each row of the table into \(n\) equal subintervals. For a subinterval \([l,h]\) let \(C(x,y)\) be the weighted sum with weights evaluated at \(x\) and matrices at \(y\). In each endpoint weight, round the square root down to six decimal places before evaluating the rational expression. These larger values still give upper chords. Put

\[\certdisplay{  A=C(l,l),\quad B=(C(l,h)+C(h,l))/2,\quad D=C(h,h).}\]

The quadratic at fraction \(t\) of this subinterval is \(A(1-t)^2+2Bt(1-t)+Dt^2\). Its maximum is \(\max(A,D)\) unless \(B>\max(A,D)\), when it equals \(A+(B-A)^2/(2B-A-D)\). The last three columns are the maxima rounded up in units of \(10^{-5}\).

{
\begin{longtable}[]{@{}rrrrrr@{}}
\TableHead{Upper bounds for the three maxima in units of \(10^{-5}\)}{\(10^4 l_{\rm row}\) & \(10^4 h_{\rm row}\) & \(n\) & \(i=1\) & \(i=3\) & \(i=5\)}
0 & 120 & 5 & 370428 & 370919 & 372946 \\
120 & 250 & 1 & 369655 & 369519 & 370928 \\
250 & 576 & 2 & 370995 & 370444 & 371376 \\
576 & 784 & 1 & 369517 & 368448 & 369375 \\
784 & 800 & 1 & 366200 & 364806 & 366087 \\
800 & 1156 & 3 & 366437 & 364850 & 366261 \\
1156 & 1444 & 1 & 365066 & 363099 & 364310 \\
1444 & 1600 & 1 & 361230 & 359650 & 360488 \\
1600 & 2500 & 2 & 361063 & 360303 & 361369 \\
2500 & 2800 & 1 & 354243 & 352969 & 353575 \\
2800 & 5000 & 2 & 360072 & 357630 & 360143 \\
\end{longtable}
}

In particular the maximum is below \(3.73\). The same table gives the four local improvements below. Numerical optimization selected the matrices.

\textbf{Checking (L2) by polynomial coefficients.} Only five intervals are needed, including the entire tail. The point is that a positive semidefinite matrix can be multiplied by any scalar lower bound on its exponential. We can choose a different polynomial for each rate before summing.

Write \(u=p^{-1}(\sqrt{s})^2\), \(E=\ell+3\), \(w=(\ell+u)/E\), \(p_1=(\ell+3u)/E\), \(s=uw^2\) and \(r_1=s'=wp_1\). Primes in this test denote \(u\) derivatives. Put \(h_i=H_{i-1}(\sqrt u)\) and \(d_i=(i+1)i!\), so \(d_i=2,24,720\). With \(\partial=d/du-1/2\) define

\[\certdisplay{  \begin{aligned}
 A_i&=\partial h_i,\qquad B_i=r_1\partial^2 h_i-r_1'A_i,\\
 C_i&=r_1^2\partial^3h_i-r_1r_1''A_i-3r_1'B_i,\\
 V_i&=\sigma_i\{2A_ir_1^4+(s-3z)B_ir_1^2-2zs C_i\}.
 \end{aligned}}\]

Indeed the first three \(s\) derivatives of \(e^{-u/2}h_i\), divided by \(e^{-u/2}\), are \(A_i/r_1,B_i/r_1^3,C_i/r_1^5\). Put \(S=\operatorname{diag}(\sqrt{d_i})\). Conjugating (L2) by \(S\) and clearing the positive denominator gives the equivalent inequality

\[\certdisplay{  w^9p_1^7(p_1+6/E)\sum_r e^{Q_r}SM_rS\succeq12\nu VV^\top,
 \qquad Q_r=u/2-rs.}\]

Round each diagonal of \(S\) down to ten decimal places to get \(S_0\). Use \(N_r=S_0M_rS_0-10^{-6}I\) on the left and \(.797885\) for \(\nu\) on the right. Indeed the entries of \(M_r\) have magnitude at most 25, so the rounding error has absolute row sums below \(3\cdot25\cdot54\cdot10^{-10}\). Both \(M_r\) and \(N_r\) pass the three leading minor tests at every anchor.

On \([a,b]\) retain only the listed rates and smaller ones. For rate zero set \(y=Q_0(a)\), and otherwise set \(y=Q_r(b)\). Let \(T_n\) denote the Taylor sum of the exponential through order \(n\). Replace \(e^{Q_r}\) by

\[\certdisplay{  10^{-11}\left\lfloor 10^{11}T_7(y/32)^{32}\right\rfloor T_n(Q_r-y).}\]

This is a lower bound since \(|y|\le16\), \(T_7(y/32)>0\) and odd Taylor sums lie below the exponential on the whole line. If the last factor is negative the assertion is immediate.

{
\begin{longtable}[]{@{}lrrrr@{}}
\TableHead{Truncation parameters and margins for the matrix estimate}{\textbf{Interval} & \textbf{Last rate} & \(n\) & \textbf{Degree \(m\)} & \textbf{Margin}}
\([0,.5]\) & 16 & 11 & 50 & \(.0001\) \\
\([.5,1]\) & 16 & 7 & 38 & \(.0005\) \\
\([1,2]\) & 8 & 9 & 44 & \(.01\) \\
\([2,3.5]\) & 2 & 3 & 26 & \(.02\) \\
\([3.5,\infty)\) & 0 & 7 & 24 & \(10^{-20}\) \\
\end{longtable}
}

For a finite interval, write the resulting left minus right at \(u=a+(b-a)t\) as \(\sum_{i=0}^m P_i t^i\). At each anchor and \(0\le j\le m\) form

\[\certdisplay{  C_j=\sum_{i=0}^j\binom{m-i}{j-i}P_i .}\]

These are the coefficients after setting \(t=x/(1+x)\) and multiplying by \((1+x)^m\). For the last interval simply take coefficients in \(x=u-3.5\). At all \(7(51+39+45+27+25)=1309\) positions the three leading minors of \(C_j\) minus the indicated margin times the identity are positive. The rational expansions are reproduced by \texttt{matrix\_cost.py}. Summing against \(x^j\) for \(x\ge0\) and using continuity at the right endpoints proves (L2).

For the projection estimate we will prove the paired error estimate with denominators \(1.96,5.60\). The weighted matrix diagonals need to be at most \(D-1.96\) and \(D\ge5.60\). We use \(D=5.69\) everywhere except on the following intervals where the matrix estimate is stronger.

{
\begin{longtable}[]{@{}lrr@{}}
\TableHead{Intervals where the diagonal estimate improves on \(D=5.69\)}{\textbf{Range of \(v\)} & \(D\) & \textbf{Checked diagonal ceiling}}
\(.24\) to \(.28\) & 5.66 & 3.696 \\
\(.28\) to \(.34\) & 5.64 & 3.665 \\
\(.34\) to \(.38\) & 5.62 & 3.652 \\
\(.38\) to \(.50\) & 5.60 & 3.615 \\
\end{longtable}
}

\subsection{Pairing sign errors at a common threshold}\label{pairing-sign-errors-at-a-common-threshold}

In this subsection only put \(D=\Pi_5(h-h_v)\) and split it into odd and even parts in \(S\) alone. We prove

\[\certdisplay{  \frac{\|D_o\|^2}{1.96}+\frac{\|D_e\|^2}{5.60}\le l.}\]

Consequently if \(\|\Pi_5 h_v-w(v)\psi_5(S)\|^2\le B\Delta\) with \(B\ge3.64\), then

\[\certdisplay{        \|\Pi_5 h-w(v)\psi_5(S)\|^2\le (1.96+B)(l+\Delta).}\]

Indeed \(h_v\) is odd in \(S\). Apply weighted Cauchy-Schwarz to the odd part with weights \(1.96,B\) and use \(1.96+B\ge5.60\) on the even part.

\textbf{Conditioning and changing basis.}

Condition off \(S\). Write \(y=vK\). Subtract the reference signs \(\operatorname{sgn}(p(s)+y)\) and \(\operatorname{sgn}(p(s)-y)\) from their responses. Reflect the first difference by \(s\mapsto-s\) and negate it. Both resulting differences are \(2\sigma(s)a_j(s)\) with \(\sigma(s)=\operatorname{sgn}(y-p(s))\), \(0\le a_j\le1\), \(j=1,2\), up to null sets. With \(d(s)=|p(s)-y|\) and \(d\mu(s)=\phi(s)\,ds\), their conditional cost is

\[\certdisplay{           L=\sum_{j=1}^2\int d(s)a_j(s)\,d\mu(s),\qquad \mathbb E L=l.}\]

The odd Hermite moments of \(h-h_v\) are the moments of \(\sigma(a_1+a_2)\). The even ones are those of \(\sigma(a_2-a_1)\).

For \(j=0,1\) transform the normalized Hermites by

\[\certdisplay{  b_j=\psi_j,\quad b_{j+2}=\frac{\psi_{j+2}+P\psi_j}{\sqrt{1-P^2}},
 \qquad b_{j+4}=\frac{\psi_{j+4}+Q\psi_{j+2}+U\psi_j}
                       {\sqrt{1-Q^2-U^2+2PQU}} .}\]

Use \((P,Q,U)=(.368,.271,-.168)\) for \(j=0\) and \((.413,.654,.050)\) for \(j=1\). The inverse transformation has rows of norm one. Thus the squared norm of either parity projection is bounded by the expectation of the sum of squares of the corresponding transformed moments. To see this, test against a unit vector \(\sum_i\psi_i(S)Y_i\) of that parity in grade five. The \(Y_i\) have distinct transverse grades \(5-i\). Applying the transpose inverse to their column preserves its expected squared norm by orthogonality. Now use Cauchy-Schwarz.

Form the vectors

\[\certdisplay{  u=(b_1,b_3,b_5)\sqrt{2/(.999\cdot1.96)},\qquad v_e=(b_0,b_2,b_4)\sqrt{2/(.999\cdot5.60)}.}\]

Put \(w_j=(u,(-1)^j v_e)\), and for a region \(A\) set

\[\certdisplay{  R_A=\frac{.999}{2}\left\|\sum_j\int_A \sigma(s)a_j(s)w_j(s)\,d\mu(s)\right\|^2,\qquad
 L_A=\sum_j\int_A d(s)a_j(s)\,d\mu(s).}\]

It suffices to prove \(R_{\mathbb R}\le L\). Costs on disjoint regions add in the following sense. If \(R_A\le c_A L_A\), triangle and Cauchy-Schwarz bound \(R_{\mathbb R}\) by \((\sum_A c_A)L\) for any partition. Reflection of \(s\) permits \(y\ge0\).

\textbf{The finite kernel test.}

Assume \(0\le y\le p(6)\) and restrict to \(A=[-7,7]\). We show \(R_A\le.999 L_A\). In other words the squared norm of the integral, before multiplying by \(.999/2\), is at most \(2L_A\).

Write \(U(s,t)=u(s)\cdot u(t)\) and \(V(s,t)=v_e(s)\cdot v_e(t)\). In the expanded square the signed kernel is \(\epsilon(U+V)\) on like labels and \(\epsilon(U-V)\) on unlike labels, with \(\epsilon=\sigma(s)\sigma(t)\). The average of their positive parts is

\[\certdisplay{  J_\epsilon=\max(0,\epsilon U,(\epsilon U+|V|)/2).}\]

The main freedom is to divide the cost of a pair between its two endpoints. Always charging the more distant endpoint can force too large a bound.

Use nodes \(s_j=j/22\) on \(A\), \(p_j=p(s_j)\), and choose \(i\) so \(p_i\le y\le p_{i+1}\) with \(0\le i<132\). On each mesh interval interpolate \(w_j\) linearly in \(p\), with the node values allowed to vary inside boxes enclosing the interpolation error. Equivalently add the same actual error to both endpoint vectors. Denote the resulting linear interpolation weights by \(\lambda_k(s)\), which are nonnegative and sum to one. They are independent of the label. All kernel bounds at node pairs below are uniform over their boxes. This permits interpolation in the two arguments separately, including when the errors depend on the arguments. In particular the upper bounds \(J^\epsilon_{jk}\) for \(J_\epsilon\) at nodes \(j,k\) also bound the average positive kernel after interpolation, by convexity.

\textbf{Within the three central intervals.} Call \([s_{i-1},s_{i+2}]\) near and the remainder of \(A\) far. Let \(\rho\) bound \(\phi/p'\) on the near region, using the largest value on its four nodes since this ratio decreases with \(|s|\). For each \(\epsilon\) take the sum \(C_\epsilon\) of two maxima of upper bounds, one for \((\epsilon(U+V))_+\) and one for \((\epsilon(U-V))_+\). Take each maximum over all near node pairs. The verifier \texttt{paired\_loss.py} checks \(\rho(C_++C_-)\le1\). For each label and side of the threshold let \(m\) be its near mass \(\int a_j\,d\mu\). Its contribution to \(L_A\) is at least \(m^2/(2\rho)\) by filling the closest distances at density \(\rho\). The near-near terms are bounded by \((C_++C_-)\sum m^2\) by \(2mn\le m^2+n^2\) on the symmetric four by four matrix. This is at most twice the near cost.

\textbf{Between regions.} For each far node \(j\) (including the two outer endpoints of the near region), let \(A_j,B_j\) bound the average positive kernel against the left and right parts of the near region. Use the maxima of \(J^\epsilon_{jk}\) over \(k=i-1,i,i+1\) on the left and \(k=i,i+1,i+2\) on the right, taking the sign of each part relative to \(j\). For each fixed outer label, replacing the inner \(a\)\textquotesingle s by one after taking positive parts bounds the two inner labels by twice the average positive kernel. Including both orders, the cross terms are therefore at most twice the far integral of the interpolant of

\[\certdisplay{             2\rho\big((y-p_{i-1})A_j+(p_{i+2}-y)B_j\big)}\]

against \(\sum a_j\,d\mu\) (sum over labels). Deduct this displayed quantity from \(|p_j-y|\), leaving \(c_j\). Distance interpolates exactly on the far region.

\textbf{Within the far region.} Let \(m_j\) now denote a positive upper bound on \(\int_{\rm far}\lambda_j\,d\mu\). Use \(J_{jk}=J^\epsilon_{jk}\) for the relative signs of the far nodes. The verifier constructs nonnegative numbers \(F_{jk}\) with

\[\certdisplay{      F_{jk}+F_{kj}=2m_jm_kJ_{jk},\qquad
     \sum_k F_{jk}\le m_j c_j.}\]

Checking at the two endpoints of the threshold interval suffices by linear interpolation of \(F\), since \(c_j\) is affine in \(y\). To obtain the allocation the verifier starts with equal charges and transfers excess to rows with unused capacity along paths of positive entries. The two identities and nonnegativity are checked directly afterwards.

Set \(\theta_{jk}=F_{jk}/(m_jm_kJ_{jk})\) at positive denominators, and one otherwise. By symmetry of integration we can multiply each interpolated pair in the expanded square by \(\theta_{jk}\) because \(\theta_{jk}+\theta_{kj}=2\). For each fixed outer label take positive parts and bound the inner \(a\)\textquotesingle s by one. The resulting sum over inner labels and inner nodes at outer node \(j\) is at most \(2\sum_k\theta_{jk}J_{jk}m_k\le 2c_j\). Integrating against the outer weights and masses proves the desired remaining bound.

\textbf{Rounding.} For a component \(f\) on a mesh interval of \(p\)-width \(h\), the verifier encloses the interpolation error by

\[\certdisplay{     \frac{h^2}{8}\sup\left|\frac{f''p'-f'p''}{(p')^3}\right|.}\]

Each node uses the larger bound from its adjacent intervals. Integrate \(\lambda_j\phi\) by ten midpoint panels per mesh interval. For mesh length \(H=1/22\), the absolute error is at most \(H(H/10)^2/24\) times the supremum of the absolute second derivative, bounded by \(\sup\phi\, [1+R^2+(2R\sup p'+\sup|p''|)/h]\) with \(R=\sup |s|\) there. Kernel, density and mass upper bounds are rounded up in units of \(10^{-12}\). The row budgets are rounded down in units of \(10^{-36}\).

\textbf{The two tails.}

Direct substitution gives \(\mathbb E\|w_j(S)\|^2<6.2\) and \(\|w_j(s)\|^2\le.02|s|^{10}\) for \(|s|\ge5\), using \(|H_i(s)|\le|s|^i\) there for \(0\le i\le5\). Gaussian integration by parts bounds \(\int_{|s|>r}s^{10}\,d\mu\) by \(9\) at \(r=5\) and \(.001\) at \(r=7\). Where \(d\ge D>0\), Cauchy-Schwarz gives \(R_A\le L_A \int_A\|w_1\|^2\,d\mu /D\). For \(y\le p(6)\) the omitted tail \(|s|>7\) has \(d>14\), so costs less than \(.001L_A\) on that tail.

For \(y>p(6)\) the part \(d\ge10\) costs at most \(.62\) times its own loss. The part \(2\le d<10\) requires \(s>5\), so costs at most \(.09\) times its loss. For \(d<2\) we have \(s>5.8\). In expanding the square order the points by \(d(t)\le d(s)\) and double. Then \(|s-t|<.4\) since \(p'>10\). The absolute kernel times the inner density in \(p(t)\) is at most

\[\certdisplay{  .02(6.2/5.8)^5 t^{10}\phi(t)/p'(t) < .02\cdot1.4\cdot.08}\]

by monotonicity past \(5.8\). The inner interval has length \(2d(s)\) and two labels. Including the ordering and prefactor, the cost is below \(.01\) times this part\textquotesingle s loss. The sum of the three coefficients is below one.

\subsection{A signed saving for the mixed cubic}\label{a-signed-saving-for-the-mixed-cubic}

The even shift is proportional to a linear form, while the threshold is a pure cubic in the same variables. They can be dependent. Their product still has mean zero. This allows a signed correction to the pointwise estimate. It reduces the worst average even though it charges more at some thresholds.

In the proof of the scalar shift inequality below write \(X\) for the scalar threshold (called \(x\) there), \(C\) for the even coefficient, \(c=C/\sqrt2\), and

\[\certdisplay{  U(s)=c(s^2-.64),\quad V_s=us+.45vs(s^2-2),\quad R^2=u^2+v^2 .}\]

Here \(u=B-e/\sqrt6\), \(v=20e/(9\sqrt6)\). In this subsection only, \(v\) has this scalar meaning. Write \(H(s,D)=\max(|D-U(s)|,|V_s|)-|D|+\operatorname{sgn}(D)U(s)\), with zero sign at zero. The additional estimate is

\[\certdisplay{  \mathbb E H(S,p(S)-X)
 \le .330R^2+.418c^2+.01XC+.00095X^2. }\tag{S}\]

On \(.213\le |C|\le .370\) replace \(.418\) by \(.358\). In terms of \(C^2\) these two prices are \(.209\) and \(.179\).

We prove (S) in the scalar verification below. Return to the Gaussian variables and let \(u\) denote the tested transverse scale. Set \(X=uK\) and \(C=s_e C_1\). The new linear charge integrates to zero since \(\mathbb E[K C_1]=0\). The quadratic threshold charge is \(.00095u^2\). The original first variation \(C\chi(X)\) is still present and is paid in full using \(\beta(u)/4\) and \(e_u\). The odd square integrates to at most \(s_o^2m_o^2\) by centering of \(B_2\). Thus (S) gives the cost pair \((.330,.209+\beta(u)/4)\) with the extra threshold charge. The calibrated estimate without this charge is better close to zero.

Write \(\sigma_C=|s_e|m_e\) and \(M(t)=\mathbb E[Z^2{\bf1}_{|Z|\le t}]\) for a standard normal \(Z\). With \(a_0=.32/(2\cdot.94^2)\), \(a_1=.32/(2\cdot.825^2)\), \(r_0=1+\sqrt{1-a_0/a_1}\), the calibrated estimate gives odd cost \(.32\) and even cost at most

\[\certdisplay{  a_1+\beta(u)/4-(a_1-a_0)M(t)
 -2a_1\int_t^{r_0t}(r_0t-z)^2\phi(z)\,dz}\]

for any \(t\ge0\) with \(\sigma_C t\le.2249\). This follows by interpolating the convex shift remainder between the two available quadratics at the two endpoints of \(T\le |C|\le r_0T\) with \(T=\sigma_C t\). Indeed \(a_1 C^2-a_1(r_0T-|C|)^2\) is affine on each side, touches the unrestricted bound at \(r_0T\) and equals \(a_0T^2\) at \(T\). If \(\sigma_C=0\) the even cost vanishes. For (S) the new saving in the even coefficient is

\[\certdisplay{  .030\{M(.370/\sigma_C)-M(.213/\sigma_C)\}.}\]

This last saving is smallest at an endpoint of any closed interval of positive scales. Its derivative has the sign of \(.213^3\phi(.213/\sigma_C)-.370^3\phi(.370/\sigma_C)\). The ratio of the positive terms decreases from infinity to a value below one as \(\sigma_C\) increases.

\subsection{Three supporting lines for the normal comparison}\label{three-supporting-lines-for-the-normal-comparison}

The exclusions below need upper bounds on \(F(u)\) over entire intervals. The useful variable is the variance \(t=u^2\). The useful quantity is the \textbf{square} of the expected absolute value. We give the argument for a class of densities.

\begin{statementblock}{Lemma}{density}{Comparison of symmetric densities}
Suppose \(X\) has finite first moment and a positive even density proportional to \(e^{-V(x^2)}\), with \(V\) differentiable, increasing and concave on \([0,\infty)\). For an independent standard normal \(N\), both

\[\certdisplay{  f(t)=\mathbb E|X+\sqrt t N|\quad\text{and}\quad f(t)^2}\]

are concave for \(t\ge0\).

\end{statementblock}

\textbf{Proof.} Write \(g_t\) for the density after adding the normal. At \(t>0\) the heat equation and integration against the absolute value give \(f'(t)=g_t(0)\) and \(2f''(t)=g_t''(0)\). Equivalently, differentiate the Gaussian expectation at each fixed \(X\) and then average. The derivatives are bounded uniformly in \(X\) on compact subintervals of positive times.

Let \(Y\) have the law of \(X\) reweighted by \(e^{-X^2/(2t)}\), and write \(m=\mathbb E Y^2\). Its negative logarithmic derivative is \(y h(y^2)\) with \(h=1/t+2V'\) decreasing. Integration by parts gives \(\mathbb E[Y^2h(Y^2)]=1\), so \(m<t\). For \(j\ge1\),

\[\certdisplay{  (2j-1)\mathbb E Y^{2j-2}
 =\mathbb E[Y^{2j}h(Y^2)]\le \mathbb E Y^{2j}/m .}\]

Indeed under the probability weight \(Y^2/m\), the increasing function \(|Y|^{2j-2}\) and the decreasing function \(h(Y^2)\) have nonpositive covariance. Hence every even moment of \(Y\) dominates that of a centered normal of variance \(m\).

Now put \(\kappa=(t-m)/t^2\). Expanding the hyperbolic cosine with nonnegative terms gives

\[\certdisplay{  \frac{g_t(x)}{g_t(0)}
 =e^{-x^2/(2t)}\mathbb E\cosh(xY/t)\ge e^{-\kappa x^2/2}.}\]

The quadratic terms agree. Thus \(g_t''(0)=-\kappa g_t(0)\), while integration against \(|x|\) gives \(f(t)\ge2g_t(0)/\kappa\). These are exactly the signs needed for \(f''\le0\) and \((f^2)''=2g_t(0)^2+f(t)g_t''(0)\le0\). Continuity includes \(t=0\).

For \(X=p(S)\), put \(c_0=1/(\ell+3)\) and \(z=p^{-1}(\sqrt s)^2\). Then \(s=z(1-3c_0+c_0z)^2\), so \(z\) is increasing and concave in \(s\). The negative log density, up to a constant, is \(z/2+\log(1-3c_0+3c_0z)\). The lemma applies and \(f(t)=F(\sqrt t)\).

Here are the three tangencies we need. Each entry in the last two columns is accurate within \(.000005\).

{
\begin{longtable}[]{@{}rrrrr@{}}
\TableHead{Three tangencies for \(f\)}{\(u\) & \textbf{step \(h\)} & \textbf{strip width \(\delta\)} & \(f(u^2)\) & \(f'(u^2)\)}
.25 & .20 & .60 & .748160 & .526440 \\
.56 & .28 & .80 & .864316 & .415661 \\
.85 & .32 & .90 & 1.016004 & .336012 \\
\end{longtable}
}

The tangent lines to \(f^2\) in row order, rounded upwards for \(t\ge0\), give

\[\certdisplay{  f(t)^2\le\min\{.51056+.78776t,\ .52177+.71856t,\ .53902+.68282t\}.}\]

The last row also gives \(f(t)\le.7733+.33602t\).

\textbf{Checking the table.} Write

\[\certdisplay{  Q(x)=(x^2+p(x)^2/u^2)/2,\qquad
 B(x)=(1+c_0(x^2-1))p'(x)+u^2 .}\]

For each row use just nine terms

\[\certdisplay{  \frac h{\pi u}\sum_{j=0}^8{}' e^{-Q(jh)}(2B(jh),1),}\]

with half weight at zero. The corresponding integral over the positive half-line equals \((f,f')\). Indeed integrate \(p(x)\phi(x)\) using the primitive \(-(1+c_0(x^2-1))\phi(x)\) after conditioning on \(S\), and use the normal density at zero for \(f'\). The finite sums agree with the table within \(.000001\). For a rational check put \(z=Q(jh)/32<.625\). Enclose \(e^z\) by its Taylor sum through order ten and that sum plus twice the next term. Take reciprocal thirty-second powers and use \(3.1415926<\pi<3.1415927\).

At \(j=9\) one has \(Q>18\), \(B<10\) in all three rows. Each further increment of \(Q\) exceeds eight by convexity and the first difference. The ratio of successive \(B\) values is at most \((10/9)^4\). Thus the omitted sum costs less than \(.000001\).

For the infinite trapezoidal rule shift the Fourier integral to height \(\pm\delta\). In \(\operatorname{Re}Q(x+i\delta)\) the constant is above \(-1.4\), the quadratic coefficient exceeds \(.4\) and the quartic and sextic coefficients are positive by substitution. Also \(|B(x+i\delta)|\le2+.5x^2+.04x^4\). Thus the integrals of the absolute values on either edge, with full-line factors \((2B,1)/(2\pi u)\), are below \(50\) by Gaussian moments. The positive leading term ensures decay throughout the strip. Poisson summation bounds the error by \(100/(e^{2\pi\delta/h}-1)<.000003\). This proves the table.

\subsection{Excluding large cubic projections}\label{excluding-large-cubic-projections}

Return to the fixed constants in the theorem. Put \(\nu=\sqrt{2/\pi}\), \(P=\mathbb E|h|=1-\mathbb E|k|\). We first prove

\[\certdisplay{  z\le\nu-\frac{3P^2}{8\nu},\qquad z^2\le\nu^2(1-\alpha^2).}\]

For a normalized cubic \(Y\) along \(\Pi_3 k\) and \(u>0\), \(2uYk\le Y^2-(|Y|-u)_+^2+u^2|k|\) by checking \(k=0,\pm1\). In expectation Galatan\textquotesingle s squared excess comparison permits replacing the excess by that of \(N\). Its difference from \(\mathbb E(|N|-u)^2\) is at most \(\nu u^3/3\) by the density bound. Thus \(z\le\nu-uP/2+\nu u^2/6\). Minimize in \(u\). For the second inequality take \(Q_n=n^{-1/2}\sum_{i=1}^n\psi_2(N_i)\) on independent fresh normals. The bounded function \(k+h\operatorname{sgn}(Q_n)\) has cubic projection of norm at most \(\nu\) by the same comparison (or its absolute moment corollary). Its coefficient along \(S Q_n\) is \(\alpha\mathbb E|Q_n|\), orthogonal to the original cubic variables. Its projection onto those variables tends to \(\Pi_3 k\), since \(\mathbb E\operatorname{sgn}(Q_n)\to0\). The central limit theorem and uniform integrability give \(\mathbb E|Q_n|\to\nu\), proving the claim.

Use \(V_0=V\) and suppose \(W\ge V_0\). The two estimates below bound

\[\certdisplay{  c_5\le U-i\alpha^2-jy^2-nz^2 .}\]

For the outer region take \((U,i,j,n)=(1.586,1,1,9/4)\). Indeed \(p_h=\mathbb E|h|\) satisfies \(p_h+9z^2/4\le1.586\) by the agreement bound. To see the numerical bound, set \(f(P)=P+(9/4)(\nu-3P^2/(8\nu))^2\). Then \(f'=1-27P/8+81P^3/(64\nu^2)\). On \([0,.5]\) use concavity and the tangent at \(.315\). Direct substitution with \(3.141592<\pi<3.141593\) gives \(f(.315)<1.585\) and \(-.001<f'(.315)<0\). On \([.5,1]\) the derivative is convex and negative at both endpoints. Now \(\|\Pi_5 h\|^2\le p_h-\alpha^2-y^2\) by Parseval.

\textbf{What a sign loses in ten steps.} For the inner region take

\[\certdisplay{  (U,i,j,n)=((4/5)c^{-5},c^{-4},c^{-2},c^{-2}).}\]

For either odd sign \(f\), couple eleven copies of the input at angles \(\theta_s=s\pi/10\), \(0\le s\le10\). For each coordinate take the scalar product of an independent standard Gaussian two-vector with \((\cos\theta_s,\sin\theta_s)\). The two endpoint signs are opposite. At least one adjacent pair disagrees on every path outside a null set. Each adjacent pair has the same law, with correlation \(c\) on that input for \(c=\cos(\pi/10)\). By the Hermite generating function, the expected adjacent sign product is

\[\certdisplay{  \sum_{j'\ge1}c^{j'}\|\Pi_{j'} f\|^2\le1-2/10 .}\]

This also holds for countably many inputs by \(L^2\) approximation. Average over \(f,g\) and keep grades one, three and five. The mean squared projection at each grade is the sum of the two squared projections of \(h,k\). Divide by \(c^5\) and use \(c^2=(5+\sqrt5)/8\) to obtain the inner estimate.

Write \(W_0=c_1-a c_3\). For either choice put \(s_0=1-ib\), \(a_0=s_0(a-r^2)\), \(y_0=(j+ia)b+d\), \(C=V_0-bU\). Then

\[\certdisplay{  \begin{aligned}
 W&\le bU+s_0 W_0+((ia-n)b+d)z^2-y_0y^2\\
  &\le bU+s_0 Hx^2-a_0g_0^2+(a+d-nb)z^2-y_0y^2 .
 \end{aligned}}\]

Since \(z\le\nu\), the case \(x=0\) is excluded by the outer estimate. If \(z=0\) use a free unit direction, adjoining independent normals as needed. For \(T=1.24\) and the outer constants put \(\tau=C/\nu^2-a-d+9b/4>0\). If \(t=az/x\ge T\), use \(z^2\le\nu^2(1-\alpha^2)\) on the term with coefficient \(C/\nu^2\) and \(z^2\ge T^2 x^2/a^2\) on the term with coefficient \(-\tau\). Maximizing in \(g_0\) gives

\[\certdisplay{  W-V_0\le x^2\left(s_0H-\frac{\tau T^2}{a^2}-C-\frac{y_0r^2}{a^2}
     +\frac{(Cr+y_0r/a)^2}{a_0+Cr^2+y_0}\right)<0 .}\]

For \(t\le T\) rescale the two parts of the cubic separately. With \(M_0=M_o+M_e\) we know both pairings

\[\certdisplay{  \mathbb E[vKk]=xv^2/a,\qquad \mathbb E[M_0 k]=xm^2/a .}\]

Our estimate is affine in \(m_e^2\) at fixed \(m^2\), so we test the pure odd and pure even endpoints. Test \(\rho vK+q(M_0+b_1)\) as partner of \(p(S)\), with \(u=\rho v\). Specifically, add twice \(x\) times the support bound minus the actual pairing to \(W_0\le Hx^2-(a-r^2)g_0^2+az^2-\|\Pi_1 k\|^2\). The translation costs at most \(0.0648q^2x^2m^2\) since \(-\|\Pi_1 k\|^2-2xq\mathbb E b_1 k\le x^2 q^2\|b_1\|^2\). Use (S). The support costs \((e_u+.00095u^2)+Lq^2m^2\) at \(u\). In the formulas below take \((L,\tau)=(.330,0)\) for odd and \((.209+\beta(u)/4,.0648)\) for even. Complete the square in \(a_0g_0^2+y_0y^2\) to obtain

\[\certdisplay{ \begin{aligned}
 W&\le bU+s_0[2x(F(u)+e_u+.00095u^2+Lq^2m^2)-x^2\mathcal J],\\
 \mathcal J&= H+\frac{a_0 y_0 r^2}{s_0(a_0+y_0)a^2}
    +\left(\frac1a-\frac{(ia-n)b+d}{s_0a^2}\right)(v^2+m^2)\\
 &\quad+\frac{2(\rho-1)}a v^2+
   \left(\frac{2(q-1)}a-\tau q^2\right)m^2 .
\end{aligned}}\]

For exclusion it suffices that \(\sqrt{C\mathcal J/s_0}\) exceed the coefficient of \(2x\) inside the brackets. The difference is concave in \(m^2\), so test the endpoints. Put \(t=u^2\) and \(v=u/\rho\). The table lists those endpoints individually. Inner rows use \(\rho=1\), outer rows \(\rho=111/124\).

{
\begin{longtable}[]{@{}llrlrr@{}}
\TableHead{Endpoint checks for the two caps}{\textbf{Cap} & \(u\) & \(q\) & \(m^2\) & \(k\) & \textbf{Margin in millionths}}
inner & \([0,.79]\) & 1.23 & \(.065\) & .0365 & 260 \\
inner & \([0,.79]\) & 1.23 & \(.16\) & .094 & 2400 \\
inner & \([0,.79]\) & .98 & \(.16\) & .060 & 4900 \\
inner & \([0,1.1]\) & .98 & \(1.1^2-v^2\) & & 8400 \\
inner & \([.79,1.1]\) & .98 & \(0\) & .002 & 540 \\
outer & \([0,.98]\) & .89 & \(1.1^2-v^2\) & & 3500 \\
outer & \([0,1.11]\) & .89 & \(1.24^2-v^2\) & & 3100 \\
outer & \([.98,1.11]\) & .89 & \(0\) & .003 & 9600 \\
\end{longtable}
}

For \(u\le.79\) on the inner cap, the first two rows cover the interval between \(.065\) and \(.16\), then rows three and four cover the rest. For \(u\ge.79\) use rows four and five. On the outer cap the change at \(.98\) occurs before \(1.1\rho\), so testing down to zero after the change only enlarges the domain.

\textbf{How to check the margins.} Put \(E=.00295t+Lq^2m^2\). This includes both additive errors. In the first three rows split at \(.38\), use \(\beta=.457,.441\) on the two pieces, respectively, and let \(T\) be the first and second affine bounds on \(f^2\), respectively. In all other rows take \(\beta=.457\), and use the third affine bound when needed. The last column rounds down a strict lower bound on

\[\certdisplay{  \frac{C\mathcal J}{s_0}-
 \begin{cases}
 (1+k)T+(1+1/k)E^2 &\text{if }k\text{ is listed},\\
 (.7733+.33602t+E)^2 &\text{otherwise}.
 \end{cases}}\]

In either case the subtracted term dominates \((F(u)+E)^2\) by the supporting lines and weighted Cauchy-Schwarz. Both \(\mathcal J\) and \(E\) are affine in \(t\) on each piece. Thus the displayed difference is concave. Substitute the two endpoints and both choices of \((L,\tau)\) to reproduce each entry. This proves \(v<.79\) and \(m^2<.065\).

Thus throughout the remaining calculation \(v<.79\), \(m^2<.065\). Define \(u=\min(v,.70)\). The case \(x=0\) is already excluded. We have \(x\le\mathbb E|p|/H=\nu(1-r/\sqrt6)/H<.79\). The simple bound

\[\certdisplay{  W\le b+Hx^2+(a+d)x^2(v^2+m^2)/a^2}\]

then forces \(x>.31\), and \(x>.50\) if \(v\le.271\) and \(m^2\le.0008\). For any \(w\ge0\) the known pairings give \(x(H+wv/a)\le F(w)\) by the unshifted support estimate. Thus \(x\) is at most \(.753,.748,.743\) respectively for \(v\ge .25,.27,.29\), taking \(w\) equal to the corresponding endpoint and using the first supporting line for \(F^2\).

\subsection{Three uses of the support inequality}\label{three-uses-of-the-support-inequality}

For the projection estimates use \(u\) as transverse scale. Keep \(v\) in the actual squared cubic norm. Start with

\[\certdisplay{ \begin{aligned}
 W&\le\alpha^2-(a+d)y^2+(a+d)z^2-\|\Pi_1k\|^2+bc_5,\\
 c_5&\le2\mathbb E[\sigma\psi_5 h+\lambda u\psi_2 K k]
       -\sigma^2+\lambda^2u^2+\|\Pi_5h-\sigma\psi_5\|^2 .
\end{aligned}}\]

The second line expands the positive square and bounds the negative square using the unit fifth-order direction \(\psi_2(S)K\).

The negative square in the longitudinal cubic moment \(y\) allows an additional test on \(\psi_3(S)\). Set \(P=300\), take \(\epsilon>0\) and allow \(\lambda,Y_0,U\) and \(\kappa\) to vary by band, and put

\[\certdisplay{  P_1=p+\epsilon(\sigma\psi_5+\kappa\psi_3),\qquad
 R_1=1+\epsilon(Y_0+\lambda\psi_2),\qquad
 G_1(u)=\mathbb E|P_1(S)+uR_1(S)N|.}\]

The first test controls both mixed components. The second pays for the fifth-degree terms. Its weight \(b/\epsilon\) grows when \(\epsilon\) shrinks, leaving less of the first test to control the mixed components. This is the difficult trade near \(v=.257\).

\textbf{One test serves two purposes.} Test \(P_1\) against

\[\certdisplay{  u R_1 K+\gamma_o s_o M_o+\gamma_e s_e(M_e+b_1).}\]

Use the same shifts \(s_i\) in the first field, there with both factors one. A cost \(L_i/\gamma_i\) on the second field\textquotesingle s squared shift suffices to give back \(\gamma_i b/\epsilon\) units of support weight, separately for each component. For \(\gamma_i=0\) omit that shift. The choices are \((0,0)\), \((.10,0)\) and \((.50,.427)\).

\subsection{Why the weights add}\label{why-the-weights-add}

Let \(P=300\) and \(D\) denote the combined projection constant. Set

\[\certdisplay{  \xi=b(1/\epsilon-U+PD/(2(P-1))),\qquad
 \xi_i=\xi-\gamma_i b/\epsilon,\qquad Z_i=x-\xi_i.}\]

There are three contributions to the unshifted field. First, by the projection estimate and weighted Cauchy-Schwarz,

\[\certdisplay{  \|\Pi_5h-\sigma\psi_5\|^2
 \le P(w(u)-\sigma)^2+\frac{PD}{P-1}
       (F(u)-\mathbb E[p(S)h+uKk]).}\]

This accounts for weight \(w_*=bPD/(2(P-1))\). Add twice the support gap for the shifted fifth-degree field of weight \(b/\epsilon\) and twice the support gap for the shifted base field of weight \(x-\xi\). All weights are positive by localization and the checks \(\xi<.31\) except on the double-shift rows, where \(\xi<.50\). Their sum is \(x+bU\). The three unshifted pairings together contribute \(-2(x+bU)x(H+uv/a)\). The terms with \(\sigma,\lambda\) cancel the linear tests in the fifth estimate.

The transverse displacement also subtracts \(2bY_0xuv/a\). Subtract \(2b\kappa y\) for the extra longitudinal term. Put \(D_*=a+d-r^2>0\). At fixed \(\alpha+ry=Hx\) the exact cost comes from

\[\certdisplay{  \alpha^2-(a+d)y^2-2b\kappa y
 =(Hx)^2+\frac{(Hxr+b\kappa)^2}{D_*}
   -D_*\left(y+\frac{Hxr+b\kappa}{D_*}\right)^2 .}\]

Drop the final negative square. In the other two fields, the weights of the linear mixed pairings sum to \((x-\xi)s_i+(b/\epsilon)\gamma_i s_i=Z_i s_i\). Their quadratic costs sum to at most \(Z_i L_i s_i^2\). Complete the negative first-degree square \textbf{once}, after adding the translations. It costs at most \(.0648 Z_e^2s_e^2m_e^2\). Thus with \(\tau_o=0\), \(\tau_e=.0648\) the terms depending on component \(i\) are bounded by

\[\certdisplay{  m_i^2\left((a+d)x^2/a^2-2Z_i s_i x/a+
               (2L_i Z_i+\tau_i Z_i^2)s_i^2\right).}\]

Choose \(s_i=x/[a(2L_i+\tau_i Z_i)]\). Substitution gives (L3) below. The other terms still use \(\xi\). In particular the additive error \(E_u\) of the first field costs \(2(x-\xi)E_u\). The extra shifts of the fifth-degree field are used only where \(E_u=0\).

Here \(E_u=e_u\) for the calibrated estimate and \(E_u=e_u+.00095u^2\) for (S). Set \(F=F(u)\) and \(G_1=G_1(u)\).

The 94 rectangles in the appendix give 386 chords. The file \texttt{rectangles.tsv} expands the shift choices as follows. Each row gives the two \(m^2\) endpoints in units of \(10^{-5}\), the two \(v\) endpoints in thousandths, the maximum chord length \(h'\) in ten-thousandths, \(100D\), \(1000\gamma_o\), \(1000\gamma_e\), \(10^5 L_e\) and \(10^5(\epsilon,\lambda,\kappa,Y_0,U)\). Start at the left \(v\) endpoint and take steps of \(h'\), shortening the last one if necessary. The rectangles may overlap. They need only cover the domain. To check this, sort all \(m^2\) endpoints together with \(0,.065\). For each successive pair, the rows containing both must cover \([0,.70]\) in \(v\). Sorting those intervals by left endpoint tests this without any spatial grid. Set

\[\certdisplay{ \begin{aligned}
 D_*&=a+d-r^2,\\
 F_*&=F+E_u+b\kappa Hr/D_*-b(UH+(U+Y_0)uv/a),\\
 J_*&=2H-H^2/(1-r^2/(a+d))+2uv/a-(a+d)v^2/a^2,\\
 I&=2(G_1-F)/\epsilon+2UF+\lambda^2u^2-\sigma^2+P(w(u)-\sigma)^2 .
\end{aligned}}\]

Here \(w\) is the unperturbed fifth moment defined above. Check the two pure splits \(i=o,e\) using

\[\certdisplay{  W\le 2xF_*-x^2J_*+b^2\kappa^2/D_*+bI-2\xi E_u+
 \frac{m^2x^2}{a^2}\left(a+d-\frac{x-\xi_i}{2L_i+\tau_i(x-\xi_i)}\right). }\tag{L3}\]

For the even shift we use the upper bound

\[\certdisplay{  |s_e|m_e\le\frac{x_{\max}\sqrt{m^2_{\max}}}{a(2L_e+.0648(x_{\max}-\xi_{\max}))}.}\]

Use \(\xi_{\max}=.50\) for the double shift, \(.31\) otherwise. The expression increases in \(x\) and \(\xi_e\le\xi\).

For \(m^2\le.009\) use \(L_o=.32\). For \(.009\le m^2\le.024\) use \(L_o=.330\) with the extra signed error. The following argument verifies the corresponding even prices. For \(.024\le m^2\le.065\) use (S) directly with \(L_e=.209+\beta(u)/4\). At boundaries apply each estimate on its own side.

\subsection{One polynomial for the Gaussian saving}\label{one-polynomial-for-the-gaussian-saving}

Large \(t\) makes the calibrated price cheaper. We need an upper bound on the price for many choices of \(t\), some with little slack. Choosing the point of tangency exactly makes the first derivative particularly simple. Write \(A=a_1\), \(B=a_0\), \(R=r_0\) as in the calibrated estimate and set

\[\certdisplay{  D(t)=A+.457/4-(A-B)M(t)-2A\int_t^{Rt}(Rt-z)^2\phi(z)\,dz .}\]

At the moving lower endpoint \(A(R-1)^2=A-B\). The two boundary terms cancel. Consequently

\[\certdisplay{  \begin{aligned}
 D'(t)&=-4AR\int_t^{Rt}(Rt-z)\phi(z)\,dz\le0,\\
 D^{(4)}(t)&=4ARt\phi(t)\,b(t^2),\\
 b(q)&=(R-1)q-4R+3+R^4e^{-(R^2-1)q/2}.
 \end{aligned}}\]

The function \(b\) is convex. At \(t=1.44,2.07,2.35\) its values at \(t^2\) are below \(-.52,-.48,-.09\), respectively. The factor \(4ARt\phi(t)\) decreases here and exceeds \(.21\) at \(1.75\) and \(.134\) at \(2.07\). Thus \(D^{(4)}/24\) is at most \(-.004\) through \(1.75\), at most \(-.0025\) through \(2.07\) and nonpositive through \(2.35\), starting at \(1.44\).

For \(1.44\le t\le2.35\) put \(z=t-1.75\) and \(s_+=\max(s,0)\). Taylor\textquotesingle s formula with integral remainder gives

\[\certdisplay{  \begin{aligned}
 D(t)\le P(t)={}&.310360-.026349z+.014070z^2+.002721z^3\\
 &-.0025z^4-.0015(-z)_+^4+.0025(t-2.07)_+^4 .
 \end{aligned}}\]

The last term ends the fourth derivative charge at \(2.07\). Here are details for checking the four coefficients at a single point. At \(t=7/4\) put \(y=Rt\), \(J=\int_t^y\phi\). The integral in \(D\) is \((1+y^2)J+(t-2y)\phi(t)+y\phi(y)\), and the one in \(D'\) is \(yJ-\phi(t)+\phi(y)\). Further,

\[\certdisplay{  \begin{aligned}
 D''/(4AR)&=(R-1)t\phi(t)-RJ,\\
 D'''/(4AR)&=(2R-1-(R-1)t^2)\phi(t)-R^2\phi(y).
 \end{aligned}}\]

To the nearest millionth, \(D^{(j)}(7/4)/j!\) for \(j=0,1,2,3\) are \(.310358,\allowbreak -.026349,\allowbreak .014070,\allowbreak .002721\). The extra two millionths cover rounding since \(|z|\le.60\). To reproduce these numbers use \(M(x)=2\int_0^x\phi-2x\phi(x)\) and

\[\certdisplay{  \int_0^x\phi=x\phi(x)\sum_{j\ge0}\frac{x^{2j}}{(2j+1)!!}.}\]

Differentiate to check the identity. Through \(x=2.59\) the tail after \(j=22\) inside the sum is below \(2\cdot10^{-11}\) by the ratio test. For all exponentials here one may bound \(e^w\) for \(0\le w\le8\) by summing through degree 38 and adding at most twice the next term, then reciprocate for negative exponents.

\textbf{Applying the polynomial.} Write \(h=m^2_{\max}\) and \(X=x_{\max}\) using the left \(v\) endpoint. At \(h=.0008\) even \(X=.79\) and \(\xi_{\max}=.50\) allow \(t=3.9\). The elementary bound \(\int_t^\infty\phi\le\phi(t)/t\) gives

\[\certdisplay{  B+.457/4+2(A-B)(t+1/t)\phi(t)<.29542 .}\]

This ignores the entire interpolation saving, as required for the two shifts below. For \(.0008<h\le.009\) take

\[\certdisplay{  t=10^{-4}\left\lfloor
 10^4\,\frac{.2249a(2L_e+.0648(X-.31))}{X\sqrt h}
 \right\rfloor .}\]

Rounding down preserves \(\sigma_C t\le.2249\). For \(h=.002\) take just \(t=2.85\). The same tail bound gives \(.29771\) before interpolation. Over \([t,t+.4]\) the integrand \((Rt-z)^2\phi(z)\) is convex, since both factors are positive, decreasing and convex. The midpoint bound saves at least \(2A(.4)(Rt-3.05)^2\phi(3.05)>.00097\), giving \(D(t)<.297\). For \(h=.003\) take \(t=2.35\) and use \(P(2.35)<.300\).

In the remaining rows \(1.44\le t\le2.07\). Substitution in \(P\) gives \(L_e-P(t)>.000004\) for the twenty distinct triples \((h,X,L_e)\). The smallest margin occurs at \((.004,.79,.30360)\). Squaring the bounds for the floor gives \(2.0604\le .2249a(2L_e+.0648(X-.31))/
(X\sqrt h)<2.0605\), so \(z=.3104\) and \(P(t)<.3035951\). For the other rows in this band one needs just the upper \(m^2\) endpoint, the lower \(v\) endpoint and the listed price.

\textbf{The signed estimate.} For \(.009\le m^2\le.024\) and \(\sigma_C\le.125\) use \(P(1.79)<.310\) since \(.125(1.79)<.2249\). Otherwise the displayed scale bound with \(X=.79\) gives ceilings \(.205\) for \(h\le.015\) and \(.258\) for \(h\le.024\) at prices \(.31375\) and \(.31625\), respectively. It remains to lower bound the shell mass in (S) at the three endpoints. Set \(l=.213/\sigma_C\), \(u=.370/\sigma_C\), \(m=(l+u)/2\) and \(f(z)=z^2\phi(z)\). Log concavity bounds the mean on each half interval below by the geometric mean of its endpoint values. Hence

\[\certdisplay{  M(u)-M(l)\ge(u-l)\sqrt{f(m)}\big(\sqrt{f(l)}+\sqrt{f(u)}\big).}\]

At \(\sigma_C=.125,.205,.258\) this exceeds \(.34,.41,.30\), respectively. Subtracting \(.030\) times the applicable lower bound from \(.209+.457/4\) proves both prices. This finishes the Gaussian integrations. The pointwise shift bounds and the score on each chord still require separate verification.

\subsection{A comparison for the shifted fifth-degree field}\label{a-comparison-for-the-shifted-fifth-degree-field}

Write \(P_1(s)=s(A+Bs^2+Cs^4)\), \(R_1(s)=D_0+Es^2\), \(t=P_1/R_1\). At threshold \(X=uK\) put \(z=t^{-1}(X)\). Reflection, followed by subtraction of the first variation, gives the remainder

\[\certdisplay{  \mathcal H(s,T)=\max(|T-U_s|,|V_s|)-|T|+\operatorname{sgn}(T)U_s,
 \qquad T=P_1(s)-R_1(s)t(z),}\]

where \(U_s=c(s^2-.64)/\sqrt2\), \(V_s=\alpha s+.45\eta s(s^2-2)\). Here \(c=\gamma_e s_e C_1\), \(\alpha=\gamma_o s_o(B_2-e/\sqrt6)\) and \(\eta=\gamma_o s_o20e/(9\sqrt6)\). The mean of \(\alpha^2+\eta^2\) is at most \(\gamma_o^2s_o^2m_o^2\) since \(\mathbb E B_2=0\) and \((1+400/81)/6<1\).

Put \(q(s)=.683s+.1056s^3\). For a positive \(\theta\), the calibrated estimate at \(\theta(q(s)-q(z))\) gives

\[\certdisplay{  \mathbb E_S\mathcal H(S,\theta(q(S)-q(z)))
 \le \frac{.32}{\theta}\left(\alpha^2+\eta^2+\frac{c^2}{2d_0^2}\right),}\]

with \(d_0=.825\) always and \(d_0=.94\) for \(|c|\le.2249\theta\). Divide all shifts by \(\theta\) inside the remainder.

\textbf{Odd shift alone.} In these rows \(A,B,C,D_0,E\) lie respectively in \([.68,.757]\), \([.051,.079]\), \([.0052,.0065]\), \([.94,1.025]\) and \([.16,.19]\). The secant of \(P_1(s)-R_1(s)t(z)\) dominates \(.10\) times the secant of \(q\). Indeed put \(Q_j=(s^{j+1}-z^{j+1})/(s-z)\) for \(j=2,4\), using continuity. Multiply through by \(R_1(z)\) and put \(b_*=.0683+.01056Q_2\). The difference is

\[\certdisplay{  D_0[A+BQ_2+CQ_4-b_*]+
 E[s^2z^2(B+CQ_2)-Asz-z^2b_*],}\]

For \(sz\ge0\) use \(Q_4\ge5Q_2^2/9\), \(sz\le Q_2/3\), \(z^2\le Q_2\). The resulting lower bound \(.94(.6117+.04044Q_2+.0052(5/9)Q_2^2)-.19((.757/3+.0683)Q_2+.01056Q_2^2)\) is positive by its discriminant. For \(sz<0\) use \(Q_4\ge Q_2^2\), \(z^2\le4Q_2/3\) and drop \(-Asz\). Monotonicity of the remainder on each half-line now gives the required price.

\textbf{Both shifts.} Here \(v=u\in[.246,.271]\). The independent intervals for \((A,B,C,D_0,E)\) are \([.691,.713]\), \([.080,.089]\), \([.00294,.00307]\), \([.971,1.002]\) and \([.093,.098]\). Take \(\theta=.60\). Secant domination can now fail. We need only bound the increase in the remainder. Set \(f_0=|T|\), \(g_0=.60|q(s)-q(z)|\). The two thresholds have the same sign. At \(T=0\) both thresholds vanish, so the two midpoint remainders agree. Otherwise the remainder is the sum of the two positive parts with arguments \(\operatorname{sgn}(T)(U_s\pm V_s)-f_0\). For \(0<f_0<g_0\) maximize \([(w-f_0)_+-(w-g_0)_+]/w^2\) at \(w=\min(2f_0,g_0)\). Hence the increase is bounded by

\[\certdisplay{  (U_s^2+V_s^2)
 \begin{cases}
 0&f_0\ge g_0,\\
 2(g_0-f_0)/g_0^2&g_0/2\le f_0<g_0,\\
 1/(2f_0)&0<f_0<g_0/2.
 \end{cases}}\]

Pairing the errors at opposite arguments and integrating the polynomial bound (R) below gives an expected cost at most \(.094(\alpha^2+\eta^2)+.041c^2\) by Cauchy-Schwarz.

The first variation is \(c\chi(X)\) with \(\chi(X)=-\sqrt2 z\phi(z)+.36(2\Phi(z)-1)/\sqrt2\). For \(\mathcal G(X)=\mathbb E_S|P_1(S)-XR_1(S)|\) set \(\Delta_1=G_1-\mathbb E\mathcal G(uK)\). We need

\[\certdisplay{  |\mathbb E C_1\chi(uK)|^2\le 1.39 m_e^2\Delta_1 .}\]

To see this, use the mixed identity with \(a'=u^2\) and

\[\certdisplay{  k_1(s)=-\mathcal G'''(\sqrt s)/(12\sqrt s),\quad
 j(s)=\chi(\sqrt s)/\sqrt s,\quad
 Q_*(s)=2j'+sj''-a'(5j''+2sj''').}\]

We will prove the following scalar estimates for the perturbed covariance, with \(m_*=.000115\).

\[\certdisplay{  k_1>0,\quad k_1(s)\ge m_*+.000065(9.7-s),\qquad
 \frac{s Q_*^2}{2(1.39)}\le 1.04 k_1+.000008 .}\]

The inverse is smooth with polynomially bounded derivatives since \(t'>0\) and \(t\) grows cubically at infinity. The Gaussian factors give bounded derivatives of \(\chi\) and bounded \(k_1\) with the removable values at zero.

Suppose \(m_e>0\) and take \(B=B_1\) from the unit linear form \(C_1/m_e\). As in the proof of (L4), integrate by parts in \(N\) to express the covariance divided by \(m_e\) and the deficit as

\[\certdisplay{  \tfrac12\mathbb E[u^2B\overline A(uZ)Q_*(s)],\qquad
 \Delta_1=\tfrac12\mathbb E[u^4|A|^2 k_1(s)],\qquad s=u^2 T,}\]

using the probability convention of (M). The first bound there gives \(\mathbb E|A|^2 k_1(s)\ge m_*\mathbb E|A|^2\) since \(132(.271)^2<9.7\). For Cauchy-Schwarz put \(B(uZ)/\sqrt s\) in one factor. By the second bound of (M), the squared covariance divided by \(m_e^2\) is at most

\[\certdisplay{  1.39\Delta_1\frac{17}{19}\left(1.04+\frac{8}{115}\right)
 <1.39\Delta_1\qquad(\Delta_1>0).}\]

The non-strict estimate also holds when \(\Delta_1=0\). Thus the first variation costs \(1.39/4\) in the even price, using only \(\Delta_1\). No part of the original deficit is used here.

In the rows using both shifts, \(m^2\le .0008\) and \(3.9|s_e|m_e\le.2249\). Since \(.427<.60\), this also suffices for the second field after dividing the shifts by \(.60\). Put \(a_d=.32/(2d^2)\) and \(L_*=a_{.825}-(a_{.825}-a_{.94})\mathbb E[N^2{\bf1}_{|N|\le3.9}]\). Use the small-shift estimate on this event and the unrestricted estimate outside. The standard normal here is the marginal of \(C_1/m_e\), with no independence assumption on \(K\). The required checks are

\[\certdisplay{  L_*+.457/4\le.2956,\qquad
 .427(L_*/.60+.041+1.39/4)\le.2956,\qquad
 .50(.32/.60+.094)\le.32.}\]

This closes the two price comparisons.

\subsection{Tangents and interpolation}\label{tangents-and-interpolation}

For fixed \(x,v\) the expression (L3) before maximizing is affine in the two squared lengths. Test the two pure splits at both endpoints of each \(m^2\) interval. Use \(\xi_i,L_i,\tau_i\) as \(\xi,L,\tau\) in \(R_\xi(x)=x^2(x-\xi)/(2L+\tau(x-\xi))\) only. Keep \(\xi\) unchanged in the additive error. Here \(h'\) denotes the row mesh.

On each chord take \(\sigma\) to be the linear interpolant of the exact \(w\) at the endpoints. We need a second derivative estimate because the error in this approximation is squared. Condition on \(N\) and differentiate at the threshold \(s=p^{-1}(-uN)\). This gives

\[\certdisplay{  |w'|\le 2\nu\sup_s\frac{|H_5(s)\phi(s)|}{\sqrt{120}\,p'(s)},\qquad
 |w''|\le 2\sup_s\frac{\phi(s)(|H_6(s)|+|H_5(s)p''(s)/p'(s)|)}
                             {\sqrt{120}\,p'(s)^2}.}\]

The bounded coefficients times \(|N|\) and \(N^2\) justify differentiation. From \((H_5\phi)'=-H_6\phi\), the extrema of \(H_5\phi\) have \(s^2\) at roots of \(u^3-15u^2+45u-15\). By signs these lie in \([.38,.381]\), \([3.56,3.57]\) and \([11.04,11.06]\). On each such interval \([a',b']\), \(u^2-10u+15\) is monotone. Thus

\[\certdisplay{  |H_5\phi|\le
 \frac{.399\sqrt{b'}\max_{u=a',b'}|u^2-10u+15|}
 {\sum_{j=0}^4(a'/2)^j/j!}<2.32 .}\]

Also \(|H_6\phi|=|\phi^{(6)}|\le15\phi(0)\) by differentiating the Fourier integral and taking the sixth normal moment. Since \(p'\ge.683\) and \(|p''/p'|\le\sqrt{3/\ell}<.682\), we get \(|w'|\le1/2\) and \(|w''|<3\). Hence \(|\sigma'|\le1/2\) and

\[\certdisplay{  |w-\sigma|\le 3(h')^2/8 .}\]

The price for the mismatch is now quartic in the chord length.

For this paragraph suppress the subscript \(i\) on the mixed parameters. For \(x>\xi\), the function \(R_\xi(x)\) is convex. Indeed with \(D=2L+\tau(x-\xi)\) its second derivative is

\[\certdisplay{  \frac{2(x-\xi)}D+\frac{4Lx}{D^3}(2D-\tau x)>0 .}\]

At a node and an endpoint of the mixed interval, put \(u'=m^2/a^2\) and \(J=J_*-u'(a+d)>0\). Restoring the indices, for any \(s>\xi_i\), replacing \(R_{\xi_i}\) by its tangent and maximizing in \(x\) gives the upper bound

\[\certdisplay{  \frac{(F_*-u'R_{\xi_i}'(s)/2)^2}{J}
 +u'(sR_{\xi_i}'(s)-R_{\xi_i}(s))+\frac{b^2\kappa^2}{D_*}+bI-2\xi E_u.}\]

For \(m=0\) use this directly. Otherwise start with \(s=F_*/J_*-0.6m^2\), then use the new tangent at \((F_*-u'R_{\xi_i}'(s)/2)/J\), checking the domain each time. The verifier includes \(300\cdot9(h')^4/64\) inside \(I\) for the mismatch and adds \((h')^2/4\) to the final bound. It checks that the result is strictly below \(V\).

In interpolating the score keep \(x,m\) fixed. The mixed term is constant across each chord. The field is affine there, so its expected absolute value is convex. The coefficients of \(F\) and \(G_1\) are nonnegative. The negative quadratics, including \(-b\sigma^2\), cost at most \([(.79^2+2(.79)b\max(0,Y_0+U))/(4a)+b/16]\,(h')^2<.25(h')^2\) because \(Y_0+U\le.80\). For \(.70\le v\le.79\) freeze \(u=.70\) and use the last unrestricted row on \(0\le m^2\le.065\). Convexity in \(v\) at fixed \(x\) allows the two endpoints before taking a maximum. The largest rational upper score over these tests is below \(.563062676\).

This extends the estimate to countably many ordinary inputs by taking the sign of each conditional expectation on increasing finite coordinate sets. Break ties by the sign of the first coordinate. The signs remain odd and converge in \(L^2\) by martingale convergence, so every fixed projection converges.

\textbf{Normal comparison and quadrature.} In this paragraph write \(v\) for the tested scale \(u\), so \(s=vy\) and \(T_1=P_1(s)/(vR_1(s))=y(A'+B's^2+C's^4)/(D'+E's^2)\) with the continuous interpretation at zero. For each perturbed field the verifier computes

\[\certdisplay{  \begin{aligned}
 \tau&=1/(\ell+3)+\epsilon\kappa/\sqrt6,\qquad C'=\epsilon\sigma/\sqrt{120},\\
 B'&=\tau-10C',\qquad A'=1-3\tau+15C',\\
 E'&=\epsilon\lambda/\sqrt2,\qquad D'=1+\epsilon Y_0-E'.
 \end{aligned}}\]

The five coefficients \(A',B',C',D',E'\) are positive and bounded above respectively by \(0.96,0.15,0.016,1.25,0.235\), with \(D'\ge0.94\). Write \(J(q)=P_1'(s)R_1(s)-P_1(s)R_1'(s)\) for \(q=s^2\). Its coefficients are \(A'D',3B'D'-A'E',5C'D'+B'E',3C'E'\), all positive. Consequently \(P_1/R_1\) is increasing onto the real line. At \(x=P_1(s)/R_1(s)\) the second derivative of \(\mathbb E|P_1(S)-xR_1(S)|\) is \(2R_1(s)^3\phi(s)/J(s^2)\) by a change of variable. The squared excess comparison therefore gives the required bound \(\mathbb E\max(|P_1|,|vR_1 K|)\le G_1(v)\) provided \(R_1^3\phi/J\) decreases on the positive axis. The derivative has the required sign if

\[\certdisplay{   (D'+E'q)(J(q)+2J'(q))-6E'J(q)>0.}\]

The constant coefficient is \(D'[A'(D'-8E')+6B'D']>0\) by the verifier. Every higher coefficient is positive since \(D'>4E'\). Thus we can use fields where the numerator alone need not decrease. A quadratic check gives \(A'+B'q+C'q^2\ge0.60(D'+E'q)\) for \(q\ge0\). All these inequalities extend from the two endpoints of a chord because their differences are affine in \(\sigma\) at each fixed \(q\).

Since \(P_1=H_1+\tau H_3+C'H_5\), integrating by parts using \((H_i\phi)'=-H_{i+1}\phi\) gives the integrand for \(G_1\) on \(y\ge0\) as

\[\certdisplay{  \frac{2}{\pi}e^{-(s^2+T_1^2)/2}
 \left[(1+\tau H_2(s)+C'H_4(s))\partial_yT_1+v^2R_1(s)\right].}\]

For \(F\) use the unperturbed field. For \(w\) also replace the bracket by \(H_4(s)\partial_yT_1/\sqrt{120}\). The mesh is \(1/32\) through \(20\) with half weight at zero.

In the strip \(|\operatorname{Im}y|\le1/4\) we have \(\operatorname{Re}R_1\ge0.94-0.235(0.70/4)^2>0.932\). For \(u=|\operatorname{Re}y|\ge4\) use \(|s|<0.71u\), \(|\arg T_1|\le5/16\) after reflection (the numerator has positive coefficients, with arguments between \(\arg y\) and \(5\arg y\), and the denominator between zero and \(2\arg y\) for \(\arg y\ge0\)) and \(|T_1|\ge0.60\cos(1/4)|y|\). Thus \(\operatorname{Re}(T_1^2)/2>0.13u^2\). Both unscaled integrands are bounded by \(4(1+u)^{10}e^{-0.13u^2}\). Indeed put \(d=1+u\). The numerator and its derivative are bounded by \(0.1d^5\) and \(0.2d^4\) using the coefficient bounds above. Since \(|\partial_y R_1|\le0.24d\), the quotient rule gives \(|\partial_y T_1|<d^6\). The factors multiplying \(T_1'\) cost at most \(d^4\) and \(v^2|R_1|<d^2\). For \(u\le4\) the coefficients give \(|s|<2.81\), \(|T_1|<14\) and \(|T_1'|<40\). On \(2\le u\le4\) the same angle estimate gives \(|\arg T_1|\le5/8\) after reflection, so \(\operatorname{Re}(T_1^2)\ge0\). For \(u\le2\) use \(|s|<1.42\) and \(|T_1|<3\). A central bound \(10^{10}\) suffices. The unperturbed cubic obeys the same estimates directly with \(B'=1/(\ell+3)\), \(C'=E'=0\), \(D'=1\).

The two edge integrals individually cost below \(10^{11}\) by Gaussian moments. Shifting the Fourier integral to the nearer decaying edge bounds the transform at integer multiples of the sampling frequency by \(10^{11}e^{-16\pi |n|}\) for \(n\ne0\). By Poisson summation the error is at most \(2\cdot10^{11}/(e^{16\pi}-1)<3\cdot10^{-11}\). For the real tail beyond 20 bound the terms by \(4(1+y)^{10}e^{-0.18y^2}\) using \(T_1\ge0.60y\). This and stopping the retained sum once the exponent magnitude reaches 80 fit within the \(10^{-9}\) allowance per integral.

\subsection{Verification of the scalar shift inequality}\label{verification-of-the-scalar-shift-inequality}

Use \(z=p^{-1}(x)\) and the following common calculation. Take \((d,L)=(0.825,0.32)\) without restriction and \((0.94,0.32)\) for \(|C|\le0.2249\). Write

\[\certdisplay{ \begin{aligned}
 u&=B-e/\sqrt6,\quad v=20e/(9\sqrt6),\quad
 w=C/(d\sqrt2),\qquad R^2=u^2+v^2+w^2,\\
 U(s)&=dw(s^2-0.64),\qquad V(s)=us+0.45vs(s^2-2).
\end{aligned}}\]

We prove the stronger remainder bound \(LR^2\) in each case. The shifted expression inside the absolute value is \(x+U+V\). Averaging the two absolute values of \(p\pm(x+U+V)\) and reflecting \(S\) gives \(\mathbb E\max(|p-x-U|,|V|)\). Also \(-\mathbb E[\operatorname{sgn}(S-z)U(S)]=C\chi(x)\) by integration. Thus the remainder after the linear term is the expectation of

\[\certdisplay{ H(s,D)=\max(|D-U(s)|,|V(s)|)-|D|+\operatorname{sgn}(D)U(s),
\quad D=p(s)-p(z).}\]

On each half-line it is nonnegative and decreases outwards. Since \(q(s)=0.683s+0.1056s^3\) has \(q'\le p'\), it suffices to prove \(\mathbb E H(S,q(S)-A)\le LR^2\) for every \(A\). The finite rational inequalities below are reproduced by \texttt{slow\_shift\_faces.py}.

Apply \hyperlink{roots}{the two moving roots} for \(R\le0.03\). Take \(\xi=(u,v,w)\) and \(\delta=0.64\). For both values of \(d\) the expectation of \(H\) is exactly \(M(1)-M(0)-M'(0)\).

\textbf{Sharper estimate for the calibrated interval.} Set \(w=C/(d\sqrt2)\), \(U(s)=dw(s^2-0.64)\). For \(R\le.03\) use the two moving roots with \(\delta=.64\) and \(q(s)=.683s+.1056s^3\). The derivative of each shifted polynomial is at least \(q'(s)-.042\theta(1+s^2)\ge(1-2\theta/15)q'(s)\). Also \(q'(s)-.042\theta(1+s^2)\ge.641\) so the same root overlap holds. In the two-row argument take \(W=\phi/q'\). For either \(d\), \(WN\le.304\) with the same two vectors. Indeed substitute \(.304(.683+.3168s^2)\) for \(L(.638+.27s^2)\) in the degree-twelve test. Expansion gives strict lower bounds \(.006\), \(.035\) and \(.000025\) on every coefficient in the three respective rows. Hence

\[\certdisplay{  M''(\theta)\le\frac{2(.304)R^2}{1-2\theta/15}
 \le 2(.304)R^2(1+2\theta/13).}\]

The second inequality uses the chord of the reciprocal. Integrating against \(1-\theta\) gives \(.304(41/39)R^2\le.32R^2\).

\textbf{A common bound for large shifts.} For any threshold set \(c=dw\), \(r=\sqrt{u^2+v^2}\). Then

\[\certdisplay{              \mathbb E H\le 1.25|c|+.96r .}\]

Indeed the odd contribution is at most \(\mathbb E|V|\le\nu(|u|+1.8e^{-1}|v|)\le.96r\), where here \(e\) is the base of the natural logarithm. Substitute \(s^2/2\) to get \(\mathbb E|S||S^2-2|=4\nu/e\). For the even contribution write \(P=\Pr(|S|\le.8)>.56\) by integrating \(1-s^2/2\) against \(\phi(0)\). Since \(\phi(.8)<.291\),

\[\certdisplay{  \mathbb E|S^2-.64|=.36+3.2\phi(.8)-.72P<.89 .}\]

The absolute signed mean \(|\mathbb E\operatorname{sgn}(S-z)(S^2-.64)|\) is at most \(.36\). Its maximum occurs at infinity or at \(z=\pm.8\), where the value is \(|1.6\phi(.8)-.36P|\). The triangle inequality gives the claim. In particular \(R\ge5\) suffices for the calibrated estimate by Cauchy-Schwarz.

\textbf{One interpolation rule for both shift tests.} At fixed threshold the remainder is convex in the shifts. This remains true after subtracting a price affine in those shifts. Suppose that on a rectangle we want to dominate this convex function by a quadratic with squared coordinate costs at most \(b\). If the two side lengths are at most \(l\), it suffices to have slack \(bl^2/2\) at each corner. Indeed, interpolating between endpoints increases each square by at most \(l^2/4\). Whenever this test fails, bisect both sides and test all four children. Only the final rectangles need pass.

Take \(m_k=(10/9)^k/60\), \(0\le k\le55\). At level \(k\) set \(m=m_k\). Use \(m'=m\) for \(d=.825\) and \(m'=\min(m,m_{22})\) for \(d=.94\), since \(.94\sqrt2\,m_{22}>.2249\). By simultaneous negation of \(u,v\) and reflection of \(s,A\) it suffices to take

\[\certdisplay{  (u,v,w)=(ma,mb,m'c),\qquad 0\le a,c\le1,\quad -1\le b\le1.}\]

Test the faces \(a=1\), \(b=\pm1\), and also \(c=1\) when \(m'=m\). Split at \(b=0\) whenever \(b\) varies. Apply the rectangle rule to the target \(.319R^2\), taking \(l=m/2^j\) after \(j\) bisections. The verifier \texttt{slow\_shift\_faces.py} finishes by depth four, using \(n=\lceil28/m+92\rceil\) in the node estimate below.

Between successive levels interpolate along rays, keeping \(w\) fixed after the even width freezes. Interpolation increases the variable squares by a factor at most \((1+10/9)^2/(4\cdot10/9)=361/360\) by the chord of the square. Since \(.319(361/360)<.32\), the bound follows. The first cube lies inside \(R\le.03\) and \(m_{55}>5\).

\textbf{Node certificate.} Set \(h=1/n\), \(s_i=ih\) for \(-6n\le i\le6n\), \(c_i=q(s_i)\). Put \(M=10^{12}\). For each \(i\), start at \(P=M\) and successively replace \(P\) by \(M+\lfloor Pi^2/(2n^2j)\rfloor\) for \(j=63,\ldots,1\). Use

\[\certdisplay{ W_i=M^{-1}\left\lceil M^2(1+s_i^2h^2/10)/P\right\rceil.}\]

A linear hat of mesh \(h\) centered at \(s_i\) integrates against \(\phi\) to at most \(0.399hW_i\). Indeed \(P/M\le\exp(s_i^2/2)\), and pairing opposite offsets \(y\) uses \(e^{-y^2/2}\cosh(s_i y)\le1+0.6s_i^2y^2\) since \(|s_i y|<0.32\), with hat average \(y^2=h^2/6\). Extend endpoint hats to both sides for an upper bound. With \(\operatorname{sgn}(0)=0\) the upper bound at each corner is

\[\certdisplay{ 0.399h\max_l\sum_i W_i H(s_i,c_i-c_l)
 +2\cdot10^{-6}m+(0.4+6m)h^2 .}\]

To compute this maximum, for each \(\delta=U(s_i)\pm V(s_i)\) add \(c_l-c_i+\delta\) on \(c_i-\delta\le c_l<c_i\) if \(\delta>0\). For \(\delta\le0\) add \(c_i-c_l-\delta\) on \(c_i\le c_l\le c_i-\delta\). Add \(U(s_i)\) once at \(l=i\) to obtain the midpoint of the two limits. Apply the weight to all these contributions. Accumulating slope and intercept changes gives all values in one sweep after locating the intervals.

\textbf{Error bounds.} Outside \([-6,6]\) integrate \(2|U|+|V|\) for a cost below \(2\cdot10^{-6}m\) by the Gaussian tail recurrence. Inside, if \(A\) is beyond the grid, truncate it to the nearest endpoint by the outward monotonicity. At \(A=c_l\) interpolate in \(s\) on each cell, using one-sided values at \(s_l\). The maximum of smooth branches lies below the chord plus \(h^2/8\) times a bound for negative curvature. Here a bound including the subtracted terms is \(1.2672(|s|+h)+m(3.76+2.7(|s|+h))\). Its integrated cost is below \((0.14+0.8m)h^2\). Replacing the two limits by their midpoint adds an error bounded by

\[\certdisplay{ \frac{h^2}3 |U(s_l)|\sup_{|y-s_l|\le h}|\phi'(y)|<0.5mh^2}\]

by pairing offsets in the two half hats, extending both sides first at an endpoint. The bound follows from \(h\le1/19\) and \(\sup |y|^j\phi(y)\le0.25,0.30,0.47\) for \(j=1,2,3\) respectively.

Finally interpolate in \(A\) between consecutive centers on the same truncated integration domain. The first maximum is convex in \(A\). Writing \(z=q^{-1}(A)\), the integrated \(|q-A|\) has second derivative \(2\phi(z)/q'(z)\), while the integrated sign term has derivative in \(z\) equal to \(2dw(0.64-z^2)\phi(z)\). Its second derivative in \(A\) times \(q'(z)^2\) is bounded in absolute value by \(1.88m\phi(z)(|z|^3+2.64|z|+0.69(0.64+z^2))<3m\). Here \(|q''/q'|<0.69\), so \(q'\) varies by a factor below \(1.04\) on a cell. Since \(2\phi q'<0.55\), the interpolation costs less than \((0.08+0.42m)h^2\). These costs fit in the displayed allowance.

\subsection{The signed estimate}\label{the-signed-estimate}

In this calculation return to the local notation of (S), so \(R\) measures only the odd coordinates. By reflection take \(c\ge0\), and by simultaneous negation of the odd parameters take \(u\ge0\). Set \(q(s)=.683s+.1056s^3\), \(A=q(p^{-1}(X))\). As in the calibrated proof, \(q'\le p'\) and the nonnegative remainder decreases outwards on each half-line. It suffices to bound the expectation at \(q(S)-A\). Also \(1\le X/A\le1.001\) off zero, so the last two terms of (S) dominate

\[\certdisplay{  J(A,c)=.00095 A^2+
 \begin{cases}
 .01414cA & A\ge0,\\
 .01416cA & A<0 .
 \end{cases}}\]

In particular \(J\ge-.053c^2\). This lower bound is used only where the signed charge itself is dispensable.

For \(0\le c\le.15\) the calibrated short-shift estimate gives \(.32 R^2+(.32/.94^2)c^2\), sufficient for (S) since \(J\ge-.053c^2\) and \(\sqrt2\,c<.213\). For \(c\ge4.1\) use the common large-shift bound. Maximizing \(.96R-.330R^2\) gives less than \(.70\), and \(1.25c+.70\le .365c^2\) there.

\subsection{Rational certificate on the intervening shells}\label{rational-certificate-on-the-intervening-shells}

Take \(c_k=.15(11/10)^k\) for \(k=0,\ldots,35\), so \(c_{35}>4.1\). At each level bound the remainder after subtracting \(J\) by

\[\certdisplay{  .329 R^2+b_k c_k^2,\qquad
 b_k=.3569\quad(k\le6),\qquad b_k=.4169\quad(k>6).}\]

Take \(w=5\) through \(k=8\) and \(4\) thereafter. For \(R\ge wc_k\) the unrestricted calibrated bound suffices, since the residual coefficient is at most \(.32/.825^2+.053-.009w^2<b_k\). In the rectangle \([0,w]\times[-w,w]\) of ratios \((u/c_k,v/c_k)\) start with unit squares. Use the same corner test with \(l=c_k/2^j\) and squared coordinate cost \(.329\). At exterior corners use the unrestricted estimate just given. The verifier \texttt{slow\_orthogonal.py} finishes by depth three.

Change the ramp integration as follows. Take \(m=wc_k\), \(n=\lceil140+38/c_k\rceil\). Both odd coordinates are bounded by \(m\) and \(c_k\le.94m\). Keep the same hat masses and midpoint convention. Before taking the maximum over the centers \(q(l/n)\) subtract \(J(q(l/n),c_k)\). At the left endpoint use the smaller of this price and \(-.053c_k^2\), to include arbitrary negative \(A\) beyond the grid. At the positive endpoint the price is increasing. On the truncated integration domain outward monotonicity justifies both endpoint tests. The ordinary tail allowance still applies.

In interpolating the threshold the kink of \(J\) is at a grid point. Within each interval subtracting the price adds at most \(.00095(12.09)^2/(4n^2)<.04/n^2\) to the interpolation error, by the maximum derivative of \(q\) on \([-6,6]\). Thus the total allowance is \(2\cdot10^{-6}m+(.44+6m)/n^2\) using the calibrated proof. The integer denominator for the centers is \(15000 n^3\cdot8\operatorname{den}(c_k)\). The program checks the endpoint scale. All weights and comparisons are rational.

Finally interpolate at fixed \(u/c,v/c\) between neighboring levels. The remainder minus \(J\) is convex on each such segment. The cost factor \((1+1.1)^2/(4\cdot1.1)\) takes \(.329,.3569,.4169\) below \(.330,.358,.418\) respectively. The smaller interval of \(C\) lies inside \([\sqrt2 c_0,\sqrt2 c_6]\).

\subsection{Bounding the covariance for every Gaussian translation}\label{bounding-the-covariance-for-every-gaussian-translation}

Return to the notation of the covariance calculation, in particular \(a=v^2\), \(k=k_0\). We now prove \(R(v)\le\beta(v)\). The appendix lists the nine upper exponentials and the three lists of lower exponentials. Through \(v=0.38\) use the small list and \(b=0.4\), through \(0.96\) the medium list and \(b=0.3\), then the large list and \(b=0.35\). These local constants bound the negative part of a kernel.

\textbf{Splitting the signed kernel.}

Put \(a=v^2\), \(j(s)=\chi(\sqrt s)/\sqrt s\) and

\[\certdisplay{  c=2j'+s j'',\qquad d=-5j''-2s j''',\qquad q_a=c+ad.}\]

The function \(C_a\) in the covariance calculation equals \(\mathbb E q_a(x+aN^2)\) at \(x\ge0\). Indeed replace \(x\) in \(xh_a''\) by \(s-aN^2\), \(s=x+aN^2\), and use \(\mathbb E N^2(j''-2a j''')(s)=\mathbb E j''(s)\) by Gaussian integration by parts. Write \(J_a(x)=\mathbb E L_a(x+aN^2)\), so \(L_a(s)\) equals \(0.95k(s)+0.05k(246a)\) or \(k(s)+0.02/(31+s)^2\).

Use positive exponential sums \(P_a(s)=\sum_i(C_i+aD_i)e^{-t_i s}\) and \(B(s)=\sum_j B_j e^{-t_j s}\) from the coefficient file. The indices for the two lists are separate. Their rates are in thousandths and coefficients in millionths. We verify below that

\[\certdisplay{  (q_a)_+\le P_a,\qquad B(s)+s(q_a)_-^2/(2b)\le L_a(s)\qquad(s\ge0). }\tag{L4}\]

Fix \(r\), let \(X=w+vW\) in real coordinates and put \(s=|X|^2+aN^2\). Reflections allow \(w_i\ge0\). For any nonnegative radial weight \(f\), each coordinate of \(\mathbb E X f(s)\) is nonnegative. Condition on the absolute values and use that a normal with nonnegative mean has greater density on the positive side, or take the degenerate case directly. Thus the positive part of the vector average is bounded coordinatewise by \(\mathbb E X P_a(s)\). For the negative part use \(|\mathbb E X(q_a)_-|^2\le\mathbb E s(q_a)_-^2\). The averages of \(X(q_a)_+\) and \(X(q_a)_-\) are both coordinatewise nonnegative. Their inner product is nonnegative, so the squared norm of their difference is at most the sum of their squared norms. Splitting the denominator as in (L4) now gives

\[\certdisplay{  \frac{|\mathbb E X q_a(s)|^2}{2\mathbb E L_a(s)}
 \le\max\left(b,\frac{|\mathbb E X P_a(s)|^2}{2\mathbb E B(s)}\right). }\tag{L5}\]

This normalization uses \(2r\,dr\) as the probability measure for \(R\).

\textbf{Reducing all translations to two axes.}

Write \(\rho=r^3\), \(U=w_1^2\), \(V=w_2^2\). For a rate \(t\) define

\[\certdisplay{  D=(B_t,H_t,G_t)=(1+ta(1-\rho),1+ta(1+\rho),1+2ta),\qquad
 P_t^*=\frac{\exp(-tU/B_t-tV/H_t)}{\sqrt{B_tH_tG_t}} .}\]

Here \(B_t\) is a variance factor, distinct from the coefficients \(B_j\). Completing squares gives \(\mathbb E e^{-ts}=P_t^*\) and \(\mathbb E X e^{-ts}=P_t^*(w_1/B_t,w_2/H_t)\). The second quotient in (L5) is at most

\[\certdisplay{  \frac{(U+q^2 V)}{2\sum_j B_j P_{t_j}^*}
 \left(\sum_i (C_i+aD_i)P_{t_i}^*/B_{t_i}\right)^2,\qquad
 q=\frac{B_{t_{\min}}}{H_{t_{\min}}},\quad t_{\min}=\min_i t_i. }\tag{L6}\]

Indeed \(B_t/H_t\) decreases with \(t\).

On each rectangle in \((a,\rho)\) let subscript zero denote evaluation at its center, and take \(y=0.28+a_0(1-\rho_0)-0.05\rho_0\). For each lower term choose a rational positive weight

\[\certdisplay{  W_j\le B_j(B_{t_j,0} H_{t_j,0} G_{t_j,0})^{-1/2}
 \exp(-t_j y/B_{t_j,0}).}\]

Write \(M_*=\sum_j W_j\) and brackets for averaging with probabilities \(W_j/M_*\). Using \(\log x\le x-1\) on the three variance ratios and Jensen on the exponential gives

\[\certdisplay{ \begin{aligned}
 \sum_j B_j P_{t_j}^*&\ge M_*\exp(L-\alpha U-\eta V),\\
 L&=\left\langle t_j y/B_{t_j,0}
  -\tfrac12\sum_{D_l\in D(t_j)}(D_l/D_{l,0}-1)\right\rangle,\qquad
 \alpha=\langle t_j/B_{t_j}\rangle,\quad \eta=\langle t_j/H_{t_j}\rangle .
\end{aligned}}\]

Use this lower bound in (L6). On \(U+q^2 V=u\) the square of the remaining positive sum of exponentials, after absorbing \(\exp((\alpha U+\eta V)/2)\) inside, is convex in \(U\). The maximum is bounded by the endpoints. Equivalently we need only the two expressions, with \(x\) the active squared coordinate,

\[\certdisplay{  \frac{x e^{-L}}{2M_*}\left(
 \sum_i\frac{Q(C_i+aD_i)}{B_{t_i}\sqrt{B_{t_i}H_{t_i}G_{t_i}}}
 \exp[-x(t_i/F_{t_i}-\delta/2)]
 \right)^2,\qquad x\ge0 . }\tag{L7}\]

Use \((Q,F,\delta)=(1,B,\alpha)\) and \((q,H,\eta)\). This argument does not assume that the original supremum is attained on an axis.

\textbf{Interpolation in variance, correlation and radius.}

In (L7) increase each term using two tangent bounds, where \(m_i=C_i+a_0D_i\).

\[\certdisplay{  C_i+aD_i\le m_i\exp((a-a_0)D_i/m_i),\qquad
 \frac{t_i}{F_{t_i}}\ge\frac{t_i}{F_{t_i,0}}\left(2-\frac{F_{t_i}}{F_{t_i,0}}\right).}\]

For each fixed \(x\), the resulting positive function is \textbf{separately log convex} in \(a,\rho\). Indeed \(L\) is separately affine, \(\delta\) separately convex, and the negative logarithms of the three positive variance factors are separately convex. The additional \(\log q\) on the second axis contributes a positive \(\log B_{t_{\min}}\), which combines with \(-\log B_{t_i}\) to give a convex function of \(a(1-\rho)\) since \(t/(1+tu)\) increases with \(t\) at \(u\ge0\). Products and sums preserve log convexity by addition and Holder\textquotesingle s inequality. Ordinary separate convexity therefore suffices after taking the maximum with \(b\) and supremum over both rays.

Use the squares of scale endpoints at steps of \(0.03\) from the start of each table row, shortening the last step, and cubes of \(1-(j/18)^2\) for \(j=18,\ldots,0\). At each corner round the coefficients inside the sum up and the rates down in units of \(10^{-14}\), keeping the common \(Q\) outside.

\textbf{All translation lengths from one center.} The remaining function on either axis has the form \(x f(x)^2\) with \(f(x)=\sum_i c_i e^{-s_i x}\), \(c_i,s_i>0\). Different terms peak at different lengths. We control the right side of a proposed center by the rate of change of the mean decay rate. On the left we compare all the Taylor coefficients at once.

Choose \(x_*>0\), put \(t_i=s_i x_*\) and take \(w_i\ge c_i e^{-t_i}\). Write

\[\certdisplay{  W=\sum_i w_i,\quad M=\sum_i w_i t_i,\quad
 H=\sum_{t_i\le5/2}\tfrac43 w_i t_i^2+\sum_{t_i>5/2}c_i,\quad
 d=\min_i t_i .}\]

We will use the following three conditions.

\[\certdisplay{  M\ge W/2,\qquad H<W,\qquad
                 \sum_i w_i(t_i-d)(t_i-9.8d)\le0.}\]

They give a bound on the full half-line,

\[\certdisplay{  \sqrt{x}f(x)\le\sqrt{x_*}
       \left(W+\frac{2(M-W/2)^2}{3(W-H)}\right)\qquad(x\ge0).}\]

For \(x=x_*(1+h)\), \(h\ge0\), majorize \(f(x)\) by \(Z(h)=\sum w_i e^{-ht_i}\). In the probabilities proportional to these summands the mean \(m=-(\log Z)'\) has derivative minus the variance. The last hypothesis persists under this change of weights. Indeed multiplying by \(e^{-ht_i}\) suppresses the positive terms at least as much as the negative terms, by comparison with \(e^{-9.8hd}\). Hence

\[\certdisplay{  -m'\le (m-d)(9.8d-m)\le 2m^2.}\]

The second inequality follows by completing the square, since \(10.8^2<12\cdot9.8\). Thus \((1/m)'\le2\) and \(m(0)\ge1/2\). This makes \(\sqrt{1+h}\,Z(h)\) nonincreasing.

For \(x=x_*(1-z)\), \(0\le z<1\), compare \(f(x)\) with \((1-z)^{-1/2}\). Write \(a_k=(1/2)(3/2)\cdots(k-1/2)\). For \(k\ge2\) and \(t\le5/2\), \(t^k/a_k\le4t^2/3\) by successive ratios. For every \(t\ge0\) we also have \(e^{-t}t^k\le a_k\). Indeed the maximum is \((k/e)^k\) and integrating \(\log u\) on each unit interval from zero to \(k\) gives \(\log a_k\) as a midpoint upper bound. Thus

\[\certdisplay{  f(x)\le W+Mz+H\big((1-z)^{-1/2}-1-z/2\big).}\]

Multiply by \(\sqrt{1-z}\). The excess over \(W\) is at most \((M-W/2)z-3(W-H)z^2/8\), since \(\sqrt{1-z}(1+z/2)\le1-3z^2/8\) by squaring. Maximizing this quadratic proves the claim. At \(x=0\) the conclusion is immediate.

For the two axes start at \(u=.33+a(1\mp\rho)\) respectively. With \(E(t)\) the rational upper bound for \(e^{-t}\) specified below, use

\[\certdisplay{  x_*=\frac{\sum c_i E(s_i u)}{2\sum s_i c_i E(s_i u)},
 \qquad w_i=c_i E(t_i).}\]

This choice estimates where the logarithmic derivative of \(\sqrt{x}f(x)\) vanishes. Its accuracy needs no assumption. The three inequalities above and positivity are checked at each corner in \texttt{slow\_cross.py}. Square the bound, restore the outside factors, take the larger axis value and the maximum with \(b\), and round up in units of \(10^{-8}\).

Average the resulting bounds by linear interpolation in \(\rho\). For an \(r\)-interval \([l,h]\) the right weight is \(((2/5)(h^5-l^5)-l^3(h^2-l^2))/(h^3-l^3)\), and the two weights sum to \(h^2-l^2\). This integrates the chord exactly against \(2r\,dr\). Now maximize over the two scale endpoints, since the interpolation weights in \(a\) are common to all \(r\)-intervals. This proves the stated bounds given (L4).

All exponentials used for the tangent and weights are enclosed by squaring the elementary bounds \(1-z\le e^{-z}\le1/(1+z)\) after division of the nonnegative argument by \(2^{36}\). Use reciprocals for positive exponents. The fixed point unit is \(10^{-30}\) with outward rounding, and \(e^{-80}<10^{-30}\). Square roots use integer square roots. For \(E(t)\) first round the nonnegative argument down to the same fixed point grid.

\textbf{Verification of (L4).}

Put \(u=z^2\), \(E=\ell+3\), \(w=(\ell+u)/E\), \(p_1=(\ell+3u)/E\), \(s=uw^2\), \(e=\exp(-u/2)\) and \(I=\int_0^1 y^2\exp(-uy^2/2)\,dy\). With primes here denoting derivatives in \(u\), set \(Q=(u-0.64)/p_1\) and \(A=(2Q'-Q)/p_1\). Direct differentiation gives

\[\certdisplay{ \begin{aligned}
 4w^3\sqrt\pi\, c &= e\big(w^2 A+(w+1.28/E)/p_1\big)-0.36 I,\\
 4w^3\sqrt\pi\, d &= e\big((w+2/E)A-2w A'\big)/p_1,\\
 k &= \frac{e(1+6/(\ell+3u))}{6\sqrt{2\pi}\,w p_1^2}.
\end{aligned}}\]

For example \(\chi'(\sqrt s)=e Q/\sqrt\pi\), \(\chi''(\sqrt s)=e z A/\sqrt\pi\). For \(x=\sqrt s\) one has \(4x^3c=x^2\chi''+x\chi'-\chi\) and \(4x^3d=\chi''-x\chi'''\). Integration by parts in \(I\) removes the apparent singularity.

On \(0\le u\le49\) bisect until interval arithmetic proves (L4). The code checks the two positive majorants for \(c,d\) separately and the most negative endpoint for \(c+ad\) in each band. For the small band use \(k(246a)\ge0.000011725\) by evaluating at \(u=10.746\) where \(s\ge246(0.38)^2\). Bound \(I\) at the two endpoints by monotonicity. Its series is \(e(1+u/5+u^2/(5\cdot7)+\cdots)/3\) by expanding \(\exp(u(1-y^2)/2)\) under the integral. At degree 100 the remaining multiplicative factor on that term is between one and two. Use the same outward rounding as above and \(3.141592<\pi<3.141593\).

For \(u\ge49\), \(s>1600\), \(5<w<u/8\), \(p_1>0.3u\), \(2<Q<4\) and \(0<Q'<80/(\ell+3u)^2\). Thus \(A<-1/p_1\), \(0<A'<1\) by \(Q''=-6Q'/(\ell+3u)\), and \(|A|<1\). Both \(c,d\) are negative. Using \(u^{3/2}I\le\sqrt{\pi/2}\) by extending the integral to infinity, the formulas give

\[\certdisplay{  s^{3/2}|c+ad|\le0.36/(4\sqrt2)+u^{7/2}e^{-u/2}<0.065 .}\]

The last term decreases there. The lower sum has total coefficient less than one and rates above \(1/2\), so \(B(s)\le e^{-s/2}<0.001/s^2\). Thus the required lower cost in (L4) is below \(0.009/s^2\), covered by either the small constant floor or \(0.02/(31+s)^2\). This proves the unbounded part without a spatial truncation assumption.

\subsection{Integrating the threshold error by Gaussian moments}\label{integrating-the-threshold-error-by-gaussian-moments}

When replacing the original threshold by the perturbed one, pair the costs at \(s\) and \(-s\) before maximizing over the threshold. The sum admits a single polynomial majorant. It gives odd and even charges below \(.094\) and \(.041\), respectively. The calculation below uses ten bivariate polynomial expansions on rectangles and four additional sign checks.

Let

\[\certdisplay{ P(s)=s(A+Bs^2+Cs^4),\qquad R(s)=D+Es^2,\qquad q(s)=.683s+.1056s^3,\qquad t=P/R}\]

with the five independent intervals given for the case of both shifts, writing \(D\) for \(D_0\) here. Put \(F=|P(s)-R(s)t(z)|\), \(g=.6|q(s)-q(z)|\). For \(s\ne z\) define

\[\certdisplay{ r(s,z)=
\begin{cases}
0& F\ge g,\\
2(g-F)/g^2&g/2\le F<g,\\
1/(2F)&F<g/2,
\end{cases}}\]

and put \(r(z,z)=0\). This is the coefficient obtained by maximizing the increase of the two positive parts under a change of threshold against the squared shifts. For the standard normal \(S\), every real \(z\) satisfies

\[\certdisplay{ \begin{aligned}
\mathbb E r(S,z)[S^2+.45^2S^2(S^2-2)^2]&\le\frac{2190989}{23457780}<.094,\\
\mathbb E r(S,z)(S^2-.64)^2/2&\le\frac{29927594}{733055625}<.041 .
\end{aligned}}\]

\textbf{Proof.} We show

\[\certdisplay{ r(x,z)+r(-x,z)\le\frac29(1-x^2/19)^4,\qquad x\ge0.
}\tag{R}\]

By reflection suppose \(z\ge0\). First take \(x\ge z\). Since \(.092<\lambda=E/D<.101\), writing \(u=s^2\) gives

\[\certdisplay{ \begin{aligned}
(1+\lambda u)(R(s)t'(s)-.6q'(s))={}&A-.4098+(3B-.19008-\lambda(A+.4098))u\\
&+(5C+\lambda(B-.19008))u^2+3C\lambda u^3\\
\ge{}&.2812-.0635u+.00358u^2+.00081u^3>0 .
\end{aligned}}\]

For the last inequality substitute \(u^3\ge48u-128\) and use the negative discriminant. In particular \(t\) increases. For \(s=x\) or \(s=-x\) the whole segment from \(z\) to \(s\) has \(R\) at most \(R(s)\). Integrating gives \(F\ge g\) on either segment.

Now let \(z=x+y\), \(y>0\), and consider \(s=\pm x\). At fixed \(P\), the secant

\[\certdisplay{ \frac{R(s)t(z)-P(s)}{z-s}}\]

decreases in \(\lambda\), because the factor \((1+\lambda s^2)/(1+\lambda z^2)\) does. Use \(\lambda=98/971\) for a lower bound. Put

\[\certdisplay{ Q_2=s^2+sz+z^2,\quad Q_4=Q_2^2-sz(s+z)^2,\quad D_0=971+98z^2 .}\]

Set \(H_s=40980+6336Q_2\). Both \(Q_2,Q_4\) are nonnegative divided differences of increasing odd powers. Use \(a_x=71300\) and \(a_{-x}=69100\) in

\[\certdisplay{ N_s=971(69100+8000Q_2+294Q_4)
+98\big[(sz)^2(8000+294Q_2)-a_s sz\big].}\]

At \(x=0\) the choice of \(a_s\) does not matter. Expanding the secant and lowering each coefficient after accounting for its sign gives

\[\certdisplay{ F\ge\frac{(z-s)N_s}{10^5D_0},\qquad g=\frac{(z-s)H_s}{10^5}.}\]

In the variables \(x,y\), all coefficients of \(20N_s-9H_sD_0\) are nonnegative for either sign. Thus \(F/g\ge9/20\). Further, all coefficients of \(N_s-H_sD_0\) become nonnegative on replacing \(x\) by \(4+x\) in the polynomials in \(x,y\). This settles \(x\ge4\).

For \(9/20\le p\le1/2\) one has \(4p(1-p)\ge99/100\). Hence in every branch

\[\certdisplay{ r(s,z)\le\frac{200}{99}\frac{(g-F)_+}{g^2}
\le\frac{200}{99}\frac{10^5(H_sD_0-N_s)_+}{D_0(z-s)H_s^2}.}\]

Write

\[\certdisplay{ B_s=(z-s)H_s^2,\qquad C_s=10^7\,19^4(H_sD_0-N_s),\qquad J=11D_0(19-x^2)^4.}\]

It suffices that the three polynomials

\[\certdisplay{ \begin{aligned}
L_+&=JB_x-C_x,\qquad L_-=JB_{-x}-C_{-x},\\
L_2&=JB_x B_{-x}-C_x B_{-x}-C_{-x} B_x
\end{aligned}}\]

are nonnegative on \(0\le x\le4\), \(y\ge0\). Indeed these bound the two single contributions and their sum, whichever are positive.

Here are the expansion details for checking all three signs. On \([a,b]\) replace the \(i\)th power of the variable by \((a+bv)^i(1+v)^{n-i}\) with \(n\) the corresponding degree. On \([a,\infty)\) use \((a+v)^i\). Do this separately in \(x\) and \(y\), with distinct indeterminates. The table gives the minimum coefficient across the resulting polynomials in each row. A list in the third column splits \([0,\infty)\) at the indicated values.

{
\begin{longtable}[]{@{}lllll@{}}
\TableHead{Minimum coefficients after subdivision}{\textbf{polynomial} & \(x\) interval & \(y\) cuts & \textbf{degrees} & \textbf{minimum coefficient}}
\(L_+\) & \([0,2]\) & \(1,2\) & \(14,7\) & \(2190857518080000\) \\
\(L_+\) & \([2,4]\) & \(1,4\) & \(14,7\) & \(3505372028928\) \\
\(L_-\) & \([0,4]\) & \(3\) & \(15,7\) & \(3505372028928\) \\
\(L_2\) & \([0,4]\) & \(3\) & \(19,12\) & \(0\) \\
\end{longtable}
}

All powers after the substitution have nonnegative arguments. Finite right endpoints follow by continuity. This proves (R).

Finally put \(m_k=\sum_{j=0}^4\binom4j(-1/19)^j(2k+2j-1)!!\), taking \((-1)!!=1\). These are the exact Gaussian moments \(\mathbb E[S^{2k}(1-S^2/19)^4]\). Integration of (R) over the positive half-line gives the two upper bounds

\[\certdisplay{ \frac{m_1+.45^2(m_3-4m_2+4m_1)}9,\qquad
\frac{m_2-1.28m_1+.4096m_0}{18}.}\]

\subsection{Covariance for the perturbed field}\label{covariance-for-the-perturbed-field}

Take independent parameter intervals

\[\certdisplay{ \begin{gathered}
 .691\le A\le.713,\quad .080\le B\le.089,\quad
 .00294\le C\le.00307,\quad .971\le D\le1.002,\quad .093\le E\le.098,\\
 .246\le v\le.271,\qquad a=v^2,\qquad
 x=t(z)=z\frac{A+Bz^2+Cz^4}{D+Ez^2},\quad z>0,\qquad s=x^2.
\end{gathered}}\]

With \(\phi,\Phi\) the standard normal density and distribution function, put

\[\certdisplay{ \begin{aligned}
\chi(x)&=-\sqrt2 z\phi(z)+(.36/\sqrt2)(2\Phi(z)-1),&
G''(x)&=2\phi(z)(D+Ez^2)/t'(z),\\
k(s)&=-G'''(x)/(12x),& j(s)&=\chi(x)/x,\\
c(s)&=2j'(s)+sj''(s),&d(s)&=-5j''(s)-2sj'''(s),\quad q_a=c+ad.
\end{aligned}}\]

We will prove

\[\certdisplay{  \frac{s q_a(s)^2}{2(1.39)}\le 1.04 k(s)+.000008,\qquad
 k(s)\ge .000115+.000065(9.7-s),\qquad k(s)>0.}\]

The inequalities extend to zero by continuity. The affine lower estimate implies \(\int k\,d\mu\ge.000115\) for every probability measure on \([0,\infty)\) of mean at most \(132v^2\).

\textbf{Removing the apparent singularity.}

Put \(u=z^2\), \(N=A+Bu+Cu^2\), \(R=D+Eu\), \(w=N/R\), \(g=t'(z)=w+2uw'\), \(\lambda=E/R\) and \(H=g/w\). Primes on functions of \(u\) here denote \(u\) derivatives. Then

\[\certdisplay{  Z=\frac{w'}w=\frac{BD-AE+Cu(2D+Eu)}{NR},\qquad
 V=\frac{w''}w=\frac{2(CD^2-BDE+AE^2)}{NR^2},\qquad
 H=1+2uZ,}\]

\[\certdisplay{  \rho=\frac{g'}g=\frac{3Z+2uV}H,\qquad
 \sigma=\frac{g''}g=\frac{(5-6u\lambda)V}H .}\]

Indeed \(BD>AE\) and \(4AC>B^2\), so \(Z,V,\rho>0\) and \(H\ge1\). For \(p=e^{-u/2}\) we have

\[\certdisplay{  K=w^2g^2k=\frac{pN(1+2\rho-2\lambda)}{6\sqrt{2\pi}}>0.}\]

This follows by applying \((2z/g)\partial_u\) to \(G''=2\phi(z)R/g\), and using \(2\lambda\le2E/D<1\).

Put \(y=u-.64\), \(f=2-y(1+2\rho)\) and \(h=-1-6\rho+y(2\rho+6\rho^2-2\sigma)\). Then

\[\certdisplay{  \chi'=\frac{p y}{\sqrt\pi g},\qquad
 \chi''=\frac{pzf}{\sqrt\pi g^2},\qquad
 \chi'''=\frac{p((1-u)f+2uh)}{\sqrt\pi g^3}.}\]

Here \(h=f'-2\rho f\). Let \(I=\int_0^1 b^2 e^{-ub^2/2}\,db\). Integration by parts gives \(\sqrt\pi\chi=z(-.64p+.36u I)\). Applying \(\partial_s=(2x)^{-1}\partial_x\) to \(j=\chi/x\) gives \(4x^3c=x^2\chi''+x\chi'-\chi\) and \(4x^3d=\chi''-x\chi'''\). Combining these equalities yields

\[\certdisplay{  T=4\sqrt\pi w^3 H q_a
 =p\left(\frac fH+1+1.28Z+
       a\frac{(1+2Z)f-2h}{g^2}\right)-.36 I H.}\]

We can now control the two signs of \(T\) separately. Write

\[\certdisplay{  B_*=\frac fH+1+1.28Z+\frac a{g^2}((1+2Z)f-2h),\qquad
 T=p B_*-.36 I H .}\]

The desired square estimate is equivalent to

\[\certdisplay{  uT^2\le 32\pi(1.39)(1.04K+.000008 w^4H^2).
 }\tag{Q}\]

At small \(u\) we will only need the \(K\) term. At large \(u\) the integral \(I\) has a polynomial tail, and the second term pays for it. All decimal comparisons below involve rational functions and exponentials with arguments of magnitude at most six. For instance, to check \(e^x\) for \(0\le x\le6\), raise the Taylor sum through degree seven at \(x/8\) to the eighth power. For an upper bound add twice the next term before taking the power. Use reciprocals for negative arguments.

\textbf{Uniform estimates.} The following bounds keep the dependence between the numerator and the derivative of the threshold.

\[\certdisplay{ \begin{gathered}
 w\ge .689,\qquad w\ge L(u)=.624+.0272u,\qquad 0<Z\le.04,\\
 Z\ge.011\ (0\le u\le3),\quad Z\ge.02\ (3\le u\le15),\quad
 uZ\ge.25\ (u\ge15),\\
 0<\rho\le.12,\qquad -.009\le\sigma\le10C/N<.045 .
\end{gathered}}\]

The first line for \(w\) follows from monotonicity and the positive quadratic \(.065752-.0084064u+.0002744u^2\) obtained on clearing the denominator.

For \(Z=N'/N-E/R\), the upper bound uses the smallest \(A,E\), the largest \(C,D\) and either endpoint of \(B\) by linear fractionality. Reverse these choices for the lower bounds. To spell out the short coefficient checks, multiply each margin by \(NR\) and use \(z\) as in the table. The entries are common lower bounds at the two endpoints of \(B\).

{
\begin{longtable}[]{@{}llrrrr@{}}
\TableHead{Common coefficient bounds at both endpoints of \(B\)}{\textbf{Margin} & \textbf{Variable} & \textbf{Constant} & \(z\) & \(z^2\) & \(z^3\)}
\(.04-Z\) & \(u\) & .00278 & -.000376 & .000135 & 0 \\
\(Z-.011\) & \(u\) & .00019 & .00399 & .00016 & -.0000032 \\
\(Z-.02\) & \(u-3\) & .00274 & .00276 & 0 & -.0000058 \\
\(uZ-.25\) & \(u-15\) & .80 & .20 & .012 & .00021 \\
\end{longtable}
}

The first quadratic has negative discriminant. The next two rows use \(z\le3\) and \(z\le12\), respectively. For \(\rho\le.12\), substitute \(V=2(C/N-\lambda Z)\). We need

\[\certdisplay{  (3-4u\lambda-.24u)Z\le .12-4uC/N.}\]

The right side is positive since \(N\ge.17u\) by the arithmetic-geometric mean inequality. If the left coefficient is positive use \(Z\le.04\) and \(4C/N\le .16\lambda+.0096\), immediate from \(N\ge.691+.08u\) and \(\lambda\ge1/(10.78+u)\). Finally \(0<V\le2C/N\) gives the bounds on \(\sigma\).

\textbf{The affine lower estimate.} It suffices to show \(10^6 k+65uw^2\ge745.5\). For \(u\ge13.5\) the second term suffices by \(w\ge L(u)\). Up to \(13.5\) we have

\[\certdisplay{  k=\frac{p(R+2R\rho-2E)}{6\sqrt{2\pi}\,w^3 H^2}
 \ge \frac{.031p}{w^3}.}\]

Indeed \(R-2E\ge .775+.093u\), and this dominates \(.031(15.04)(1+.08u)^2\) at both endpoints and hence throughout by concavity.

Through \(u=4\), \(w\le1\) suffices. On \([4,10]\) minimize \(31000p/w^3+65uw^2\) in \(w>0\). The minimum is \((325/3)u\,w_0^2\) at \(w_0^5=93000p/(130u)\). It decreases in \(u\) there and \(w_0(10)>.86\), giving more than \(800\). For \(10\le u\le13.5\), \(w_0(u)\le w_0(10)<.89<L(u)\). Substituting \(L(u)\) gives a convex function of \(u\) since the first term is log-convex and the second is a polynomial with positive coefficients. At \(11\) its value exceeds \(769\) and its derivative lies between \(-4\) and \(-3\) by \(.00408<e^{-5.5}<.00409\). Its tangent proves the claim.

\textbf{The positive part of \(T\).} Put \(J=T/p\). It suffices for (Q) that

\[\certdisplay{  u p J_+^2\le1.04(9.29)N(1+2\rho-2\lambda)}\]

since \(32\pi(1.39)/(6\sqrt{2\pi})>9.29\). For \(u\ge1.6\) we have \(f\le1.04\) and \(-2h\le2+12\rho+40uC/N\). Thus, using \(a/g^2\le.155\),

\[\certdisplay{  J\le1.04+1.052+.155(1.08(1.04)+3.44+40(.00307)/.17)<2.92 .}\]

Now \(up\le2/e<.736\), \(N\ge.819\) and \(1-2\lambda\ge.798\) suffice.

On \([0,1.6]\) write \(r=\rho\). Here \(.03\le r\le.12\) by \(r\ge3Z/(1+2uZ)\). Also \(f>0\), \(I/p\ge1/3+u/15\) by the first two terms of the exponential, and

\[\certdisplay{  -2h\le 2+12r+.66(.64-u)_++ .18(u-.64)_+.}\]

These estimates give \(J\le A_r-B_r u\) as follows.

{
\begin{longtable}[]{@{}lrr@{}}
\TableHead{Affine upper bounds \(J\le A_r-B_r u\)}{\textbf{Interval} & \(A_r\) & \(B_r\)}
\([0,.4]\) & \(4.4+3.36r\) & \(1.16+2.31r\) \\
\([.4,1.6]\) & \(4.275+3.35r\) & \(1.18+2.31r\) \\
\end{longtable}
}

For the first row use \(H\ge1\). In the second, \(2uf\ge1.28H\) by checking the endpoints with \(H\le1+.08u\) and the smaller of the two affine bounds for \(f\) at \(r=.03,.12\). Thus \(f/H+1.28Z\le f\). Also \((1+2Z)/H^2\le1.016\), and the last two terms in the estimate for \(-2h\) sum to at most \(.173\).

The square of an affine function divided by a positive affine function is convex. Thus it suffices to bound

\[\certdisplay{  R_r(u)=\frac{up(A_r-B_r u)^2}{9.29(.691+.08u)(.798+2r)}}\]

at \(r=.03,.12\). The logarithm is concave in \(u\) by differentiation. In the first row both ratios are increasing at \(.4\) and are below \(.92\) there. In the second row at \(.75\) the values are below \(1.019,.915\) and the logarithmic derivatives have magnitudes below \(.001,.087\), respectively. The two tangent lines for the logarithms give \(R_r<1.04\) throughout.

\textbf{The negative part of \(T\).} Up to \(u=3\) we have \(f\ge-.927\) and \(-2h\ge.44\). Indeed for \(y\ge0\) use \(4\rho+12\rho^2\le.66\) and \(\sigma\ge0\), and for \(y<0\) use \(\sigma\le.045\). Hence \(B_*>-.02\) and \(T>-.17\) by \(I\le1/3\). This suffices in (Q) since \(p\ge e^{-1.5}\).

For \(u\ge3\) we have \(I\le\sqrt{\pi/2}\,u^{-3/2}\) by extending its integral to infinity. Thus

\[\certdisplay{  \sqrt u\,(-T)\le \sqrt u\,p(-B_*)+.452H/u .}\]

The square root of the right side of (Q) dominates \(\sqrt{P^2+Q^2}\), where

\[\certdisplay{  P=\sqrt{8p}(.83+.048u),\qquad Q=.0334w^2 H.}\]

Indeed \(N\ge(.83+.048u)^2\) and \(1-2\lambda\ge1-2/(9.9+u)\).

On \(3\le u\le15\) we have \(-B_*\le u-2\). To check this put \(d=1+.04u\le H\) and \(F=2-1.24y<0\). Since \(\sigma\ge0\),

\[\certdisplay{  B_*\ge1+F/d+.155\min(0,1.08F+2-.66y)/d^2 .}\]

Adding \(u-2\) and clearing denominators gives either \(1.7936-.28u+.04u^2\) or \(2.63672064-.518132u+.0288u^2+.0016u^3\). In both the quadratic part is positive. Divide the bound for \(\sqrt u\,(-T)\) by \(P\). It is at most \(U+V_0\) for

\[\certdisplay{  U=\frac{\sqrt u(u-2)e^{-u/4}}{\sqrt8(.83+.048u)},\qquad
 V_0=\frac{.452(1/u+.08)e^{u/4}}{\sqrt8(.83+.048u)} .}\]

Differentiating the logarithms shows that \(U\) is log-concave and \(V_0\) log-convex. At \(6.6\), \(U<.700\) and \(0<(\log U)'<.002\). At \(10\), \(U\) is decreasing. The tangent at \(6.6\) on the first interval and the left endpoint thereafter give the first row below. Use both endpoints for the second row.

{
\begin{longtable}[]{@{}lrrrr@{}}
\TableHead{Upper bounds for \(U\) and \(V_0\)}{\textbf{Function} & \([3,10]\) & \([10,12]\) & \([12,14]\) & \([14,15]\)}
\(U\) & .71 & .57 & .44 & .32 \\
\(V_0\) & .27 & .38 & .54 & .65 \\
\end{longtable}
}

Every column sums to less than one. Finally for \(u\ge15\) use \(H\ge1.5\), \(f\ge-1.24u\) and \(-2h\ge-.70u\), which allows \(\sigma\) to be negative. Then \(-B_*\le1.1u\). The first contribution to \(\sqrt u\,(-T)\) is below \(.35P\) and the second below \(.85Q\). Both ratios of the majorants to \(P,Q\) decrease from their values at \(15\), using \(w\ge L(u)\). Since \(.35^2+.85^2<1\), Cauchy-Schwarz proves (Q) on the entire tail.

\subsection{Reproducing the lower calculation}\label{reproducing-the-lower-calculation}

Run \texttt{python -B -S -X utf8 replay.py} from the supplemental directory \texttt{anc} with assertions enabled. The replay runs six checks. The two shift tests bound the calibrated and signed errors. The matrix and translation tests control the projection and the original covariance. The final two programs check the paired signs, the rectangle hypotheses and the score on the chords, including the Gaussian quadrature. The perturbed covariance estimate above needs no numerical subdivision. The programs use only the Python standard library. The tested interpreter was Python 3.14.

The Gaussian saving in the even price has a separate analytic proof above. For a cross-check, \texttt{assumptions.py} also calls \texttt{discount.py}, which uses the shorter interval ending at \(1.479t\) and integrates a Taylor lower bound. This older estimate is sufficient too, since \(.479^2<1-a_0/a_1\). Neither that integration nor its rounding of the scale is needed for the polynomial proof.

\hypertarget{rounding}{}

\section{A two-angle rounding with a finite mixture}\label{a-two-angle-rounding-with-a-finite-mixture}

\begin{statementblock}{Theorem}{upper}{A mixture of roundings}
For arbitrary finite real matrices,

\[\certdisplay{                     K_G<1.7795827 .}\]

\end{statementblock}

Write \(A(P)=(2/\pi)\arcsin P\) for the hyperplane rule and \(\|P\|_1=\sum_j|[t^j]P|\) for the coefficient norm. The tensor construction in the introduction makes this rule available whenever \(P\) is odd and \(\|P\|_1\le1\).

\subsection{The cost of leaving an error}\label{the-cost-of-leaving-an-error}

Write \(B(F)=[t]F-\sum_{j>1}|[t^j]F|\). The introduction gives \(1/K_G\ge B(F)\) for a rounding kernel. Moreover \(B(F+E)\ge B(F)-\|E\|_1\). We will use this twice. First we choose a positive mixture whose members cancel much of one another\textquotesingle s nonlinear part. We can afford to leave the rest in the score. Second we will estimate the cost of approximating each member.

For example, \(P(t)=pt-(1-p)t^3\) has unit coefficient norm. The cubic coefficient of \(\arcsin P\) is \(p^3/6-(1-p)\), which can have either sign. The order of operations matters. We add the signed coefficients of all members before taking absolute values.

\subsection{The six Gaussian inputs}\label{the-six-gaussian-inputs}

The construction starts from van Neerven\textquotesingle s periodic variant of Ren\textquotesingle s threshold in A five-dimensional rounding scheme for the real Grothendieck constant, v2, Sections 3 and 4 \cite{five}. A later numerical specification, Sections 1 and 5 \cite{upper} reports \(K_G\le1.77959765\). The following proof uses none of these numerical estimates. We add a Gaussian pair with correlation \(-t^3\). Its value can move the threshold even when the sum of the five transverse signals is fixed. The resulting two-angle waves still factor into one-variable functions.

All inputs are rational except for the indicated mathematical constants. Read the transfer pairs \(\mathcal D\) from the upper comparison table in the appendix. Decimal constants are exact. Set \(p=0.928507668500352\), \(P(s)=ps-(1-p)s^3\) and

\[\certdisplay{  d(u)=10^{-15}\sum_{(j,n)\in\mathcal D}(nu^j-|n|).}\]

Use six independent pairs of standard normals. In the order \(w,x_1,\ldots,x_4,z\) their correlations are

\[\certdisplay{              P(t)+t d(t^2),\quad -t,\ -t,\ -t,\ -t,\quad -t^3.}\]

Put \(\eta=\|d\|_1=0.000011082852554\). The constant term of \(d\) is \(-\eta/2\) and the coefficient of \(u\) is negative. Thus \(p+d(0)>0\) and the two contributions to \(t^3\) in the first covariance have the same sign. Its coefficient norm is \((p-\eta/2)+(1-p)+\eta/2=1\). All six pairs are therefore admissible by the tensor construction.

Put \(A_0=7.3\), \(\omega=\pi/24\), \(c=0.160251833972943\). With \(T_n(\cos v)=\cos(nv)\) set

\[\certdisplay{  \begin{aligned}
 r(A_0 y)&=\sum_{j=0}^{33}\rho_j T_{2j+1}(y),&
 \theta&=\omega\left(\sum_{j=1}^4r(x_j)+cz\right),&
 \phi&=4z/5 .
 \end{aligned}}\]

There are two displacements, indexed by \(\sigma=o,i\) for outer and inner,

\[\certdisplay{  \begin{aligned}
 V_\sigma(\theta,\phi)
 &=\sum_{h=1}^{27}\beta_{\sigma h}\sin(2h\theta)
   +\sum_{m=0}^2\sum_{h=1}^{18}d_{mh}\cos(m\phi)\sin(2h\theta)\\
 &\quad+\sum_{m=1}^2\sum_{h=0}^{17}e_{mh}\sin(m\phi)\cos(2h\theta).
 \end{aligned}}\]

Read \(\rho,\beta_o,\beta_i\) and the arrays \(d,e\) from the next three tables in the appendix. Multiply each entry by \(10^{-15}\).

On the box \(\max_j|x_j|\le A_0\) let \(f_\sigma=\operatorname{sgn}\sin(\omega w+\theta+\omega V_\sigma)\). Set both functions to zero outside the box. There is no restriction on \(z\). For a standard normal argument \(x\) let

\[\certdisplay{  g(x)=\tfrac14\sum_{s\in\{1.37,1.39,1.41,1.43\}}
             {\bf1}_{\{|x|\le s\}},\qquad u=\prod_{j=1}^4g(x_j).}\]

Both players use the odd conditional mean \(f=f_o+u(f_i-f_o)\). They choose independently given their inputs, with private fair signs outside the box. Denote the expected product by \(H(t)\). For example, one coordinate of magnitude \(1.40\) and three below \(1.37\) give \(u=1/2\). The inner contribution to the square of the conditional mean then has factor \(u^2=1/4\). A shared phase choice would change that factor and invalidate the tail estimate below.

\subsection{A cutoff independent of the transferred degrees}\label{a-cutoff-independent-of-the-transferred-degrees}

Write \(h_n=\operatorname{He}_n/\sqrt{n!}\) for normalized probabilists\textquotesingle{} Hermites. Let \(C_{ak\ell}\) sum the squared coefficients of \(f\) with order \(a\) in \(w\), total order \(k\) in the four \(x\)\textquotesingle s and order \(\ell\) in \(z\). The Hermite generating function gives \(\mathbb E h_n(X)h_m(Y)={\bf1}_{n=m}v^n\) at correlation \(v\). Thus

\[\certdisplay{  H(t)=\sum_{a,k,\ell} C_{ak\ell}
       (P(t)+td(t^2))^a(-t)^{k+3\ell},
 \qquad \sum C_{ak\ell}\le1.}\]

Only odd \(a+k+\ell\) occur. The series converges in coefficient norm.

\subsection{One Fourier estimate for both truncations}\label{one-fourier-estimate-for-both-truncations}

A direct contour estimate on the perturbed covariance would multiply a coefficient of grade \(359\) by the radius to that power. Instead use \(\zeta=P(s)+sy\) and substitute \(s=t\), \(y=d(t^2)\) only after expanding. For transverse order \(b=k+3\ell\) write

\[\certdisplay{  H_b(s,y)=\sum_{a,k+3\ell=b} C_{ak\ell}\zeta^a .}\]

We keep the terms of \(s\) degree below \(J=127\) and \(y\) degree at most one. Multiplication by \((-t)^b\) does not increase their coefficient norm. We give bounds valid for \textbf{every} transfer of norm at most \(\eta\). Thus no convolution of the transfer coefficients is needed to estimate the error.

\textbf{The same frequencies see both errors.} At fixed transverse input the response is a mixture of translates of the square wave, or zero. Its Fourier expansion in \(w\) has terms \(f_n e^{\mathrm i n\omega w}\) for signed odd integers \(n\), with \(|f_n|\le2/(\pi|n|)\). Write \(\Pi_b\) for projection onto transverse order \(b\). Gaussian averaging gives

\[\certdisplay{  H_b(s,y)=\sum_{n,m}
  \mathbb E[(\Pi_b f_n)(\Pi_b f_m)]
  \exp[-(x^2+z^2)/2-\zeta xz],
 \qquad x=n\omega,\quad z=m\omega .}\]

Use bounded Fejer means first for real correlations near zero. Orthogonality and Cauchy-Schwarz bound the sum over \(b\) of the absolute prefactors by \(4/(\pi^2|nm|)\). This gives absolute convergence and analytic continuation for \(|\operatorname{Re}\zeta|<1\). Both frequency signs are included. The product in the formula is bilinear.

On \(|s|=R\) let \(a_0=1-R\eta\), \(v=\operatorname{Re} P(s)\) and \(Q=a_0(x^2+z^2)+2vxz\). For the full series, and then for just the terms of \(y\) degree at least two, we obtain

\[\certdisplay{ \begin{aligned}
 \sum_{b,h\ge0}\eta^h |[y^h]H_b(s,y)|
 &\le \frac4{\pi^2}\sum_{n,m}\frac{e^{-Q/2}}{|nm|},\\
 \sum_{b\ge0,h\ge2}\eta^h |[y^h]H_b(s,y)|
 &\le (R\eta)^2\frac{2\omega^2}{\pi^2}
                 \sum_{n,m}x^2 e^{-Q/2}.
\end{aligned}}\]

Indeed \(R\eta |xz|\le R\eta(x^2+z^2)/2\). For the second line the exponential remainder contributes the additional factor \((R\eta xz)^2/2\). Cancel \(|nm|\) and use symmetry to replace \(|xz|\) by \((x^2+z^2)/2\) in the upper bound.

\textbf{Two Gaussian sums.} The frequency spacing is \(h_0=2\omega=\pi/12\). For \(0<d_0\le1\), the sum of \(e^{-d_0 x^2/2}\) on any translate of \(h_0\mathbb Z\) is at most \(1.0001\sqrt{2\pi/d_0}/h_0\). With a factor \(x^2\) the same bound divided by \(d_0\) suffices. In fact Poisson summation gives the corresponding integrals divided by \(h_0\) as the zero modes. Differentiating the Gaussian transform for the second sum bounds either relative error by

\[\certdisplay{  2\sum_{j\ge1}(1+2u_j)e^{-u_j}<10^{-4},
 \qquad u_j=288j^2/d_0,}\]

using \((1+2u)e^{-u}\le e^{-u/2}\) for \(u\ge288\).

Complete the square in \(z\), leaving \(d_0=a_0-v^2/a_0\) in \(x\). For the first line replace \(1/|nm|\) by \((n^{-2}+m^{-2})/2\). The sum of \(n^{-2}\) over signed odd integers is \(\pi^2/4\). Dropping the remaining Gaussian in \(x\) gives the first bound below. Keeping its second moment gives the second bound, after removing \((R\eta)^2\),

\[\certdisplay{  \frac{1.0001\sqrt{2\pi/a_0}}{h_0}<9.58,\qquad
 \frac{1.001 a_0}{\pi(a_0^2-v^2)^{3/2}} .}\]

\textbf{Choosing the circles.} Put \(L=pR\), \(D=(1-p)R^3\). With \(\theta\) the angle from the nearer real ray, \(|v|=(L+3D)\cos\theta-4D\cos^3\theta\). At \(R=1.214\), differentiation gives \(v^2\le(L+3D)^3/(27D)<.9994^2<a_0^2\). The same strip condition holds inside by harmonicity. In each consecutive pair of \(s\) degrees only one can occur for a given \(b\), since \(a+b\) is odd. Apply Cauchy\textquotesingle s formula at that degree and sum over \(b,h\) inside the integral, using the smaller degree for the radius factor. Thus all degrees from \(J\) on cost at most

\[\certdisplay{            9.58 R^{-J}/(1-R^{-2})<.61\cdot10^{-9}.}\]

For the second line choose \(R=1.08\). Here \(L>9D\) so \(|v|\) decreases on the quadrant. At \(\theta=j\pi/12\) for \(j=0,\ldots,5\) the second bound above is less than \(4.68,4.14,2.62,1.25,.61,.38\), respectively, by substitution. Their mean is below \(2.30\). Pair the \(s\) degrees starting at zero. The cost of all discarded \(y\) degrees in the retained part is at most

\[\certdisplay{            2.30(R\eta)^2/(1-R^{-2})<2.32\cdot10^{-9}.}\]

This proves both error estimates before specifying any phase coefficients.

For use below put \(P_{ah}(t)=[y^h][(P(t)+ty)^a]_{t^{<J}}\), where the inner brackets discard \(t\) degrees at least \(J\). We retain \(P_{a0}+d(t^2)P_{a1}\). Put \(b_a=\|P_{a0}\|_1\). Since differentiating a term in the linear slot costs at most \(a/p\), the retained norm is at most \((1+a\eta/p)b_a\le1.002 b_a\) for \(a<J\).

\subsection{Fourier amplitudes of the square wave}\label{fourier-amplitudes-of-the-square-wave}

For the remaining calculations integrate the square wave against \(h_a(w)\). On the box the result for each phase, up to a sign depending only on \(a\), is

\[\certdisplay{  \sum_{k\ge1,\ k\ {\rm odd}}\alpha_{ak}
             \chi_a(k(\theta+\omega V_\sigma)),\quad
 \alpha_{ak}=\frac4{\pi k}\frac{e^{-(k\omega)^2/2}(k\omega)^a}{\sqrt{a!}},}\]

where \(\chi_a\) is cosine for odd \(a\), sine otherwise. This follows by integrating the bounded Fejer means of the square wave and using the Hermite generating function. The series after integration converges absolutely. For \(a<J\) the sum from \(k=153\) on is below \(10^{-25}\). Indeed for \(v\ge20\) the factor \(e^{-v^2/2}v^a/\sqrt{a!}\) is largest at \(a=126\), below \(10^{-27}\) at \(20\), and decreases by a factor below \(1/10\) per step \(2\omega\) by its logarithmic derivative.

The sum of the amplitudes is below three for every \(a\). For \(a=0\) bound the first four terms by \(4/(\pi k)\). Inside the factor \(4/\pi\) the tail is at most

\[\certdisplay{  \frac12\int_7^\infty e^{-(\omega x)^2/2}\frac{dx}{x}
 \le\frac{e^{-(7\omega)^2/2}}{2(7\omega)^2}.}\]

For \(a\ge1\) put \(g_a(v)=e^{-v^2/2}v^{a-1}/\sqrt{a!}\). Its maximum is at most one by the exponential series. Its integral \(I_a\) over the positive half-line is at most \(1.26\), since \(I_1=\sqrt{\pi/2}\), \(I_2=1/\sqrt2\) and \(I_{a+2}=a I_a/\sqrt{(a+1)(a+2)}\). By unimodality the sum on a grid of step \(2\omega\), multiplied by the step, is at most the integral plus one step times the maximum. This follows by counting grid points in each superlevel interval. Hence the amplitude sum is at most \((2/\pi)(I_a+2\omega)<1\).

\subsection{From the two angles to one-dimensional moments}\label{from-the-two-angles-to-one-dimensional-moments}

All floors below round down, including on negative inputs. We use \(D_0=2^{448}\) for elementary functions and \(A_1=2^{92}\) for the angle tables. A unit on a grid of denominator \(D\) means \(1/D\).

\textbf{Elementary functions.} Use the first 100 terms of the alternating arctangent series in \(16\arctan(1/5)-4\arctan(1/239)=\pi\), then floor. The error is below two \(D_0\) units. For \(e^{iv}\) or \(e^v\) with \(|v|\le200\) and \(v\le0\) in the real case, divide the argument by \(1024\), take Taylor terms through order \(96\), then square ten times. The tail before squaring is below \(2(1/5)^{97}/97!\). Successive terms computed by multiplying and dividing by the order incur at most five units of error each by induction. Squaring amplifies errors by at most three and adds at most two units per step. The final error is below \(2^{-410}\). For \(\mu_n(v)=e^{-v^2/2}v^n/\sqrt{n!}\) and the normal amplitudes, start at \(n=0\) and multiply by \(v/\sqrt n\) at each step, using floored square roots. For the frequencies \(|v|<20\) here, the initial and local errors are below \(2^{-395}\) using \(|\mu_n|\le1\), \(\alpha_{ak}\le2\) and argument errors below \(10/D_0\) in \(v\). Consecutive multipliers over \(l\) steps have product bounded by \(20^l/\sqrt{l!}\le e^{200}<2^{289}\), using the strict slack in the frequency bound for the root floors. Thus the error through order \(126\) is below \(2^{-95}\) before conversion to the \(A_1\) grid, and below three \(A_1\) units afterwards.

\textbf{Interpolation.} Evaluate the finite wave sum through \(151\) at \((\theta,\phi)=(\pi j/N,2\pi l/M)\), \(N=1024\), \(M=128\). The first variable is antiperiodic under translation by \(\pi\). Modulate by \(e^{-{\rm i}\theta}\) and apply normalized discrete Fourier transforms. Use odd frequencies \(-N+1,\ldots,N-1\) in \(\theta\) and \(-M/2+1,\ldots,M/2\) in \(\phi\). At positive first frequency multiply the coefficient by \(\mathrm i\) for even \(a\). Simultaneous reversal of both angles shows that the transformed values at opposite \(\phi\) before the second transform are conjugate. Taking twice the real part after that transform gives real weights \(W^\sigma_{aim}\) of \(\chi_a((2i+1)\theta+m\phi)\). Discard the unpaired frequency \(M/2\), charging both signs of the first frequency by this same doubling.

For the interpolation error take one complex variable at a time. On the strips \(|\operatorname{Im}\theta|\le.07\) and \(|\operatorname{Im}\phi|\le1\), with the other variable real, we have \(|\operatorname{Im}(\theta/\omega+V_\sigma)|<2.04\) and \(<1\) respectively. Here is a check using only sums of absolute coefficients. Group the positive \(h\) in consecutive blocks ending at \(6,12,15,18,21,24,27\). In thousandths the sums in either phase are below \(365,187,61,39,9,4,2\), respectively. Multiply these bounds by the corresponding bounds \(.95,\allowbreak 2.59,\allowbreak 4.03,\allowbreak 6.18,\allowbreak 9.44,\allowbreak 14.38,\allowbreak 21.90\) on \(\sinh(.14h)\) and add \(.07/\omega\). For the second strip the two groups \(m=1,2\) contribute at most \(.330\sinh(1)+.151\sinh(2)\).

Move the contours for all normal orders together. For each wave \(k\) the Euclidean norm of \((\alpha_{ak})_{a<J}\) is at most \(4/(\pi k)\) by the exponential series. Summing over odd \(k\le151\) gives less than \(4.1\) by summing the first eight terms and integrating \(1/(2x)\) from \(15\) to \(151\) inside the factor \(4/\pi\). Thus the vector norms on the strips are at most \(4.1e^{40.8}\) and \(4.1e^{20}\). Counting each omitted frequency twice, including its alias, gives a uniform Euclidean error at most

\[\certdisplay{  16.4\left(\frac{e^{40.8-.07N}}{1-e^{-.07}}
          +N\frac{e^{20-M/2}}{1-e^{-1}}\right)<10^{-11}.}\]

Here \(N\) bounds the first interpolation operator in supremum norm by summing the norms of its coefficients.

On the \(A_1\) grid the phase coefficients have absolute sum below one, so the error of their trigonometric sum is below five units. The first exponential, its square and the odd powers through \(151\) have errors at most \(10,25,3000\) units respectively by telescoping, with two units per complex product. The weighted sum followed by modulation costs below \(2^{16}\) units in total. In each radix-two transform, true partial sums at stage \(s\) have modulus below \(4\cdot2^s\). The error divided by \(2^s\) increases by at most \(20\) units per stage while below \(10^5\) units, since each root has error below three units. This bound holds through both transforms including normalization. Doubling and summing over \(NM/2\) weights gives error below \(3\cdot10^{-18}\) per row.

Keep \(0\le i<130\), \(|m|\le17\). For each phase \texttt{angular\_rows} checks that the vector indexed by \(a\) of discarded absolute sums has Euclidean norm below \(3.18\cdot10^{-9}\). The pointwise mixture is convex. Including the wave tail, interpolation and arithmetic, the \(L^2\) error over the retained normal orders is below \(3.191\cdot10^{-9}\). For coefficient vectors \(v,v'\) the sum of absolute differences of their squares is at most \(\|v-v'\|_2(\|v\|_2+\|v'\|_2)\). Parseval therefore bounds the error in the squared array by \(6.41\cdot10^{-9}\).

\textbf{Integrating the cubic input.} Put \(\nu_{im}=(2i+1)\omega c+4m/5\). The order \(\ell\) coefficient of \(e^{{\rm i}\nu z}\) is \(\mathrm i^\ell\mu_\ell(\nu)\). Keep \(0\le\ell<112\). The omitted squared mass is at most

\[\certdisplay{  \sum_{a<J}\left(\max_{\sigma}
 \sum_{i,m}|W^\sigma_{aim}|
 \sqrt{1-\sum_{\ell<112}\mu_\ell(\nu_{im})^2}\right)^2
 <0.05\cdot10^{-9}.}\]

The first bound follows from the triangle inequality in \(z\) uniformly in \(x\), since the phase probabilities depend only on \(x\). For the numerical comparison \texttt{project\_z} adds \(2048/A_1\) under each square root, covering \(112\) squared terms each computed from values accurate to three units, and rounds the root upward.

Use \(260\) indices \(i\), with \(i'=i\bmod130\). The first block carries the indicator \(g_0(x)={\bf1}_{|x|\le A_0}\), the second \(g_1(x)=g(x)\). Write \(\tau_i=\lfloor i/130\rfloor\) and use the two arrays \(W^{[0]}=W^o\), \(W^{[1]}=W^i-W^o\). Form

\[\certdisplay{  w_{ai\ell}=\sum_m W^{[\tau_i]}_{ai'm}\mu_\ell(\nu_{i'm}).}\]

Use the computed \(\mu\)\textquotesingle s and floor the sums to the grid \(F=2^{62}\). Each angular weight is bounded by seven by the grid average. Even for a difference, the \(\mu\) errors cost at most \(14\cdot35\cdot3/A_1<1/F\) per entry. Including floors, the \(L^2\) cost is at most \(2\sqrt{127\cdot112}\,260/F\) by summing over frequencies first. The squared array changes by less than \(4\cdot10^{-14}\).

\subsection{The four transverse coordinates}\label{the-four-transverse-coordinates}

For \(X\) standard normal put \(v_i=(2i'+1)\omega\). Compute

\[\certdisplay{  \begin{aligned}
 V_{in}&=\mathbb E\,g_{\tau_i}(X)h_n(X)
 \begin{cases}
 \cos(v_i r(X)) & n\ \text{even},\\
 \sin(v_i r(X)) & n\ \text{odd},
 \end{cases}\\
 U_q(h)&=\mathbb E\,h(X)\cos(2q\omega r(X)),\\
 X_{ij}(t)&=\left(\sum_{n<B}V_{in}V_{jn}t^n\right)^4\bmod t^B,
 \qquad B=3072 .
 \end{aligned}}\]

Only \(a+k+\ell\) odd contributes. For such indices with \(k<B\), the squared mass at \((a,k,\ell)\) is \(\sum_{ij}w_{ai\ell}w_{aj\ell}[t^k]X_{ij}\) for the approximated response. Indeed each odd coordinate order contributes a factor \(\mathrm i\) from the complex wave. For a fixed multi-index the phase is common to all frequencies and disappears on squaring. Multiplication over four independent coordinates gives the fourth power.

For all \(k\) of parity \(e=1-a-\ell\bmod2\), the corresponding factor replacing \([t^k]X_{ij}\) is

\[\certdisplay{  Y_{ij,e}=\tfrac12\left(U_{|i'-j'|}(h)^4+
                (-1)^e U_{i'+j'+1}(h)^4\right),
 \qquad h=g_{\tau_i}g_{\tau_j}.}\]

This follows by taking the inner product of the even parts (cosines) or the odd parts (sines) and applying the product formulas. Thus one needs \(U\) for \(g_0,g,g^2\). The last uses weights \((7,5,3,1)/16\) at increasing radii, since the smaller of two radii gives the intersection. Subtract the retained parity sum of \(X_{ij}\) from \(Y_{ij,e}\) and sum against \(b_a w_{ai\ell}w_{aj\ell}\) over \(a,i,j,\ell\). This is precisely the weighted omission for \(k\ge B\). The computed value in \texttt{combine} is between zero and \(57\cdot10^{-9}\).

For the retained terms form two polynomials per pair,

\[\certdisplay{  D_{ij,h}(t)=\sum_{a,\ell}(-1)^{a+1}w_{ai\ell}w_{aj\ell}
                         t^{3\ell}P_{ah}(t),\qquad h=0,1 .}\]

Take the odd parts of \(\sum_{ij} X_{ij}D_{ij,h}\) and add the second times \(d(t^2)\) to the first. The factor \((-1)^{a+1}\) equals \((-1)^{k+\ell}\) on precisely the selected degrees. This order of operations requires only two long polynomial products per pair.

\subsection{Accuracy of the moments and the polynomial products}\label{accuracy-of-the-moments-and-the-polynomial-products}

\textbf{Quadrature.} For each interval of radius \(s\) scale the following rule on \([-1,1]\) by \(s\). Use \(N_0=4608\), nodes \(\cos(\pi j/N_0)\), \(0\le j\le N_0\), and weights

\[\certdisplay{  \frac{2e_j}{N_0}\left(1-2\sum_{l=1}^{N_0/2-1}
 \frac{\cos(2\pi lj/N_0)}{4l^2-1}-\frac{(-1)^j}{N_0^2-1}\right),}\]

where \(e_j\) is one half at the endpoints and one elsewhere. The weights are positive by telescoping the subtracted absolute values. Discrete cosine orthogonality with the endpoint half weights, obtained by summing roots of unity, gives exactness through degree \(N_0\) on the basis \(T_k\), whose integrals are zero for odd \(k\) and \(2/(1-k^2)\) otherwise.

Take \(R=26/25\) and \(z=A_0\cos(v+{\rm i}\log R)\). Then \(|\operatorname{Im}z|<.30\). To bound \(|\operatorname{Im}r(z)|\) we can exploit cancellation before using the triangle inequality. Form the Laurent polynomial

\[\certdisplay{  L(X)=\frac14\sum_{j=0}^{33}\rho_j(R^n-R^{-n})(X^n-X^{-n}),\qquad n=2j+1.}\]

Up to a factor of modulus one the required imaginary part is \(L(e^{{\rm i}v})\). The single rational check \(\|L^6\|_1<(47/25)^6\) in \texttt{ellipse\_check} gives \(|\operatorname{Im}r(z)|<1.88\) on the entire ellipse. To reproduce it, clear the denominator \(4\cdot10^{15}\cdot650^{67}\) and take the sixth power of the integer polynomial \(X^{67}L(X)\) with this scaling. Harmonicity extends the bounds to all smaller ellipses.

For \(n>0\), extracting coefficients of \(e^{-(z-w)^2/2}\) at radius \(\sqrt n\) bounds \(|h_n(z)e^{-z^2/2}|\) by \(\sqrt{n!}\,n^{-n/2}\exp((\sqrt n+0.30)^2/2)<e^{25}\) through \(4095\), using \(\log(n!)\le(n+1)\log n-n+1\). On the real axis \(106\) suffices. For \(n=0\) use two. Thus the integrands have bounds \(C=e^{25+259\omega\cdot1.88}\) or \(2e^{518\omega\cdot1.88}\) respectively for \(V,U\). Moving the angular contour bounds each positive Chebyshev coefficient by \(2CR^{-k}\). The integral and the positive rule together have norm at most \(4A_0\). Their difference is bounded by \(8A_0CR^{-N_0}/(R-1)<10^{-19}\).

\textbf{Real-node arithmetic.} The cosine table on the \(D_0\) grid has error below \(2^{-310}\). The recurrence starting at \(\cos(\pi/N_0)\) has local error below \(2^{-345}\) and impulse response \(\sin((j+1)\pi/N_0)/\sin(\pi/N_0)\) of magnitude at most \(j+1\). Summing through \(2N_0\) proves the bound. The weights have error below \(2^{-305}\). The Chebyshev recurrence through order \(67\) costs below \(2^{-190}\) even with step amplification three. Telescoping the powers of the unit complex phase through \(518\) gives error below \(2^{-160}\).

Combine reflected nodes. With \(x\) a scaled node, start \(u_{-1}=0\), \(u_0\) equal to the scaled weight times the Gaussian density. Compute

\[\certdisplay{  u_n=(x/\sqrt n)u_{n-1}-\sqrt{1-1/n}\,u_{n-2}.}\]

Exact terms have magnitude below one by the real-axis bound and combined weight bound \(8/N_0\) before scaling. The initial and local errors are below \(2^{-300}\) while the computed terms have magnitude below two. Through order \(64\) the maximum-norm amplification is at most \(\prod_{n=1}^{64}(1+8/\sqrt n)\le e^{128}<2^{185}\), giving error below \(2^{-108}\). Thereafter use the norm with square \(a^2+b^2-(x/\sqrt n)ab\), between half and twice the Euclidean square. The step \((a,b)\mapsto(xa/\sqrt n-b,a)\) preserves it. Restoring the square root costs at most \(2/n\) times this norm. Changing to the next norm costs a factor at most \(1+1/n\) by subtraction of the forms. The remaining amplification is at most \(\exp(3\sum_{n=65}^{4096}1/n)\le64^3\). Thus the error stays below \(2^{-86}\), closing the induction. Floors to \(2^{-80}\) on both factors of each quadrature product cost below \(10^{-19}\) over \(2305\) nodes. The \(U\) sums use the finer grid throughout.

Floor the integrals to units of \(1/Q\), \(Q=2^{56}\). Individual errors are below \(2\cdot10^{-17}\). Averaging for \(g,g^2\) and rounding to nearest leaves errors below \(\varepsilon=3\cdot10^{-17}\).

\textbf{Products.} Each one-coordinate series in \(X_{ij}\) has norm at most one by Parseval on a restricted complex exponential and Cauchy-Schwarz. The error from the moments and product floors is at most \(2\sqrt B\varepsilon+B\varepsilon^2+B/Q<7\cdot10^{-14}\). Square twice, discarding orders at least \(B\) and flooring after each square. Each step adds at most \(B/Q\) to the propagated error \(2e+e^2\) for incoming error \(e\). Thus \(X_{ij}\) has error below \(5\cdot10^{-13}\). The parity factor \(Y_{ij,e}\) has error below \(2\cdot10^{-16}\), and the true parity remainder has magnitude at most one by Cauchy-Schwarz on the omitted orders.

Put \(s_{a\ell}=\sum_i|w_{ai\ell}|\). The checks are \(\sum s_{a\ell}^2<7\) and \(\sum a s_{a\ell}^2<14\). Flooring each \(w_{ai\ell}w_{aj\ell}\) to units of \(1/F\) costs at most \(127\cdot112\cdot260^2/F<2.1\cdot10^{-10}\) over all ordered pairs. Floor each coefficient of \(P_{ah}\) before applying the sign \((-1)^{a+1}\) to units of \(2^{-55}\). This changes each row and \(b_a\) by at most \(64\cdot2^{-55}\). The exact norms for \(h=0,1\) are bounded by \(1,a\). Flooring each \(D_{ij,h}\) to units of \(1/F\) costs at most \(260^2(333+127)/F<7\cdot10^{-12}\) per \(h\). The final transfer and conversion to units of \(10^{-24}\) cost below \(10^{-19}\).

These bounds give combined arithmetic error below \(0.6\cdot10^{-9}\) in the retained polynomial and weighted omission, including the earlier \(w\) error. Indeed the two uses of the product floors each cost below \(1.003\cdot2.1\cdot10^{-10}\) with the multipliers. The two uses of \(X\) and the parity factors together cost below \(8\cdot10^{-12}\).

The integer products use base \(2^{128}\). Before rescaling, the sum over pairs of the norms for either \(D\) row in integer units is below \(15\cdot2^{62+55}\). After multiplication by \(X\) it is below \(16\cdot2^{62+56}\). The two squarings for \(X\) cost below \(4Q^2\) in the same sense per pair. Each is below half the base, so biasing each slot by half the base permits signed extraction without carries. Reduction modulo the base minus or plus one recovers the evaluations of packed \(X\) at \(1\) or \(-1\) by balanced residues, since both have magnitude below \(1.01Q\). Their half sum and half difference give the retained parity sums.

Consequently the polynomial \(\widehat H\) returned by \texttt{combine} in ascending odd degrees, divided by \(10^{24}\), satisfies

\[\certdisplay{  \begin{aligned}
 10^9\|H-\widehat H\|_1
 &<.61+2.32+1.002(6.41+0.05+57)+0.6\\
 &<67.2 .
 \end{aligned}}\]

\subsection{Nineteen profiles suffice}\label{nineteen-profiles-suffice}

Take the unnormalized mixture

\[\certdisplay{  G=48050 H+\sum_{i=1}^{19}w_i A(P_i),\qquad
 T=48050+\sum_i w_i=48070.5911.}\]

The appendix gives \(w_i\) and the odd polynomials \(P_i\). Each has \(\|P_i\|_1\le1\). To choose them we alternated two steps. At fixed polynomials the score is concave in the masses before normalization. At a fixed target slope we subtract that slope times the total mass and optimize by linear programming. We then vary the nonzero coefficients of the polynomials using the derivative of the arcsine. The rounded choices below stand on their own.

\textbf{A bound that also works on the boundary.} A polynomial with \(\|P\|_1=1\) can have an arcsine derivative with infinite coefficient norm. We need its integral. Charge the error only after integrating it.

Put \(C(t^2)=P(t)^2\) and take any polynomial \(U(x)\) with \(U(0)=1\). Define

\[\certdisplay{  D=2(1-C)U'-C'U,\qquad I(t)=\int_0^t P'(r)U(r^2)\,dr .}\]

Then

\[\certdisplay{  \|A(P)-(2/\pi)I\|_1\le
                  \sum_{n\ge1}\frac{|[x^{n-1}]D|}{2n}.}\]

To prove this, differentiate \(\sqrt{1-C}\,U\). Its derivative is \(D/(2\sqrt{1-C})\). Integrate from zero and divide by \(\sqrt{1-C}\). Thus \(I-\arcsin P\) is the integral of

\[\certdisplay{  \frac{P'(r)}{\sqrt{1-P(r)^2}}
 \int_0^{r^2}\frac{D(x)}{2\sqrt{1-C(x)}}\,dx .}\]

Write \(F\) for \(P\) with absolute coefficients and \(D_+\) for \(D\) with absolute coefficients. Bound the power series term by term, using \(F(\sqrt x)^2\) for \(C(x)\). Integrate to one by monotone convergence and reverse the order. After normalization this gives

\[\certdisplay{  \frac2\pi\int_0^1\frac{D_+(x)}2
 \frac{\arcsin F(1)-\arcsin F(\sqrt x)}
      {\sqrt{1-F(\sqrt x)^2}}\,dx .}\]

The quotient is at most \(\pi/2\). Indeed for \(F(\sqrt x)=\cos u\) it is at most \(u/\sin u\) on \(0\le u\le\pi/2\), with the limiting value at zero. This proves the bound. In particular an error at order \(n\) costs only its magnitude divided by \(2n\), uniformly in the profile.

\textbf{The remaining finite checks.} Use \(N=768\) on the first four rows and \(256\) on the remaining fifteen. Starting with \(U_0=1\), floor

\[\certdisplay{    \sum_{j=1}^n(2n-j)C_j U_{n-j}/(2n)}\]

to units of \(10^{-24}\) for \(U_n\), \(1\le n<N\). Higher entries vanish. Each of these floors contributes less than \(10^{-24}\) to the bound just proved. Use the actual residual for \(N\le n\le N-1+\deg C\). The weighted sum of the nineteen bounds is below \(.0022\).

Floor the coefficients of each \(I\) to the same grid to obtain \(\widehat I\). Each has fewer than 800 entries and \(\|\widehat I\|_1<2\). Put \(\lambda=.636619772367581343\), within \(10^{-18}\) of \(2/\pi\) by the Machin series above. Form

\[ \widehat G=48050\widehat H+\lambda\sum_i w_i\widehat I_i.\]

Since the profile masses sum to less than 21, the integral floors and normalization together cost less than \(10^{-15}\). The integer calculation in \texttt{verify\_profiles} gives \(B(\widehat G)>27012.2885\). Consequently

\[ \frac1{K_G}\ge B(G/T)>
 \frac{27012.2885-.0023-48050\cdot68\cdot10^{-9}}{48070.5911}
 >\frac1{1.7795827}.\]

Run \texttt{python -B -S -X utf8 slow\_pulse.py} in \texttt{anc} with assertions enabled.
The program verifies the score, residual bounds and main quadrature using integer and rational arithmetic.

\hypertarget{roots}{}

\section{Two moving roots from one polynomial bound}\label{two-moving-roots-from-one-polynomial-bound}

Put \(q(s)=0.68s+0.104s^3\). The estimate holds for each triple

\[\certdisplay{  (d,\delta,L)=(0.8,0.7,0.34),\ (0.85,0.64,0.34),\ (0.94,0.64,0.336).}\]

Define \(O(s)=(s,0.45s(s^2-2))\), \(E(s)=d(s^2-\delta)\) and \(b_\pm(s)=(\pm O(s),E(s))\). For \(\xi\in\mathbb R^3\) with \(R=\|\xi\|\le0.03\) let \(h_\pm(s)=\xi\cdot b_\pm(s)\). For any real \(A\), the function

\[\certdisplay{  M(\theta)=\tfrac12\sum_\pm\mathbb E|q(S)-A-\theta h_\pm(S)|,\qquad S\sim N(0,1),}\]

satisfies \(M(1)-M(0)-M'(0)\le LR^2\).

\textbf{Proof.} On \(0\le\theta\le1\) the polynomials inside the absolute values have derivatives in \(s\) at least \(0.638+0.27s^2\) since \(\|b_\pm'(s)\|\le1.4(1+s^2)\) by squaring. Their roots have the same sign because the polynomials agree at zero. Differentiate at the moving boundaries to get

\[\certdisplay{  M''(\theta)\le\sum_\pm W(s_\pm)h_\pm(s_\pm)^2,\qquad
 W(s)=\frac{\phi(s)}{0.638+0.27s^2}.}\]

By reflection take both roots nonnegative, writing them as \(s,t\). If the smaller is at most \(1.1\) then both are at most \(1.25\). Indeed at the smaller root the other polynomial has magnitude at most \(0.06\cdot1.1\sqrt{1.81}<0.15\cdot0.638\).

The difficulty in bounding the two rows of this quadratic form separately is that each would pay for both \(O\) and \(E\). Their inner product is a \textbf{difference}. Choose one vector \(p\) for both rows and put

\[\certdisplay{  Z(s)=\frac{E(s)-p\cdot O(s)}{\sqrt{1-\|p\|^2}},\qquad
 N(s)=\|O(s)\|^2+Z(s)^2 .}\]

We show \(W N\le L\) on \([0,1.25]\) with \(p=(0.35,0.30)\) and on \([1.1,\infty)\) with \(p=(0.55,0.50)\). This suffices as follows. The bilinear form

\[\certdisplay{  O(s)\cdot O(t)+Z(s)Z(t)-E(s)E(t)}\]

is positive semidefinite since \(E\) is a unit linear functional of \((O,Z)\). Subtract \(Z(s)Z(t)\) and apply Cauchy-Schwarz to the two terms. With \(D=\|O\|^2+E^2\) this gives

\[\certdisplay{  |b_+(s)\cdot b_-(t)|\le
 \sqrt{(2N(s)-D(s))(2N(t)-D(t))}.}\]

Thus the weighted two-row Gram matrix has diagonal entries at most \(2L\) and squared off-diagonal at most the product of their deficits from \(2L\). Its top eigenvalue is at most \(2L\), giving \(M''\le2LR^2\).

For clarity the only arithmetic is a degree-twelve polynomial test. Since \(\phi(0)<0.399\) it suffices to prove positivity of

\[\certdisplay{  P(s)=L(0.638+0.27s^2)\sum_{k=0}^5\frac{s^{2k}}{2^k k!}-0.399 N(s).}\]

Write \(P(s)=\sum P_i s^i\). For either finite interval \([a,b]\) in the table below use \(\sum P_i(a+bx)^i(1+x)^{12-i}\), taking \(x\ge0\). For the last interval use \(P(1.75+x)\). The following strict lower bounds on \textbf{every coefficient} follow by expansion for each of the three triples.

\begin{longtable}[c]{lcr}
\TableHead{Strict lower bounds for each polynomial coefficient}{\([a,b]\) & \(p\) & \textbf{Lower bound}}
\([0,1.25]\) & \((0.35,0.30)\) & 0.0001\\*
\([1.1,1.75]\) & \((0.55,0.50)\) & 0.01\\*
\([1.75,\infty)\) & \((0.55,0.50)\) & 0.00002\\
\end{longtable}

For instance the leading coefficient in the last row is \(0.27L/(2^5\,5!)\). The leading coefficient in each finite row also checks \(P(b)\).

\section{Scope and verification}\label{sec:1}

\inlineclaim{Remark}{scope}{Two different witnesses} The lower bound uses a single Gaussian operator. The upper bound uses one probability mixture. There is no assertion that their extremizers coincide. In particular the coefficient norm of a rounding measures the cost of a sufficient correction. It does not identify a worst matrix.

The electronic supplement contains both calculations. Keep assertions enabled. The programs check finite inequalities under the analytic error estimates. Their applicability to the intended functions requires mathematical review.

The programs use only the Python standard library.

\section{Rational witnesses}\label{rational-witnesses}

These integer tables specify both witnesses independently of the programs.
A dash marks an absent term. A zero is an exact coefficient.

\subsection{Lower comparison}\label{lower-comparison}

Divide rates by \(10^3\) and coefficients by \(10^6\).
Each pair of columns on the right describes a separate lower sum.

\begin{numericaltable}{rrrrrrrrr}
{Exponential sums for the lower comparison}{%
\multicolumn{3}{c}{\textbf{Upper}} & \multicolumn{2}{c}{\textbf{Small}} & \multicolumn{2}{c}{\textbf{Medium}} & \multicolumn{2}{c}{\textbf{Large}}\\*
\textbf{Rate} & \textbf{Constant} & \textbf{Slope} & \textbf{Rate} & \textbf{Coeff.} & \textbf{Rate} & \textbf{Coeff.} & \textbf{Rate} & \textbf{Coeff.}}
1818 & 612155 & 0 & 574 & 23483 & 708 & 38137 & 759 & 37005\\*
1964 & 218598 & 0 & 615 & 17757 & 759 & 28079 & 814 & 39311\\*
2121 & 0 & 422318 & 2019 & 56507 & 2864 & 62077 & 3294 & 95876\\*
2291 & 0 & 2311746 & 2166 & 119032 & 3071 & 202221 & 3532 & 190258\\*
5350 & 3913 & 3917771 & 5761 & 22345 & 12428 & 22111 & 25000 & 31585\\*
5779 & 1052920 & 4068263 & 6178 & 138675 & 13328 & 49254 & \textemdash{} & \textemdash{}\\*
11565 & 0 & 134348 & 25000 & 2615 & \textemdash{} & \textemdash{} & \textemdash{} & \textemdash{}\\*
12492 & 0 & 3039258 & \textemdash{} & \textemdash{} & \textemdash{} & \textemdash{} & \textemdash{} & \textemdash{}\\*
25000 & 21009 & 0 & \textemdash{} & \textemdash{} & \textemdash{} & \textemdash{} & \textemdash{} & \textemdash{}\\
\end{numericaltable}

\begin{numericaltable}{rrrrrrrr}
{Projection matrices \(10^5M_r(z)\), upper triangle}{%
\(1000z\) & \(10r\) & \(M_{11}\) & \(M_{12}\) & \(M_{13}\) & \(M_{22}\) & \(M_{23}\) & \(M_{33}\)}
0 & 0 & 75898 & 22674 & 5112 & 55473 & \(-2068\) & 57467\\*
0 & 7 & 61608 & 53399 & 41051 & 49488 & 34579 & 31996\\*
0 & 20 & 144768 & 144169 & 137670 & 146251 & 136307 & 134583\\*
0 & 40 & 69575 & 76318 & 81728 & 86210 & 88948 & 99257\\*
0 & 80 & 11253 & 13536 & 15826 & 18738 & 18551 & 25572\\*
0 & 160 & 3636 & 4737 & 6013 & 8603 & 7490 & 13339\\
\addlinespace
12 & 0 & 31778 & \(-5969\) & \(-13534\) & 26827 & 2460 & 10761\\*
12 & 7 & 58027 & 55888 & 10430 & 54254 & 10063 & 1978\\*
12 & 20 & 63283 & 23126 & 30519 & 8912 & 11170 & 14842\\*
12 & 40 & 189698 & 185717 & 182511 & 182187 & 178775 & 175788\\*
12 & 80 & 49714 & 76597 & 90111 & 118578 & 139118 & 163762\\*
12 & 160 & 6286 & 10909 & 19470 & 19585 & 34335 & 61379\\
\addlinespace
25 & 0 & 26523 & \(-10808\) & \(-13304\) & 38511 & 5478 & 11826\\*
25 & 7 & 43898 & 32397 & 499 & 25468 & 369 & 106\\*
25 & 20 & 103028 & 71031 & 42351 & 50309 & 29227 & 17526\\*
25 & 40 & 183470 & 173934 & 178186 & 166439 & 169016 & 173249\\*
25 & 80 & 68321 & 99015 & 123375 & 145396 & 179067 & 223221\\*
25 & 160 & 9784 & 17113 & 26217 & 32387 & 46329 & 71077\\
\addlinespace
80 & 0 & 8890 & \(-6855\) & \(-6381\) & 47583 & 6812 & 10849\\*
80 & 7 & 45688 & 7068 & \(-22731\) & 3831 & \(-3524\) & 11434\\*
80 & 20 & 150679 & 88478 & 38580 & 54879 & 22669 & 9985\\*
80 & 40 & 214279 & 219194 & 212169 & 228117 & 217137 & 210278\\*
80 & 80 & 158030 & 209001 & 263781 & 281969 & 349083 & 440678\\*
80 & 160 & 28356 & 39184 & 53365 & 65056 & 74003 & 100885\\
\addlinespace
160 & 0 & 4678 & \(-5542\) & \(-2723\) & 55644 & 9430 & 8264\\*
160 & 7 & 41564 & \(-4648\) & \(-37001\) & 2503 & 4148 & 33118\\*
160 & 20 & 172922 & 86614 & 21190 & 46162 & 10620 & 2698\\*
160 & 40 & 301454 & 300295 & 276005 & 301637 & 275034 & 252888\\*
160 & 80 & 315298 & 391495 & 478655 & 494742 & 594519 & 726979\\*
160 & 160 & 69430 & 94308 & 125632 & 147155 & 170893 & 227754\\
\addlinespace
280 & 0 & 4123 & \(-1945\) & \(-2166\) & 49298 & 6388 & 8567\\*
280 & 7 & 33372 & \(-18430\) & \(-40213\) & 12970 & 22274 & 48702\\*
280 & 20 & 188764 & 82224 & \(-12347\) & 40123 & \(-5381\) & 908\\*
280 & 40 & 457222 & 411632 & 351568 & 377829 & 316582 & 270487\\*
280 & 80 & 621677 & 746987 & 883479 & 915426 & 1061731 & 1255834\\*
280 & 160 & 163754 & 219878 & 291242 & 348365 & 391300 & 518400\\
\addlinespace
500 & 0 & 4249 & \(-1089\) & \(-2741\) & 59383 & 9946 & 13670\\*
500 & 7 & 25801 & \(-21529\) & \(-39546\) & 19030 & 33126 & 60949\\*
500 & 20 & 195454 & 60619 & \(-58914\) & 20360 & \(-18281\) & 17867\\*
500 & 40 & 770484 & 595646 & 434200 & 463028 & 335715 & 244822\\*
500 & 80 & 1433481 & 1648717 & 1860380 & 1908814 & 2139862 & 2414679\\*
500 & 160 & 448864 & 590391 & 777757 & 868754 & 1023215 & 1348038\\
\end{numericaltable}

\subsection{Cover for the score inequality}\label{cover-for-the-score-inequality}

Read each row as a rectangle followed by its local parameters and six
certificate values. Row numbers follow \texttt{rectangles.tsv}.
For example, row 1 covers \(0\le m^2\le .0008\) and
\(.245\le v\le .247\). Its maximum chord length is \(.0011\).
The next row starts at \(v=.247\) and changes the shift.

\begin{figure}[H]
\centering
\setlength{\unitlength}{0.1pt}
\begin{picture}(4600,1960)
\put(1600,1840){\makebox(0,0){Full cover}}
\put(3900,1840){\makebox(0,0){Nonzero shifts}}
\put(300.0,690){\framebox(32.0,4){}}
\put(300.0,694){\framebox(32.0,14){}}
\put(300.0,702){\framebox(32.0,14){}}
\put(300.0,716){\framebox(32.0,24){}}
\put(300.0,740){\framebox(32.0,20){}}
\put(300.0,580){\framebox(80.0,110){}}
\put(300.0,500){\framebox(120.0,140){}}
\put(300.0,760){\framebox(120.0,10){}}
\put(300.0,770){\framebox(200.0,110){}}
\put(300.0,200){\framebox(360.0,160){}}
\put(300.0,360){\framebox(360.0,140){}}
\put(300.0,880){\framebox(360.0,80){}}
\put(300.0,960){\framebox(360.0,640){}}
\put(332.0,690){\framebox(48.0,22){}}
\put(332.0,710){\framebox(48.0,50){}}
\put(332.0,500){\framebox(328.0,80){}}
\put(380.0,720){\framebox(40.0,40){}}
\put(380.0,640){\framebox(80.0,56){}}
\put(380.0,690){\framebox(80.0,30){}}
\put(420.0,640){\framebox(80.0,64){}}
\put(420.0,700){\framebox(80.0,40){}}
\put(420.0,730){\framebox(80.0,30){}}
\put(420.0,760){\framebox(80.0,10){}}
\put(420.0,580){\framebox(240.0,60){}}
\put(500.0,730){\framebox(60.0,30){}}
\put(500.0,640){\framebox(80.0,62){}}
\put(500.0,700){\framebox(80.0,30){}}
\put(500.0,760){\framebox(80.0,120){}}
\put(560.0,730){\framebox(40.0,30){}}
\put(580.0,700){\framebox(20.0,10){}}
\put(580.0,760){\framebox(40.0,20){}}
\put(580.0,710){\framebox(50.0,30){}}
\put(580.0,780){\framebox(50.0,100){}}
\put(580.0,640){\framebox(80.0,62){}}
\put(600.0,740){\framebox(30.0,20){}}
\put(600.0,700){\framebox(60.0,30){}}
\put(620.0,760){\framebox(20.0,10){}}
\put(620.0,770){\framebox(20.0,10){}}
\put(630.0,750){\framebox(20.0,10){}}
\put(630.0,780){\framebox(20.0,100){}}
\put(630.0,730){\framebox(30.0,10){}}
\put(630.0,740){\framebox(30.0,10){}}
\put(640.0,760){\framebox(10.0,10){}}
\put(640.0,770){\framebox(10.0,10){}}
\put(650.0,750){\framebox(10.0,10){}}
\put(650.0,760){\framebox(10.0,10){}}
\put(650.0,770){\framebox(10.0,10){}}
\put(650.0,780){\framebox(10.0,100){}}
\put(660.0,730){\framebox(80.0,30){}}
\put(660.0,760){\framebox(80.0,20){}}
\put(660.0,780){\framebox(80.0,10){}}
\put(660.0,790){\framebox(80.0,10){}}
\put(660.0,800){\framebox(80.0,80){}}
\put(660.0,690){\framebox(240.0,50){}}
\put(660.0,200){\framebox(600.0,160){}}
\put(660.0,360){\framebox(600.0,140){}}
\put(660.0,500){\framebox(600.0,80){}}
\put(660.0,580){\framebox(600.0,60){}}
\put(660.0,640){\framebox(600.0,40){}}
\put(660.0,670){\framebox(600.0,34){}}
\put(660.0,880){\framebox(600.0,80){}}
\put(660.0,960){\framebox(600.0,240){}}
\put(660.0,1140){\framebox(600.0,460){}}
\put(740.0,760){\framebox(160.0,10){}}
\put(740.0,770){\framebox(160.0,110){}}
\put(740.0,730){\framebox(520.0,30){}}
\put(900.0,690){\framebox(360.0,40){}}
\put(900.0,760){\framebox(360.0,40){}}
\put(900.0,800){\framebox(360.0,80){}}
\put(1260.0,200){\framebox(1640.0,160){}}
\put(1260.0,360){\framebox(1640.0,140){}}
\put(1260.0,500){\framebox(1640.0,80){}}
\put(1260.0,580){\framebox(1640.0,60){}}
\put(1260.0,640){\framebox(1640.0,40){}}
\put(1260.0,670){\framebox(1640.0,40){}}
\put(1260.0,690){\framebox(1640.0,40){}}
\put(1260.0,730){\framebox(1640.0,30){}}
\put(1260.0,760){\framebox(1640.0,80){}}
\put(1260.0,840){\framebox(1640.0,40){}}
\put(1260.0,880){\framebox(1640.0,20){}}
\put(1260.0,900){\framebox(1640.0,20){}}
\put(1260.0,920){\framebox(1640.0,14){}}
\put(1260.0,934){\framebox(1640.0,6){}}
\put(1260.0,940){\framebox(1640.0,10){}}
\put(1260.0,950){\framebox(1640.0,10){}}
\put(1260.0,960){\framebox(1640.0,20){}}
\put(1260.0,980){\framebox(1640.0,20){}}
\put(1260.0,1000){\framebox(1640.0,30){}}
\put(1260.0,1030){\framebox(1640.0,30){}}
\put(1260.0,1060){\framebox(1640.0,80){}}
\put(1260.0,1140){\framebox(1640.0,180){}}
\put(1260.0,1320){\framebox(1640.0,120){}}
\put(1260.0,1440){\framebox(1640.0,120){}}
\put(1260.0,1560){\framebox(1640.0,40){}}
\put(3400,1025){\framebox(400,30){}}
\put(3400,1055){\framebox(400,105){}}
\put(3400,1115){\framebox(400,105){}}
\put(3400,1220){\framebox(400,180){}}
\put(3400,1400){\framebox(400,150){}}
\put(3400,200){\framebox(1000,825){}}
\put(3800,1025){\framebox(600,165){}}
\put(3800,1175){\framebox(600,375){}}
\put(230,200){\makebox(0,0)[r]{\(0\)}}
\put(230,900){\makebox(0,0)[r]{\(v\)}}
\put(230,1600){\makebox(0,0)[r]{\(.7\)}}
\put(300,70){\makebox(0,0){\(0\)}}
\put(1600,70){\makebox(0,0){\(m^2\)}}
\put(2900,70){\makebox(0,0){\(.065\)}}
\put(3340,200){\makebox(0,0)[r]{\(.19\)}}
\put(3340,1550){\makebox(0,0)[r]{\(.28\)}}
\put(3400,70){\makebox(0,0){\(0\)}}
\put(3900,70){\makebox(0,0){\(m^2\)}}
\put(4400,70){\makebox(0,0){\(.002\)}}
\put(3900,600){\makebox(0,0){6}}
\put(4100,1095){\makebox(0,0){14}}
\put(4100,1380){\makebox(0,0){15}}

\end{picture}
\caption{The 94 rectangles and the eight with \(g\ne0\), enlarged at right.
Labels give row numbers.
The thin overlaps are intentional. The endpoint test in the proof checks coverage.}
\end{figure}

\begin{numericaltable}{rrrrrrrrrrrrrr}
{Score cover. Shifts \((\gamma_o,\gamma_e)\) for \(g=0,1,2\) are \((0,0),(.10,0),(.50,.427)\)}{%
\multicolumn{1}{c}{\textbf{}} & \multicolumn{2}{c}{\textbf{\(10^5m^2\)}} & \multicolumn{2}{c}{\textbf{\(10^3v\)}} & \multicolumn{3}{c}{\textbf{Local}} & \multicolumn{6}{c}{\textbf{Certificate scaled by \(10^5\)}}\\*
\textbf{ID} & \textbf{Lo} & \textbf{Hi} & \textbf{Lo} & \textbf{Hi} & \(10^4h'\) & \(100D\) & \(g\) & \(L_e\) & \(\epsilon\) & \(\lambda\) & \(\kappa\) & \(Y_0\) & \(U\)}
1 & 0 & 80 & 245 & 247 & 11 & 566 & 1 & 29560 & 35041 & 66281 & 15130 & 33517 & 2249\\*
2 & 0 & 80 & 247 & 254 & 17 & 566 & 2 & 29560 & 20444 & 66032 & 12275 & 37289 & 922\\*
3 & 0 & 80 & 251 & 258 & 6 & 566 & 2 & 29560 & 20645 & 65698 & 10869 & 39368 & 239\\
4 & 0 & 80 & 258 & 270 & 10 & 566 & 2 & 29560 & 20696 & 65614 & 10517 & 39885 & 67\\
5 & 0 & 80 & 270 & 280 & 21 & 566 & 1 & 29560 & 37437 & 63842 & 6003 & 44289 & \(-1965\)\\
6 & 0 & 200 & 190 & 245 & 34 & 569 & 1 & 29700 & 38259 & 66276 & 15646 & 32826 & 2492\\
7 & 0 & 300 & 150 & 220 & 90 & 569 & 0 & 30000 & 34294 & 69781 & 29395 & 31856 & 7438\\
8 & 0 & 300 & 280 & 285 & 50 & 564 & 0 & 30000 & 44925 & 56911 & 5420 & 43706 & \(-2182\)\\
9 & 0 & 500 & 285 & 340 & 48 & 564 & 0 & 30568 & 47114 & 54152 & 5665 & 42852 & \(-2109\)\\
10 & 0 & 900 & 0 & 80 & 600 & 569 & 0 & 31968 & 80062 & 23769 & 35405 & 9317 & 7061\\
11 & 0 & 900 & 80 & 150 & 420 & 569 & 0 & 31968 & 82802 & 29611 & 30402 & 13696 & 5877\\
12 & 0 & 900 & 340 & 380 & 287 & 562 & 0 & 31727 & 57651 & 42812 & 2866 & 38444 & \(-2402\)\\
13 & 0 & 900 & 380 & 700 & 204 & 569 & 0 & 31727 & 39500 & 37000 & \(-16000\) & 63000 & \(-13000\)\\
\addlinespace
14 & 80 & 200 & 245 & 256 & 31 & 566 & 1 & 29700 & 42517 & 63106 & 16316 & 31933 & 2721\\
15 & 80 & 200 & 255 & 280 & 26 & 566 & 1 & 29700 & 42318 & 62582 & 12850 & 35942 & 1181\\
16 & 80 & 900 & 150 & 190 & 168 & 569 & 0 & 31968 & 84238 & 30100 & 28542 & 14165 & 5808\\
\addlinespace
17 & 200 & 300 & 260 & 280 & 38 & 566 & 0 & 30000 & 45951 & 57467 & 13103 & 34962 & 1301\\
18 & 200 & 400 & 220 & 248 & 67 & 569 & 0 & 30360 & 50751 & 53803 & 22219 & 26228 & 4864\\
19 & 200 & 400 & 245 & 260 & 21 & 566 & 0 & 30360 & 48949 & 54217 & 16704 & 30029 & 2811\\
\addlinespace
20 & 300 & 500 & 220 & 252 & 69 & 569 & 0 & 30754 & 50751 & 53803 & 22219 & 26228 & 4864\\
21 & 300 & 500 & 250 & 270 & 27 & 566 & 0 & 30590 & 48949 & 54217 & 16704 & 30029 & 2811\\
22 & 300 & 500 & 265 & 280 & 88 & 566 & 0 & 30590 & 47867 & 54290 & 10978 & 36758 & 299\\
23 & 300 & 500 & 280 & 285 & 113 & 564 & 0 & 30568 & 47759 & 54270 & 9390 & 38579 & \(-414\)\\
24 & 300 & 900 & 190 & 220 & 76 & 569 & 0 & 31968 & 75666 & 35971 & 27893 & 17510 & 6096\\
\addlinespace
25 & 500 & 650 & 265 & 280 & 65 & 566 & 0 & 31097 & 53518 & 48141 & 12403 & 33235 & 1060\\
26 & 500 & 700 & 220 & 251 & 76 & 569 & 0 & 31435 & 59970 & 45688 & 24224 & 22306 & 5526\\
27 & 500 & 700 & 250 & 265 & 22 & 566 & 0 & 31249 & 56552 & 47100 & 19792 & 24135 & 4178\\
28 & 500 & 700 & 280 & 340 & 50 & 564 & 0 & 31224 & 53101 & 48317 & 10549 & 35435 & 249\\
\addlinespace
29 & 650 & 750 & 265 & 280 & 16 & 566 & 0 & 31394 & 60990 & 42221 & 15441 & 27222 & 2260\\
\addlinespace
30 & 700 & 750 & 250 & 255 & 213 & 566 & 0 & 31394 & 66121 & 40290 & 22093 & 19419 & 4798\\
31 & 700 & 800 & 280 & 290 & 15 & 564 & 0 & 31504 & 58924 & 42951 & 11648 & 31992 & 673\\
32 & 700 & 825 & 255 & 270 & 49 & 566 & 0 & 31595 & 63439 & 41312 & 19207 & 22338 & 3793\\
33 & 700 & 825 & 290 & 340 & 40 & 564 & 0 & 31543 & 61337 & 40694 & 9611 & 33221 & 77\\
34 & 700 & 900 & 220 & 251 & 63 & 569 & 0 & 31968 & 71633 & 38056 & 25594 & 18538 & 5575\\
\addlinespace
35 & 750 & 825 & 270 & 280 & 15 & 566 & 0 & 31569 & 60990 & 42221 & 15441 & 27222 & 2260\\
36 & 750 & 900 & 250 & 265 & 52 & 566 & 0 & 31780 & 66121 & 40290 & 22093 & 19419 & 4798\\
\addlinespace
37 & 800 & 850 & 280 & 285 & 60 & 564 & 0 & 31632 & 65371 & 39089 & 14604 & 26640 & 2193\\
38 & 800 & 850 & 285 & 290 & 48 & 564 & 0 & 31632 & 64091 & 39527 & 12753 & 29008 & 1434\\
\addlinespace
39 & 825 & 875 & 275 & 280 & 57 & 566 & 0 & 31694 & 67955 & 37919 & 16817 & 23439 & 3133\\
40 & 825 & 875 & 290 & 340 & 47 & 564 & 0 & 31668 & 63172 & 39472 & 10318 & 31793 & 450\\
41 & 825 & 900 & 265 & 270 & 77 & 566 & 0 & 31780 & 60990 & 42221 & 15441 & 27222 & 2260\\
42 & 825 & 900 & 270 & 275 & 64 & 566 & 0 & 31754 & 70899 & 36658 & 19033 & 20141 & 4039\\
\addlinespace
43 & 850 & 875 & 280 & 285 & 69 & 564 & 0 & 31694 & 66471 & 38428 & 14964 & 25871 & 2372\\
44 & 850 & 875 & 285 & 290 & 50 & 564 & 0 & 31694 & 65118 & 38887 & 13110 & 28262 & 1616\\
\addlinespace
45 & 875 & 900 & 275 & 280 & 72 & 566 & 0 & 31754 & 69174 & 37238 & 17182 & 22640 & 3310\\
46 & 875 & 900 & 280 & 285 & 54 & 564 & 0 & 31754 & 67602 & 37769 & 15325 & 25097 & 2550\\
47 & 875 & 900 & 285 & 290 & 16 & 564 & 0 & 31754 & 66172 & 38250 & 13468 & 27510 & 1797\\
48 & 875 & 900 & 290 & 340 & 30 & 564 & 0 & 31727 & 64124 & 38865 & 10672 & 31071 & 635\\
\addlinespace
49 & 900 & 1100 & 265 & 280 & 83 & 566 & 0 & 31375 & 70903 & 36219 & 18649 & 20327 & 3471\\
50 & 900 & 1100 & 280 & 290 & 10 & 564 & 0 & 31375 & 68825 & 37081 & 15705 & 24276 & 2495\\
51 & 900 & 1100 & 290 & 295 & 30 & 564 & 0 & 31375 & 65891 & 38063 & 11970 & 29135 & 984\\
52 & 900 & 1100 & 295 & 300 & 28 & 564 & 0 & 31375 & 64605 & 38488 & 10099 & 31508 & 211\\
53 & 900 & 1100 & 300 & 340 & 48 & 564 & 0 & 31375 & 63877 & 38759 & 8811 & 33133 & \(-545\)\\
54 & 900 & 1500 & 245 & 270 & 74 & 566 & 0 & 31375 & 93245 & 27596 & 24013 & 13082 & 4509\\
55 & 900 & 2400 & 0 & 80 & 600 & 569 & 0 & 31625 & 80062 & 23399 & 35468 & 9055 & 4789\\
56 & 900 & 2400 & 80 & 150 & 600 & 569 & 0 & 31625 & 82802 & 29564 & 30448 & 13662 & 3902\\
57 & 900 & 2400 & 150 & 190 & 585 & 569 & 0 & 31625 & 89688 & 27385 & 28124 & 12677 & 3739\\
58 & 900 & 2400 & 190 & 220 & 428 & 569 & 0 & 31625 & 95549 & 25725 & 26424 & 11914 & 3789\\
59 & 900 & 2400 & 220 & 240 & 299 & 569 & 0 & 31625 & 100916 & 24403 & 25075 & 11313 & 3637\\
60 & 900 & 2400 & 235 & 252 & 195 & 569 & 0 & 31625 & 103928 & 23709 & 24363 & 10994 & 3642\\
61 & 900 & 2400 & 340 & 380 & 103 & 562 & 0 & 31625 & 76626 & 31700 & 8968 & 26399 & 507\\
62 & 900 & 2400 & 380 & 500 & 156 & 560 & 0 & 31625 & 73662 & 33113 & 5484 & 28140 & 140\\
63 & 900 & 2400 & 470 & 700 & 600 & 569 & 0 & 31625 & 77683 & 31332 & 794 & 26352 & 1904\\
\addlinespace
64 & 1100 & 1500 & 280 & 285 & 203 & 564 & 0 & 31375 & 78616 & 31885 & 18000 & 18482 & 3138\\
65 & 1100 & 1500 & 285 & 340 & 89 & 564 & 0 & 31375 & 71959 & 33704 & 12075 & 26599 & 822\\
66 & 1100 & 2400 & 265 & 280 & 44 & 566 & 0 & 31625 & 110651 & 21646 & 22117 & 9887 & 3789\\
\addlinespace
67 & 1500 & 2400 & 245 & 265 & 419 & 566 & 0 & 31625 & 106063 & 23231 & 23872 & 10772 & 3753\\
68 & 1500 & 2400 & 280 & 300 & 227 & 564 & 0 & 31625 & 107949 & 22085 & 21035 & 10061 & 3818\\
69 & 1500 & 2400 & 300 & 340 & 132 & 564 & 0 & 31625 & 83319 & 28433 & 13280 & 20710 & 1870\\
\addlinespace
70 & 2400 & 6500 & 0 & 80 & 600 & 569 & 0 & 32325 & 80062 & 23076 & 35517 & 8826 & 3963\\
71 & 2400 & 6500 & 80 & 150 & 600 & 569 & 0 & 32325 & 82802 & 28997 & 30955 & 13261 & 3473\\
72 & 2400 & 6500 & 150 & 190 & 600 & 569 & 0 & 32325 & 89688 & 27385 & 28124 & 12677 & 3191\\
73 & 2400 & 6500 & 190 & 220 & 600 & 569 & 0 & 32325 & 95549 & 25725 & 26424 & 11914 & 3312\\
74 & 2400 & 6500 & 220 & 240 & 600 & 569 & 0 & 32325 & 100916 & 24403 & 25075 & 11313 & 3176\\
75 & 2400 & 6500 & 235 & 255 & 559 & 569 & 0 & 32325 & 103928 & 23709 & 24363 & 10994 & 3210\\
76 & 2400 & 6500 & 245 & 265 & 519 & 566 & 0 & 32325 & 106063 & 23231 & 23872 & 10772 & 3361\\
77 & 2400 & 6500 & 265 & 280 & 449 & 566 & 0 & 32325 & 110651 & 22079 & 22652 & 10192 & 3630\\
78 & 2400 & 6500 & 280 & 320 & 156 & 564 & 0 & 32325 & 113109 & 21129 & 21577 & 9638 & 3660\\
79 & 2400 & 6500 & 320 & 340 & 109 & 564 & 0 & 32325 & 125641 & 17636 & 17605 & 7697 & 4665\\
80 & 2400 & 6500 & 340 & 350 & 105 & 562 & 0 & 32325 & 113360 & 20032 & 14976 & 10934 & 4594\\
81 & 2400 & 6500 & 350 & 360 & 75 & 562 & 0 & 32325 & 121011 & 18768 & 15075 & 10253 & 4620\\
82 & 2400 & 6500 & 360 & 367 & 95 & 562 & 0 & 32325 & 113827 & 20075 & 13645 & 11511 & 5102\\
83 & 2400 & 6500 & 367 & 370 & 79 & 562 & 0 & 32325 & 114242 & 20267 & 13213 & 12775 & 4453\\
84 & 2400 & 6500 & 370 & 375 & 34 & 562 & 0 & 32325 & 117036 & 19704 & 13306 & 12080 & 4740\\
85 & 2400 & 6500 & 375 & 380 & 61 & 562 & 0 & 32325 & 120814 & 19009 & 13348 & 11312 & 5060\\
86 & 2400 & 6500 & 380 & 390 & 121 & 560 & 0 & 31825 & 110445 & 21100 & 11907 & 13893 & 3874\\
87 & 2400 & 6500 & 390 & 400 & 46 & 560 & 0 & 31825 & 114382 & 20332 & 11683 & 13208 & 4565\\
88 & 2400 & 6500 & 400 & 415 & 160 & 560 & 0 & 31825 & 130293 & 17496 & 12540 & 9847 & 5486\\
89 & 2400 & 6500 & 415 & 430 & 164 & 560 & 0 & 31825 & 138463 & 16366 & 12212 & 8778 & 6545\\
90 & 2400 & 6500 & 430 & 470 & 93 & 560 & 0 & 31825 & 162834 & 13608 & 12794 & 5939 & 8455\\
91 & 2400 & 6500 & 470 & 560 & 142 & 569 & 0 & 31825 & 190368 & 11639 & 11619 & 5080 & 12125\\
92 & 2400 & 6500 & 560 & 620 & 600 & 569 & 0 & 31450 & 250000 & 8863 & 8501 & 3868 & 13951\\*
93 & 2400 & 6500 & 620 & 680 & 600 & 569 & 0 & 31250 & 199470 & 11719 & 4248 & 7872 & 15778\\*
94 & 2400 & 6500 & 680 & 700 & 600 & 569 & 0 & 31075 & 161314 & 14899 & 94 & 11754 & 16757\\
\end{numericaltable}

\subsection{Upper comparison}\label{upper-comparison}

Read \(\mathcal D\) from left to right in pairs.
Unlisted nonconstant coefficients vanish. The transfer formula gives the constant.

\begin{numericaltable}{rrrrrrrr}
{Transfer list \(\mathcal D\)}{%
\textbf{Index} & \textbf{Numerator} & \textbf{Index} & \textbf{Numerator} & \textbf{Index} & \textbf{Numerator} & \textbf{Index} & \textbf{Numerator}}
1 & \(-2772377799\) & 17 & \(-31783758\) & 19 & 182832634 & 20 & 2526400\\*
21 & 450818157 & 23 & \(-532467118\) & 25 & 145263186 & 26 & 302990413\\*
28 & \(-130084699\) & 29 & \(-139926372\) & 32 & 70775920 & 33 & 84424278\\*
36 & \(-121503777\) & 37 & \(-86919365\) & 39 & 69109774 & 40 & 36580188\\*
43 & \(-28827789\) & 44 & \(-22543525\) & 47 & 37893824 & 49 & 12651568\\
\addlinespace
51 & \(-13660689\) & 53 & \(-37112020\) & 54 & \(-1459782\) & 57 & 34140216\\*
58 & 23318684 & 59 & 2784012 & 61 & \(-11055484\) & 62 & \(-22115927\)\\*
63 & \(-10279044\) & 64 & \(-20691895\) & 66 & 10881167 & 67 & 7370095\\*
68 & 2 & 70 & \(-1742003\) & 71 & \(-3891293\) & 72 & \(-5641861\)\\*
73 & \(-11328078\) & 75 & \(-2438803\) & 77 & 7567157 & 78 & 6560583\\
\addlinespace
79 & 4027983 & 81 & \(-650077\) & 82 & \(-1726591\) & 83 & \(-1090755\)\\*
84 & \(-4502739\) & 85 & \(-893403\) & 86 & \(-1065347\) & 87 & \(-1024968\)\\*
89 & 993070 & 90 & 419199 & 92 & \(-472682\) & 93 & \(-903074\)\\*
95 & \(-2094494\) & 96 & \(-2235646\) & 97 & \(-2906814\) & 98 & 745\\*
100 & 154869 & 101 & 991870 & 104 & \(-2214481\) & 105 & \(-809\)\\
\addlinespace
106 & \(-1139673\) & 107 & \(-8732\) & 109 & \(-1105367\) & 110 & \(-354426\)\\*
111 & 1065183 & 113 & 21005 & 114 & 8 & 116 & 1139516\\*
117 & 17954 & 118 & 150752 & 119 & 46115 & 120 & \(-3316\)\\*
121 & \(-1748801\) & 123 & \(-316962\) & 124 & 56 & 125 & 90\\*
127 & 448439 & 128 & 312446 & 130 & 687848 & 131 & 107675\\
\addlinespace
132 & \(-940432\) & 133 & 79786 & 134 & \(-437331\) & 136 & \(-60823\)\\*
137 & \(-876939\) & 138 & \(-4\) & 139 & 16 & 141 & 671312\\*
142 & 387036 & 143 & 278 & 144 & 250004 & 146 & \(-59928\)\\*
147 & \(-147632\) & 148 & \(-293552\) & 149 & \(-441480\) & 150 & \(-276\)\\*
151 & \(-39914\) & 152 & \(-308068\) & 154 & \(-416700\) & 156 & 228137\\
\addlinespace
157 & 7296 & 158 & 20295 & 159 & 1516 & 160 & \(-141696\)\\*
161 & \(-16\) & 162 & \(-65888\) & 164 & 3 & 165 & \(-793381\)\\*
166 & \(-592\) & 167 & \(-224578\) & 168 & \(-31114\) & 169 & 1602\\*
171 & 36343 & 172 & 247167 & 173 & 24238 & 174 & 480542\\*
175 & \(-20\) & 176 & \(-130205\) & 177 & 94043 & 178 & \(-102773\)\\*
\addlinespace
179 & \(-2\) &  &  &  &  &  & \\
\end{numericaltable}

\begin{numericaltable}{rrrr}
{Transfer coefficients, scaled by \(10^{15}\)}{%
\(j\) & \(\rho_j\) & \(\beta_{o,j+1}\) & \(\beta_{i,j+1}\)}
0 & \(-1357318775714936\) & \(-554743204968\) & \(-667545431115\)\\*
1 & 1958299490088404 & \(-682864731308\) & \(-707274476798\)\\*
2 & 1069001137126401 & \(-8047016021557\) & \(-8059217859568\)\\*
3 & \(-1282586592450185\) & \(-1083617981164\) & \(-1095182747945\)\\*
4 & \(-595114738571903\) & \(-1488810746533\) & \(-1461326557334\)\\
\addlinespace
5 & 331219655238130 & \(-3896717459951\) & \(-3845604511300\)\\*
6 & 262749094841232 & \(-1141325413768\) & \(-1024942944822\)\\*
7 & 92428252121770 & \(-117802817485\) & 50357957429\\*
8 & \(-108240108347849\) & \(-7213943500384\) & \(-7015112861018\)\\*
9 & \(-214954710244945\) & 851963532070 & 1141794134975\\
\addlinespace
10 & 51133386762468 & 530570600563 & 874463495032\\*
11 & 155309927733891 & 1909378875215 & 2262974544105\\*
12 & \(-15265374607929\) & 1558799413102 & 1958898358096\\*
13 & \(-28204404185714\) & 1025021748093 & 1441445026015\\*
14 & \(-19833774274139\) & 8013671579770 & 8440909753140\\
\addlinespace
15 & \(-74368983286592\) & \(-160584221566\) & 254676245009\\*
16 & 31478916137355 & \(-1186651289800\) & \(-803298550775\)\\*
17 & 96766748579282 & \(-2297220975441\) & \(-1995810391312\)\\*
18 & \(-19677304803994\) & \(-1565442351282\) & \(-1344268787173\)\\*
19 & \(-61732409756629\) & \(-1773127574423\) & \(-1587393594399\)\\
\addlinespace
20 & \(-11389515617896\) & 4835477178296 & 4962033559917\\*
21 & 9095006351830 & \(-1491572546593\) & \(-1480632723633\)\\*
22 & 30264269632933 & \(-1307361774731\) & \(-1397015955101\)\\*
23 & 6841902018647 & 19320177874 & \(-114603890050\)\\*
24 & \(-40328134115663\) & \(-83283783080\) & \(-243359546165\)\\
\addlinespace
25 & 10154206832942 & \(-145712371475\) & \(-357327004165\)\\*
26 & 45350468050315 & 864908557616 & 612125688364\\*
27 & \(-23512728769358\) & \textemdash{} & \textemdash{}\\*
28 & \(-26291956582177\) & \textemdash{} & \textemdash{}\\*
29 & 48171486281368 & \textemdash{} & \textemdash{}\\
\addlinespace
30 & 33578766773281 & \textemdash{} & \textemdash{}\\*
31 & \(-34637630387157\) & \textemdash{} & \textemdash{}\\*
32 & \(-39750236217563\) & \textemdash{} & \textemdash{}\\*
33 & \(-10699215048637\) & \textemdash{} & \textemdash{}\\
\end{numericaltable}

\begin{numericaltable}{rrrr}
{Trigonometric coefficients \(10^{15}d_{mh}\)}{%
\(h\) & \(m=0\) & \(m=1\) & \(m=2\)}
1 & 18522563697320 & 20800650032558 & 13616914105337\\*
2 & 20326970652906 & 25788480915562 & 17265507276864\\*
3 & 3777476880700 & 12713824517044 & 9167480530608\\*
4 & \(-16752125951978\) & \(-5924997845112\) & \(-3204861611946\)\\*
5 & \(-24497052248132\) & \(-14724405230797\) & \(-9928781721849\)\\*
6 & \(-15059701582958\) & \(-8810395977230\) & \(-7045522197631\)\\
\addlinespace
7 & 1389447873698 & 3431000582673 & 862639690938\\*
8 & 11219090135134 & 9809375458084 & 5786195018118\\*
9 & 9777635317295 & 5902707131424 & 3854621639661\\*
10 & 3273577390997 & \(-2349162776420\) & \(-1783208032365\)\\*
11 & 22462138570 & \(-6291542441106\) & \(-4971454500914\)\\*
12 & 1583573795112 & \(-3535950064621\) & \(-2913459852699\)\\
\addlinespace
13 & 2926514602635 & 895923495420 & 1540498599461\\*
14 & \(-15890863699\) & 1347060263215 & 3530474335513\\*
15 & \(-4911123754867\) & \(-1976096113148\) & 1481355514371\\*
16 & \(-5902816355998\) & \(-3847237459785\) & \(-1579585733604\)\\*
17 & \(-980855034571\) & \(-663531515713\) & \(-1806160536568\)\\*
18 & 5172070964694 & 5021357511780 & 887793042679\\
\end{numericaltable}

\begin{numericaltable}{rrr}
{Trigonometric coefficients \(10^{15}e_{mh}\)}{%
\(h\) & \(m=1\) & \(m=2\)}
0 & 20645998130834 & 293398597435\\*
1 & 18300312122035 & 512509127779\\*
2 & 11467878698016 & 912305002906\\*
3 & 962678080648 & 746413115783\\*
4 & \(-11207742194731\) & \(-816817233955\)\\*
5 & \(-21326929003691\) & \(-3670625734242\)\\
\addlinespace
6 & \(-24681736115357\) & \(-5989884602613\)\\*
7 & \(-18231755904542\) & \(-5102190197798\)\\*
8 & \(-3846606900557\) & \(-12085142096\)\\*
9 & 11121423156384 & 6681749331504\\*
10 & 17929580747917 & 10034990249678\\*
11 & 12950153226416 & 6907086871752\\
\addlinespace
12 & 1038372135227 & \(-666739176830\)\\*
13 & \(-8030396595830\) & \(-6627547102772\)\\*
14 & \(-7733022191123\) & \(-6216916638493\)\\*
15 & \(-497875278365\) & \(-688288088097\)\\*
16 & 4427552419639 & 3368229084527\\*
17 & \(-799661780691\) & \(-88499714032\)\\
\end{numericaltable}

\subsection{Hyperplane profiles}\label{hyperplane-profiles}

Each pair \((j,n)\) contributes \((n/10^4)t^j\) to \(P_i(t)\).
All unlisted coefficients vanish.

\begin{numericaltable}{rrl}
{Mixture weights and nonzero terms}{%
\(i\) & \(10^4 w_i\) & \textbf{Degree and numerator}}
1 & 1004 & \((3,-1038)\), \((13,-6376)\), \((25,2586)\)\\*
2 & 3208 & \((1,6033)\), \((15,3890)\), \((27,-77)\)\\*
3 & 814 & \((1,2685)\), \((3,-125)\), \((15,5460)\), \((25,1730)\)\\*
4 & 4312 & \((1,68)\), \((3,-7003)\), \((13,-2928)\)\\*
5 & 17108 & \((3,-8402)\), \((5,1598)\)\\
\addlinespace
6 & 689 & \((3,-2491)\), \((13,-5405)\), \((15,2104)\)\\*
7 & 7443 & \((3,-5420)\), \((13,-3606)\), \((25,973)\)\\*
8 & 3416 & \((1,5255)\), \((3,-3224)\), \((27,-1521)\)\\*
9 & 24481 & \((1,1276)\), \((3,-5191)\), \((13,-3533)\)\\*
10 & 2024 & \((1,5053)\), \((3,-1874)\), \((15,3073)\)\\
\addlinespace
11 & 14281 & \((1,7759)\), \((3,-1904)\), \((31,337)\)\\*
12 & 34344 & \((3,-7747)\), \((5,2253)\)\\*
13 & 1393 & \((1,929)\), \((11,8460)\), \((13,-611)\)\\*
14 & 35176 & \((3,-9407)\), \((5,381)\), \((15,212)\)\\*
15 & 8323 & \((3,-8885)\), \((5,1115)\)\\
\addlinespace
16 & 16389 & \((1,9938)\), \((3,-62)\)\\*
17 & 19936 & \((3,-9395)\), \((15,346)\), \((25,259)\)\\*
18 & 2276 & \((3,-9120)\), \((25,401)\), \((33,478)\)\\*
19 & 9294 & \((1,7561)\), \((3,-1877)\), \((37,-195)\), \((43,99)\), \((47,-104)\), \((49,-117)\), \((55,19)\), \((63,-28)\)\\
\end{numericaltable}

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy.
OpenAI agents developed the arguments, checked them against prior work, wrote the verification programs and drafted the manuscript.
Independent human review, formal verification and an independent check of the complete certificates are pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}